\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amssymb,mathtools,amsthm,graphicx,booktabs,array,placeins,needspace,float}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={How Many Delaunay Cells Does a Segment Cross for Random Sites on a Manifold?},pdfauthor={Pedro M. M. de Castro},pdfsubject={Computational geometry}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Hess}{Hess}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\one}{\mathbf 1}

\title{How Many Delaunay Cells Does a Segment Cross for Random Sites on a Manifold?}
\author{Pedro M. M. de Castro\,\orcidlink{0000-0002-9470-7458}\\
\small Centro de Inform\'atica, Universidade Federal de Pernambuco\\
\small Recife, Pernambuco, Brazil\\
\small \texttt{pmmc@cin.ufpe.br}}
\date{December 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
A straight walk locates a point in a Delaunay triangulation by following a segment from a known simplex. When the sites lie on a manifold, the segment can run deep inside the convex hull, far from every site. Can the spacing along the manifold still bound the expected number of crossed simplices? We prove that it can for a generic smooth embedding of a compact manifold without boundary, of dimension $1\le\delta<d$, whose image spans $\mathbb R^d$ affinely. For $n$ independent uniform sites and almost every pair of interior endpoints, the expected number of cells whose interiors meet the joining segment $s$ is $O(1+|s|n^{1/\delta})$. Here $|s|$ is the segment length and the constant may depend on $s$. The proof follows the contacts of empty balls with the manifold, even where the contacts change along the walk. For sites sampled uniformly throughout a solid convex body, we prove the fixed-sample bound $1+O(|s|n^{1/d})$ when the segment stays at distance at least $An^{-1/d}$ from the boundary, for any fixed $A>0$.

Two shapes show why the contact geometry matters. On a prolate spheroid in $\mathbb R^3$, an empty ball can touch along a full circle. Under uniform surface sampling, turning a fixed-length segment can raise its expected count from bounded to linear in $n$. Even three isolated contacts can give superlinear growth on a curve. We construct a smooth closed space curve and two fixed interior balls such that, for $n$ independent uniform arclength samples, with probability tending to one at least $cn^{4/3}$ distinct Delaunay tetrahedra have interiors that meet every segment joining the balls, for some $c>0$. Many of these tetrahedra share the same edge. A companion Lean library formalizes all 17 numbered results.

\end{abstract}
\medskip
\noindent\textbf{AI-use disclosure.}
OpenAI's ChatGPT and Codex were used as research tools to assist the author with literature retrieval, mathematical exploration, numerical experiments, figures, and manuscript drafting and revision. Most of the Lean formalization was developed with Codex. Anthropic's Claude was used to examine arguments and counterexamples, check formal statements against the manuscript, contribute proofs, and test the formalization. Antigravity (Gemini) was used for editorial review. The author formulated the research questions, directed the experiments and figures, refined the arguments, and critically reviewed the proofs and experimental interpretations. Responsibility for the mathematical statements and the final manuscript rests entirely with the author.

\par\medskip
\noindent\textbf{Keywords.} Delaunay triangulation, point location, random manifold samples, segment crossings, contact geometry.
\par\smallskip
\noindent\textbf{Mathematics Subject Classification.} 68U05.
\section{How far can one walk through empty space?}

A straight walk to a query follows a segment from a point in a known Delaunay simplex. Each facet crossing enters a new cell. With $n$ independent uniform sites in a solid body in $\R^3$, an interior ball of radius $r$ holds order $nr^3$ sites on average. The typical spacing is therefore of order $n^{-1/3}$. With sites on the surface of an ellipsoid, an interior segment can remain far from every vertex of the tetrahedra it meets.

Figure~\ref{fig:two-walks} shows both walks on the same segment. On a $\delta$-manifold, spacing has order $n^{-1/\delta}$ because a patch of radius $r$ holds order $nr^\delta$ sites on average. Multiplying $n$ by $64$ divides the spacing by four in the solid and by eight on its surface. Does the length of the segment measured in units of intrinsic spacing control the expected number of cells crossed?

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/intro_walks.pdf}
\caption{The same segment $[a,b]$ with sites throughout a solid ellipsoid in (a) and on its surface in (b). Rings mark the vertices of the highlighted tetrahedron and black dots mark where the segment enters and leaves it. For sites on two disjoint real-analytic curves, Figure~\ref{fig:curve-counterexamples}(b) shows 30 crossed tetrahedra sharing one edge.}
\label{fig:two-walks}
\end{figure}

\paragraph{Model and main result.}
Fix a segment $s$ of length $|s|$ before drawing the sites. Let $N_n(s)$ count the full-dimensional Delaunay simplices whose interiors meet $s$. Resolve ties by a fixed measurable triangulation rule using sampled vertices and consistent on shared faces. Put $N_n(s)=0$ if the sites lie in an affine hyperplane. A transverse walk entering the sample hull counts one cell plus one per internal facet crossed. Expectations are over the sites.

Let $V\subset\R^d$ be a compact smooth embedded $\delta$-manifold, and let $\HH^\delta$ denote $\delta$-dimensional Hausdorff measure. By the area formula, uniform sampling uses $\nu(E)=\HH^\delta(E)/\HH^\delta(V)$, normalized arclength on curves and normalized area on surfaces. We allow any law $\mu$ for which some $0<m\le 1\le M<\infty$ satisfy
\begin{equation}\label{eq:sampling-law}
 m\,\nu(E)\le\mu(E)\le M\,\nu(E)\qquad\text{for every measurable } E\subset V.
\end{equation}
For a fixed compact smooth manifold $X$, give its smooth embeddings of full affine span in $\R^d$ the $C^\infty$ topology. A property is \emph{generic} if it holds on a countable intersection of open dense sets. Such an intersection is dense by the Baire property~\cite[Ch.~2, \S\S1, 4]{Hirsch1976}. Ordered endpoint pairs $(a,b)$ carry product Lebesgue measure.

\begin{theorem}\label{thm:manifold-generic}
Let $d\ge2$ and $1\le\delta<d$. Let $X$ be a compact smooth $\delta$-manifold without boundary admitting an embedding of full affine span in $\R^d$. For a generic such smooth embedding, write $V$ for its image and $K$ for its convex hull. There is an open set $G\subset\inter K$ whose complement in $\inter K$ has zero $(d-1)$-dimensional Hausdorff measure. For every compact $Q\subset G$ there are $C_Q>0$ and $n_Q$ such that, for independent sites of common law~\eqref{eq:sampling-law} and every fixed segment $s\subset Q$,
\[
 \E N_n(s)\le C_Q(1+|s|n^{1/\delta})\qquad(n\ge n_Q).
\]

The constants depend only on $Q$, the embedding and the density bounds $m,M$. For Lebesgue-almost every ordered pair $(a,b)\in(\inter K)^2$, the entire segment $[a,b]$ lies in $G$. Taking the compact set $Q=[a,b]$ gives the bound with constants that may depend on the endpoints.
\end{theorem}

For a surface, the exponent is $1/2$ whether the surface lies in $\R^3$, $\R^4$ or $\R^5$. Section~\ref{main:mechanism} proves the bound at regular queries, and Section~\ref{app:embedded-proof} completes the argument where the contacts change. Section~\ref{app:lean} describes the Lean proofs of all seventeen numbered results.

\paragraph{Relation to prior work.}

De Castro and Devillers~\cite[p.~435, Conjecture~2]{CastroDevillers2013} conjectured a bound $1+|s|F(n)$ inside the convex hull for uniform sites on a bounded manifold, with $F(n)=O(n^{1/\delta})$. Their experiments used a randomized visibility walk. Theorem~\ref{thm:manifold-generic} counts cells crossed by the straight segment. On each compact $Q\subset G$, the same $C_Q$ and $n_Q$ work for all segments, regardless of length. For almost every interior endpoint pair the entire segment lies in $G$, so taking $Q=s$ allows both to depend on $s$.

Attali, Boissonnat and Lieutier~\cite[Theorem~22]{AttaliBoissonnatLieutier2003} bounded the total number of tetrahedra by $O(n\log n)$ for controlled samples on smooth surfaces in $\R^3$ satisfying their genericity hypotheses. They explicitly exclude the cylinder, where one sphere can touch along a circle. For Poisson samples of mean size $\lambda$ on generic smooth surfaces, Devillers and Dum\'enil~\cite[Theorem~3.7]{DevillersDumenil2019} obtained expected size $O(\lambda\log^2\lambda)$, and Dum\'enil~\cite[Theorem~18.6]{Dumenil2022} obtained linear expected size under his geometric hypotheses. On a circular cylinder, Erickson's well-spaced construction gives $\Omega(n^{3/2})$ tetrahedra~\cite[Sec.~2]{Erickson2003Nice}. For independent uniform sites on the lateral surface, Devillers, Erickson and Goaoc~\cite[Sec.~4]{DevillersEricksonGoaoc2008} proved expected size $\Theta(n\log n)$. All these results count the entire triangulation.

Bose and Devroye~\cite[Theorem~1]{BoseDevroye2007} studied the expected maximum over lines chosen after sampling in the plane. Shewchuk~\cite[p.~339]{Shewchuk2004} credits Amenta with asking whether one line can meet the interiors of more than linearly many Delaunay tetrahedra in $\R^3$. His examples give $\Theta(n^2)$ crossings there and $\Theta(n^{\lceil d/2\rceil})$ in each fixed dimension $d$. Here the query is fixed before sampling.

For sites uniform in a planar body $K$ of unit area, Devroye, M\"ucke and Zhu~\cite{DevroyeMuckeZhu1998} obtained $O(1+|s|\sqrt n)$ when $\dist(s,\partial K)\ge3\sqrt{\log n/n}$, where $\dist$ denotes minimum Euclidean distance and $\|\cdot\|$ the Euclidean norm. M\"ucke, Saias and Zhu~\cite[Theorem~2]{MuckeSaiasZhu1999} proved a bound with a logarithmic factor in $\R^3$. Hemsley~\cite[Theorem~3.7 and Remark~3.8]{Hemsley2014} stated an arbitrary-dimensional bound via a homogeneous Poisson model and de-Poissonization.

\section{Counting cells in a solid body}\label{sec:model}

The starting cell and the internal facets make different contributions to a walk. We first relate the two counts and then estimate the expected number of facet crossings when sites fill a solid body.

Figure~\ref{fig:two-walks} uses two sets of 80 sites in the same solid ellipsoid and on its boundary. The section on the ellipsoidal slab in \nolinkurl{experiments/constructions/README.md} gives the seeds, cutting planes, segment endpoints and geometric checks for the two illustrated tetrahedra in each sample. The reference measure is normalized Lebesgue volume in Proposition~\ref{prop:volume} and normalized intrinsic volume in~\eqref{eq:sampling-law}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
\(d,\ \delta\) & Ambient dim.\ (\(d\ge1\) volume; \(d\ge2\) manifold) and intrinsic dim.\ (\(1\le\delta<d\))\\
\(V,\ K,\ \inter K\) & Embedded manifold, convex hull \(K=\conv V\) (or body \(K\)), interior \(\inter K\)\\
\(s,\ |s|\) & Fixed query segment in \(\inter K\) and its Euclidean length\\
\(N_n(s),\ \Xi_n(s)\) & Number of \(d\)-simplices whose interiors meet \(s\); number of internal facets crossed\\
\(\mu,\ m,\ M\) & Sampling law on \(K\) or \(V\) and its density bounds in~\eqref{eq:sampling-law}\\
\(L_V,\ L_n\) & Lower-hull heights of the lifted manifold \(V\) and of the \(n\) sites\\
\(g_B,\ Z_B\) & Sphere power \(\|p-c\|^2-R^2\), contacts \(\{p\in V:g_B(p)=0\}\)\\
\(W,\ \mathcal R,\ G\) & Span of contact tangents and chords; regular set; open set in Theorem~\ref{thm:manifold-generic}\\
\(\HH^{d-1}\) & \((d-1)\)-dimensional Hausdorff measure\\
\(U_t(q)\) & Thin axial query window around \(q\) (Section~\ref{app:product-proof})\\
\(H_u,\ P_\tau\) & Screw motion and moving-sphere power (Section~\ref{sec:quartic-curve})\\
\bottomrule
\end{tabular}
\end{center}

In either setting, the Delaunay triangulation lives in \(\R^d\), so its full-dimensional simplices have \(d+1\) vertices and facets of dimension \(d-1\). The variable \(N_n(s)\) counts the \(d\)-simplices whose interiors meet \(s\). Before choosing \(s\), fix a measurable rule that triangulates each cospherical Delaunay cell using its sampled vertices and agrees on shared faces. For instance, perturb the lifted heights of the indexed sites from \(\|X_i\|^2\) to \(\|X_i\|^2+\varepsilon^i\) and take the projected lower facets for sufficiently small \(\varepsilon>0\). The finitely many determinant signs stabilize as \(\varepsilon\) decreases to zero. Each nonzero unperturbed sign persists, and the coefficients of the perturbation resolve ties above affinely independent base vertices. This gives a measurable refinement of the original subdivision. For four sites on a circle, the rule retains the two triangles on opposite sides of one diagonal. Write \(P\) for the convex hull of the \(n\) sites; if \(\dim P<d\), no full-dimensional cell exists and \(N_n(s)=0\). For the crossing identity, suppose \(s\) has positive length, neither endpoint lies on a facet, and every facet met by \(s\) is crossed transversely through its relative interior (its interior within the facet's own affine hyperplane). Because \(P\) is convex, \(s\cap\inter P\) is a single interval whenever it is nonempty. Thus the segment enters \(\inter P\) at most once and gains one new simplex at each internal facet crossing between two simplices. Each such facet is shared by two \(d\)-simplices. Writing \(\Xi_n(s)\) for the number of internal facets crossed by \(s\) gives
\begin{equation}
 N_n(s)=\one\{s\cap\inter P\ne\varnothing\}+\Xi_n(s),
 \label{eq:count}
\end{equation}
where the indicator \(\one\{s\cap\inter P\ne\varnothing\}\) equals one if \(s\) enters \(\inter P\) and zero otherwise, accounting for the first simplex visited. Every upper bound below counts intersections with simplex interiors as defined here, and every lower bound verifies that \(s\) passes through the interiors of the counted simplices.

\subsection{Sites sampled in the volume}\label{app:volume-proof}
Translating a facet along $s$ accounts for the factor $|s|$. The probability that the circumball is empty supplies the length scale $n^{-1/d}$.

\begin{proposition}\label{prop:volume}
Given a compact convex body $K\subset\R^d$ with nonempty interior, $d\ge1$, draw $n\ge1$ independent sites from a common law on $K$. Suppose that any measurable subset occupying a fraction $v$ of the volume of $K$ receives probability between $m_0v$ and $M_0v$, where $0<m_0\le1\le M_0<\infty$. Fix $A>0$. Every segment $s\subset K$ fixed before sampling with $\dist(s,\partial K)\ge A n^{-1/d}$ satisfies
\[
 \E N_n(s)\le 1+C_A |s|n^{1/d},
\]
where $C_A>0$ depends only on $A,d,K,m_0,M_0$. On each compact $Q\subset\inter K$, a single constant works for all $n\ge1$ and all fixed segments $s\subset Q$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:volume}]
If \(|s|=0\), the segment meets at most one simplex interior, and if \(n\le d\) there are no full-dimensional simplices at all. We may therefore assume \(\ell=|s|>0\) and \(n\ge d+1\). The density bounds with respect to Lebesgue measure are \(m=m_0/\operatorname{vol}_d(K)\) and \(M=M_0/\operatorname{vol}_d(K)\), so every measurable region \(W\subset K\) of volume \(w\) has probability between \(mw\) and \(Mw\). In dimension \(d=1\), each interval visited after the first requires a sampled site inside \(s\), and the expected number of sites in \(s\) is at most \(Mn\ell\).

Suppose now that \(d\ge2\). Because the sampling law is absolutely continuous with respect to Lebesgue measure, almost surely no \(d+1\) sites lie in a hyperplane and no \(d+2\) lie on a sphere, so the Delaunay triangulation is unique and simplicial. Moreover, since \(s\) is fixed in advance, almost surely neither endpoint lies on a hyperplane spanned by \(d\) sites and the line through \(s\) misses every \((d-2)\)-dimensional affine subspace spanned by \(d-1\) sites. Thus \(s\) crosses every facet it meets transversely through its relative interior. The crossing identity~\eqref{eq:count} therefore applies almost surely. Even if part of \(s\) leaves the sample hull, every simplex met after the first requires an internal facet crossing. Letting \(I\) count all pairs consisting of a Delaunay simplex and one of its facets meeting \(s\), we obtain \(N_n(s)\le 1+I\).

Write the vertices of a candidate simplex as \(x,x+z_1,\ldots,x+z_d\), put \(r=\max_i\|z_i\|\), and let \(F=\conv(0,z_1,\ldots,z_{d-1})\). Write \(e\) for the unit direction of \(s\) and \(\kappa_j\) for the volume of the unit ball in \(\R^j\). For fixed displacements, the translations \(x\) for which \(x+F\) meets \(s\) fill the region \(s-F\). Each slice parallel to \(e\) over the projection of \(-F\) has length \(\ell\) when \(e\) is transverse to \(F\). When \(e\) is parallel to \(F\), both volumes below vanish. Thus
\[
 \operatorname{vol}_d(s-F)=\ell\,\operatorname{vol}_{d-1}(\operatorname{proj}_{e^\perp} F)
 \le \ell\,\kappa_{d-1}r^{d-1}.
\]
Indeed \(F\) lies in a ball of radius \(r\) about the origin, as does its projection in \(e^\perp\) (Figure~\ref{fig:volume-crossings}(a)). For the cone in Figure~\ref{fig:volume-crossings}(b), write \(c,R\) for the simplex circumcentre and radius and \(y\in(x+F)\cap s\). Put \(b=\dist(s,\partial K)\) and \(a=\min(r,b)/4\). Starting at \(y\), move a distance \(a\) toward \(c\), stopping at \(c\) if it is closer, and call the resulting point \(z\). This gives \(\|z-y\|\le a\) and \(\|z-c\|\le R-a\) since \(R\ge2a\). Thus \(B(z,a)\) has interior in both \(K\) and the open circumball. At least one vertex \(v\) lies at distance \(r/2\) or more from \(z\), since the simplex contains an edge of length \(r\). Take the disk of radius \(a\) in the hyperplane through \(z\) perpendicular to \(v-z\). By convexity, the cone from \(v\) over this disk lies in both closed bodies. Multiplying its volume by the Lebesgue density lower bound \(m\) gives
\[
 p\ \ge\ \frac{m\kappa_{d-1}}{d}\,a^{d-1}\|v-z\|
 \ \ge\ c_0\,r\min(r,b)^{d-1},
 \qquad c_0=\frac{m\kappa_{d-1}}{2d\,4^{d-1}} .
\]
For the candidate simplex to be Delaunay, all \(n-d-1\) remaining sites must miss this open circumball. Conditional on the candidate vertices, that emptiness event has probability \((1-p)^{n-d-1}\le e^{d+1}e^{-np}\).

Finally, there are \((d+1)\binom{n}{d+1}\le n^{d+1}/d!\) ways to choose an unordered \((d+1)\)-tuple of candidate sites and distinguish one of its facets. Because the change of variables \((x,z_1,\ldots,z_d)\mapsto (x,x+z_1,\ldots,x+z_d)\) has Jacobian one, their joint density is at most \(M^{d+1}\). Integrating over \(x\in s-F\) contributes the factor \(\ell\,\kappa_{d-1}r^{d-1}\). Meanwhile, as \(r\) varies, displacement tuples with \(\max_i\|z_i\|\le r\) fill a product of \(d\) balls of radius \(r\) having volume \(\kappa_d^d r^{d^2}\) and radial volume element \(d^2\kappa_d^d r^{d^2-1}\,dr\). Multiplying by the spatial factor \(\ell r^{d-1}\) and integrating up to \(\diam K\) yields
\[
 \E I\le C\ell n^{d+1}\int_0^{\diam K}
       r^{d^2+d-2}\exp\bigl[-c_0 n r\min(r,b)^{d-1}\bigr]\,dr .
\]
Rescaling lengths via \(t=n^{1/d}r\) and using the margin \(b n^{1/d}\ge A\) bounds this by
\[
 C\ell n^{1/d}\int_0^\infty t^{d^2+d-2}
                 \exp\bigl[-c_0 t\min(t,A)^{d-1}\bigr]\,dt .
\]
For each fixed \(A>0\), the integral converges because for \(t\ge A\) the exponential decays as \(e^{-c_0 A^{d-1}t}\). Combining this bound on \(\E I\) with \(N_n(s)\le 1+I\) proves the inequality; for a compact set \(Q\subset\inter K\), simply set \(A=\dist(Q,\partial K)>0\).
\end{proof}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/volume_crossings.pdf}
\caption{Counting crossings in a solid body. In (a), translating the facet \(F\) by \(x\) makes \(x+F\) meet \(s\) precisely when \(x\) lies in the parallelogram \(s-F\); every horizontal section through its interior has length \(|s|\), and its height \(h\) is the length of the projection of \(F\) perpendicular to \(s\). In (b), the upper dashed arc of the circumcircle extends outside \(K\), while the disk \(B(z,a)\) sits inside both the circumdisk and \(B(y,2a)\subset K\). Joining a diameter of \(B(z,a)\) to the distant vertex \(v\) gives the shaded triangle, the planar version of the empty cone used in the proof.}
\label{fig:volume-crossings}
\end{figure}

When sites are sampled on a manifold $V$, the solid cone may miss $V$ entirely. We now use the points where an empty sphere touches $V$ to locate the vertices of crossed cells.

\section{Tracking empty balls along the walk}\label{main:mechanism}

The classical paraboloid lift of Seidel sends each site $p$ to $(p,\|p\|^2)$. Projecting the lower faces of the convex hull of the lifted sites gives the Delaunay subdivision~\cite[Note~3.2]{EdelsbrunnerSeidel1986} (see also~\cite[Lemma~1 and Theorem~2]{Shewchuk2008}). Our tie rule triangulates any nonsimplicial cells. To find contacts at a query $q\in\inter K$, lift every point of $V$. Let $H=\conv\{(p,\|p\|^2):p\in V\}$ and $h=\min\{t:(q,t)\in H\}$. The minimum exists by compactness. Since $q$ lies inside the projection of $H$, an affine function $\ell$ supports $H$ at $(q,h)$ from below, with $\ell(q)=h$ and $\ell(x)\le t$ for every $(x,t)\in H$.

Write $\ell(x)=2c\cdot x+b$ and set $R^2=\|c\|^2+b$. The vertical gap at $p\in V$ is $g(p)=\|p\|^2-\ell(p)=\|p-c\|^2-R^2\ge0$. In any convex combination of lifted points giving $(q,h)$, the gaps average to zero. Every point with positive weight therefore has gap zero, so $R^2\ge0$. This gap is the \emph{sphere power} of $p$, abbreviated to \emph{power}. For any point in $\R^d$ its sign is positive outside the sphere, zero on it and negative inside.

Thus the open ball misses $V$, and $q$ lies in the convex hull of its contacts $\{p\in V:g(p)=0\}$. We say this ball \emph{supports} $q$. Conversely, a supporting ball gives $\ell(x)=2c\cdot x+R^2-\|c\|^2$. At a critical point of the distance function it is the centre that lies in the contact hull~\cite{ArnalCohenSteinerDivol2026}. Here the contact hull contains the query, and several balls may support it.

\subsection{Reading the contacts from the lower hull}\label{subsec:lifting}
Figure~\ref{fig:lift} uses a horizontal segment inside an ellipse sampled at 40 boundary sites. The segment crosses 18 internal edges and visits 19 triangles.

With the lift and support of Section~\ref{main:mechanism}, write
\begin{equation}
 L_V(q)=\min\bigl\{h:(q,h)\in\conv\{(p,\|p\|^2):p\in V\}\bigr\}.
 \label{eq:lift}
\end{equation}
Because \(V\) is compact, the lifted convex hull is compact as well, so the minimum is always attained. Repeating this lift for just the \(n\) sampled sites produces a piecewise affine convex function \(L_n\ge L_V\) on their convex hull \(P\). Each full-dimensional lower facet of the lifted sample hull projects orthogonally onto a Delaunay cell in \(\R^d\), and subtracting any affine function from all lifted heights preserves those projected cells (see Brandt and Weinstein~\cite[Definitions~2.3 and~2.5 and Proposition~2.6 of the arXiv version]{BrandtWeinstein2024} for the analogous lifting on a real algebraic variety).

For an affine support \(\ell\) at \(q\), denote the ball constructed in Section~\ref{main:mechanism} by \(B\). The sphere power equals the vertical gap above the supporting graph
\begin{equation}
             g_B(p)=\|p\|^2-\ell(p)=\|p-c\|^2-R^2\ge0,\qquad p\in V .
             \label{eq:gap}
\end{equation}
Thus \(Z_B=\{p\in V:g_B(p)=0\}\) is the contact set and \(q\in\conv Z_B\).

A supporting ball may extend outside \(K\). At \(q\notin V\) at least two distinct contacts are needed to contain \(q\) in their convex hull. At \(q\in V\), the ball of radius zero centred at \(q\) supports \(q\).

Figure~\ref{fig:lift} visualizes this dictionary on the \(40\)-site ellipse walk. Letting \(\ell_q\) denote the supporting line at the midpoint \(q\) of \(s\), the segment inside the shaded triangle of Figure~\ref{fig:lift}(b) corresponds to the highlighted affine segment of \(L_n\) in Figure~\ref{fig:lift}(c). Figure~\ref{fig:lift}(d) then magnifies the vertical excess \(L_n-L_V\), turning each triangle visited along \(s\) into a single smooth arch between crossings.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/paraboloid_lifting.pdf}
 \caption{One walk in the Delaunay triangulation of 40 sites sampled by arclength on \(x^2+y^2/1.6^2=1\). In (a), \(y\) is horizontal, the segment runs from \(y=-0.75\) to \(0.75\) at \(x=0.15\), and its midpoint \(q\) lies on the chord between the two points \(p_-,p_+\) where the supporting circle (centred at \(c_q\)) touches the ellipse. In (b), the open circles mark where the segment enters and leaves the shaded triangle. In (c), follow the corresponding affine piece of the sample height \(L_n\) above \(L_V=1+(1-1/1.6^2)y^2\), where \(\ell_q\) is tangent to \(L_V\) at \(q\). In (d), each arch of the excess \(L_n-L_V\) corresponds to one triangle visited; the inset magnifies only the horizontal spacing of two of the 18 crossings near \(y=-0.60\) by a factor of 500.}
 \label{fig:lift}
\end{figure}

\subsection{Regular queries and witness patches}
Figure~\ref{fig:occupied-arcs} shows where the vertices of triangles meeting a disk inside an ellipse can lie. In arbitrary dimension, a contact is \emph{ordinary} if the Hessian of the power restricted to $V$ is positive definite there, so moving distance $t$ along $V$ raises the power by order $t^2$.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/occupied_arcs.pdf}
\caption{In (a), the dashed circle touches the ellipse at the arrowheads. The hull of one site per purple arc contains the blue disk. In (b), four triangles meet the orange disk of half that radius. Their six vertices lie on the green arcs in this sample. The witnesses bound each such vertex's power relative to the supporting circle. Only sites near its contacts satisfy the bound (Section~\ref{sec:regular-count}).}
\label{fig:occupied-arcs}
\end{figure}

\Needspace{6\baselineskip}
A contact representation of $q$ is \emph{minimal} if the convex hull of its contacts contains $q$ and no proper subset does. For such a representation, let $W$ be the span of its contact tangents and the chords joining its contacts. Call $q\in\inter K$ \emph{regular} if $q\notin V$, every contact of every ball supporting $q$ is ordinary, and $W=\R^d$ for every minimal representation by each such ball. Write $\mathcal R$ for the set of regular queries. Proposition~\ref{prop:shortest} verifies regularity for ellipsoids with a unique shortest axis.

\FloatBarrier
\begin{theorem}\label{thm:manifold-fixed}
Fix integers \(d\ge2\) and \(1\le\delta\le d-1\). Let \(V\subset\R^d\) be a compact \(C^2\) embedded \(\delta\)-manifold without boundary and of full affine span. Write \(K=\conv V\) and let \(\mathcal R\) be the set of regular queries for \(V\). Draw \(n\) sites independently on \(V\) from a common law satisfying~\eqref{eq:sampling-law}. For every compact \(Q\subset\mathcal R\) there are constants \(C_Q>0\) and \(n_Q\in\mathbb N\), depending only on \(V,Q\) and the bounds in~\eqref{eq:sampling-law}, such that every segment \(s\subset Q\) fixed before sampling satisfies
\[
 \E N_n(s)\le C_Q(1+|s|n^{1/\delta})\qquad(n\ge n_Q).
\]
If \((\inter K)\setminus\mathcal R\) has zero \((d-1)\)-dimensional Hausdorff measure, this estimate holds for \(s=[a,b]\) for Lebesgue-almost every ordered pair \((a,b)\in(\inter K)^2\), with constants that may depend on the pair.
\end{theorem}

\paragraph{Idea of the proof.}
Use the witness-and-collector method~\cite[Section~1.2]{DevillersGlisseGoaocThomasse2016}. At scale $t$, the spanning condition lets us choose finitely many patches near the contacts, each of sampling mass at least $ct^\delta$. One site per patch encloses a ball of radius proportional to $t$ around $q$. The witnesses have power $O(t^2)$, so over the inner half of that ball the slope of a sample cell plane differs from the supporting slope by $O(t)$. Comparing a vertex with one further witness near the minimum in its contact chart bounds the distance $D$ to that minimum by $cD^2\le C(t^2+tD)$. Thus all possible vertices lie in patches of total mass $O(t^\delta)$.

For $t=(u/n)^{1/\delta}$, the probability of missing a witness or collecting more than $Cu$ sites is $O(e^{-cu})$ for large fixed $C$. The collected sites span at most $O(u^{d+1})$ simplices. Summing these bounds over scales gives a constant expected count in a ball of radius proportional to $n^{-1/\delta}$. One ball covers the start of $s$, and $O(|s|n^{1/\delta})$ further balls cover the rest. Summing their expected counts gives the bound. If one ball supports every point of $s$, witnesses at its endpoints enclose all of $s$ at once and the expected count stays bounded. The almost-every-pair conclusion follows because almost every line misses a set of zero $\HH^{d-1}$ measure. The proof appears in Section~\ref{sec:regular-count}.

\subsection{Localization near the contacts}\label{sec:manifold-mechanism}
Why should the spacing of sampled sites on a manifold \(V\) govern a Delaunay walk that travels far from \(V\)? Take a ball of small radius \(t\) in a coordinate chart of \(V\). Its coordinate volume is proportional to \(t^\delta\), and on a small enough chart the Jacobian converting coordinate volume to intrinsic volume lies between two positive constants. Covering compact \(V\) by finitely many such charts shows that each resulting patch occupies a fraction of total intrinsic volume of order \(t^\delta\). Under~\eqref{eq:sampling-law}, the probability that one site lands in the patch, called its \emph{sampling mass}, is likewise of order \(t^\delta\). At scale \(t=n^{-1/\delta}\), a patch therefore holds order one site on average. Section~\ref{sec:patch-count} formalizes a witness-and-collector lemma showing that if sites in a few witness patches force all vertices of nearby simplices into a small collector region, the expected local cell count stays bounded. Section~\ref{sec:contact-span} identifies the contact conditions on \(V\) that make this localization work both at regular queries and across codimension-one switches, and Section~\ref{sec:examples-higher} illustrates both regimes on explicit embeddings.

\subsubsection{Counting with occupied patches}\label{sec:patch-count}
Because no Delaunay simplex can hold a sampled site inside its open circumball, placing sites in a few well-chosen patches near a query \(q\) constrains where any nearby simplex's vertices can sit. In the witness-and-collector framework~\cite[Section~1.2]{DevillersGlisseGoaocThomasse2016}, we fix a bounded number of deterministic \emph{witness} patches on \(V\) and a small \emph{collector} region. Whenever every witness patch receives at least one site, every vertex of every simplex meeting a small ball around \(q\) must fall inside the collector. At the single scale \(t=n^{-1/\delta}\), a witness patch still stays empty with constant probability. To control the expectation, we test a continuous family of larger scales \(v=u/n\). As \(u\) grows, the collector mass scales polynomially in \(u\), whereas the chance of missing a witness patch decays exponentially in \(u\). This same lemma will later power the counterexample bounds in Section~\ref{sec:elliptic-product}.

Figure~\ref{fig:occupied-arcs}(a) illustrates the occupancy condition: the convex hull of four witnesses encloses a disk around \(q\). For a regular query, the height comparison in Section~\ref{sec:regular-count} confines the vertices of every simplex meeting a smaller disk to the collector. If that collector contains \(m\) sites in the plane, it supplies at most \(\binom m3\) triangles. The four triangles in the particular sample of Figure~\ref{fig:occupied-arcs}(b) use six distinct sites on the two green arcs. The same counting argument applies to the transported cells of Section~\ref{sec:elliptic-product} once their vertices have been confined to a collector.

\begin{lemma}\label{lem:window-count}
For integers \(d,n\ge1\), draw \(n\) sites independently from a common probability measure \(\mu\) on \(\R^d\). In any measurable triangulation with vertices among these sites, let \(M_n\) count the closed \(d\)-simplices that meet a fixed set \(D_n\subset\R^d\), and assume this count is measurable. Fix \(a,A,v_0>0\) and a positive integer \(J\). Suppose that at every scale \(1/n\le v\le v_0\), there exist at most \(J\) deterministic measurable patches, each of \(\mu\)-mass at least \(av\), and a deterministic measurable region of \(\mu\)-mass at most \(Av\). Assume that whenever all these patches contain sampled sites, every vertex of every counted simplex lies in the region. Then \(\E M_n\le C(d,a,A,J,v_0)\).
\end{lemma}

\begin{proof}
Fix \(1\le u\le nv_0\) and set \(v=u/n\). A patch of \(\mu\)-mass at least \(av\) is missed by all \(n\) independent sites with probability at most \((1-av)^n\le e^{-nav}=e^{-au}\). Meanwhile, the number \(Y\) of sites falling in the collector region is binomial with mean at most \(n(Av)=Au\), so \(\E e^Y\le\exp((e-1)Au)\), and Markov's inequality gives \(\Prob\{Y>((e-1)A+1)u\}\le e^{-u}\). Whenever every witness patch is occupied and \(Y\le((e-1)A+1)u\), at most \(\binom{Y}{d+1}\le Y^{d+1}\) simplices can be formed from sites in the region. Setting \(B_0=((e-1)A+1)^{d+1}\) and taking a union bound over the at most \(J\) empty-patch events and the upper tail of \(Y\) yields
\[
 \Prob\{M_n>B_0 u^{d+1}\}\le J e^{-au}+e^{-u}\qquad(1\le u\le nv_0).
\]
Now put \(B=\max\bigl\{B_0,\,v_0^{-(d+1)}\bigr\}\). Whenever \(u>nv_0\), we have \(Bu^{d+1}>n^{d+1}\ge M_n\), so \(\Prob\{M_n>Bu^{d+1}\}=0\) and the tail bound holds for all \(u\ge1\):
\[
 \Prob\{M_n>B u^{d+1}\}\le J e^{-au}+e^{-u}\qquad(u\ge1).
\]
Integrating this stretched-exponential tail over \(u\) bounds \(\E M_n\) by a constant depending only on \(d,a,A,J,v_0\). The same tail integration also bounds every higher moment \(\|M_n\|_p=(\E|M_n|^p)^{1/p}\le C(d,a,A,J,v_0,p)\) for \(1\le p<\infty\).
\end{proof}

In particular, for the sampling law and open set \(G\) of Theorem~\ref{thm:manifold-generic}, fix \(1\le p<\infty\) and a compact subset \(Q\subset G\). Applying Minkowski's triangle inequality for \(\|\cdot\|_p\) to the sum of cell counts over the covering balls gives \(\|N_n(s)\|_p\le C_{Q,p}(1+|s|n^{1/\delta})\) for every segment \(s\subset Q\) fixed before sampling and all \(n\ge n_Q\).

\subsubsection{Which directions the contacts cover}\label{sec:contact-span}
To turn supporting balls into witness patches and collectors, the power of a supporting ball must grow cleanly away from each contact, and the directions available at those contacts must span \(\R^d\). Call a contact point \(p\) of a supporting ball with centre \(c\) \emph{ordinary} if the squared-distance function \(x\mapsto \|x-c\|^2\), written in local coordinates on \(V\), has a positive definite Hessian at \(p\), meaning that \(V\) curves strictly away from the sphere in every tangent direction. Because every contact minimizes this function on \(V\), its Hessian is always positive semidefinite; we call the contact \emph{degenerate} if the Hessian has a zero eigenvalue. Near an ordinary contact, moving distance \(t\) along \(V\) increases the power by order \(t^2\), which traps distant cell vertices.

Next examine the directions around \(q\) generated by a supporting ball \(B\) at \(q\). Choose a set of contacts of \(B\) whose convex hull contains \(q\), and call this representation \emph{minimal} if no proper subset still contains \(q\) in its convex hull. Its contact points \(p_1,\ldots,p_j\) are affinely independent, so \(q=\sum_{i=1}^j\lambda_i p_i\) with unique strictly positive weights \(\lambda_i>0\) summing to one. Moving any contact \(p_i\) slightly along \(V\) shifts this convex combination along a vector in the tangent space \(T_{p_i}V\), while keeping contacts fixed and shifting weights moves it parallel to the chords \(p_i-p_1\). Together, these infinitesimal moves span the linear subspace
\[
 W=\operatorname{span}\bigl(T_{p_1}V,\ldots,T_{p_j}V,\,
                         p_2-p_1,\ldots,p_j-p_1\bigr),
\]
where each tangent space is translated to the origin. Call an interior query \(q\in\inter K\) \emph{regular} if \(q\notin V\), every contact of every supporting ball at \(q\) is ordinary (even contacts unused in a particular representation), and every minimal representation by contacts of any supporting ball at \(q\) satisfies \(W=\R^d\). Write \(\mathcal R\) for the set of all regular queries.

\paragraph{Comparing the sample height with a support.}
Both Section~\ref{sec:regular-count} and our later analysis of contact switches and axial slices rest on a simple height-comparison lemma for lower convex hulls. Assign each site \(x\) in a finite set a real height \(H(x)\), and write \(L_n\) for the piecewise affine height of the lower hull of the lifted sites \((x,H(x))\). Over any full-dimensional projected cell, \(L_n\) agrees with an affine function \(\phi\). Call an affine function \(\ell\colon\R^d\to\R\) a \emph{support} if \(\ell(x)\le H(x)\) at every site \(x\), and define its \emph{gap} at \(x\) by \(g(x)=H(x)-\ell(x)\ge0\). In our Delaunay lift \(H(x)=\|x\|^2\), a supporting ball \(B\) defines an affine support \(\ell_B\) via~\eqref{eq:gap} whose gap \(g_B(x)\) is precisely the power of \(B\) at \(x\).

Suppose \(L_n\) stays within vertical height \(M\) of a support \(\ell\) across a ball \(B(x_0,r)\). Because \(\phi\ge\ell\) at \(x_0\) yet \(\phi\le\ell+M\) on the entire sphere of radius \(r\) around \(x_0\), the affine cell height \(\phi\) can tilt relative to \(\ell\) by slope at most \(M/r\), as shown in Figure~\ref{fig:gap-comparison}(a). Near a point where the supporting ball switches from one contact set to another, \(L_n\) instead stays within height \(M\) of the maximum \(\max(\ell_-,\ell_+)\) of two extreme supports. Lemma~\ref{lem:powers}(c) shows that \(\phi\) still stays within slope \(M/r\) of a suitable convex combination of \(\ell_-\) and \(\ell_+\) (Figure~\ref{fig:gap-comparison}(b)), which will later confine cell vertices even when \(B(x_0,r)\) straddles an interface of contact switch.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/gap_comparison.pdf}
 \caption{How a height bound controls the slope of a cell. In (a), subtracting the support \(\ell\) places \(L_n\) in a strip of height \(M\) over an interval of radius \(r\), limiting the cell slope to \(\pm M/r\). In (b), the upper bound follows the higher of \(\ell_-\) and \(\ell_+\); arrows mark the cell line \(\phi\) and a convex combination \(\ell\) of the supports, whose slopes match in this illustration while the lemma allows a discrepancy of at most \(M/r\).}
 \label{fig:gap-comparison}
\end{figure}

\begin{lemma}\label{lem:powers}
Fix an integer \(d\ge1\) and a finite set of sites in \(\R^d\) with full affine span and assigned real heights \(H\). Let \(x_0\) lie in a full-dimensional cell of the projected lower hull, and let \(\phi\) be the affine height on that cell. Fix \(M\ge0\). In (b) and (c), assume that the closed ball \(B(x_0,r)\) of radius \(r>0\) lies in the convex hull of the sites.
\begin{enumerate}
\item[(a)] Let \(\ell\) be a support and \(p\) a vertex of the cell. If \(L_n\le\ell+M\) at the point \(x_0+\lambda(p-x_0)\) for some \(0<\lambda\le1\), then \(g(p)\le M/\lambda\).
\item[(b)] If \(\ell\) is a support and \(L_n\le\ell+M\) on \(B(x_0,r)\), then \(\|\nabla(\phi-\ell)\|\le M/r\). In particular, \(g(p)\le g(x)+(M/r)\|p-x\|\) for every cell vertex \(p\) and every sampled site \(x\).
\item[(c)] If \(L_n\le\max(\ell_-,\ell_+)+M\) on \(B(x_0,r)\) for two supports \(\ell_-,\ell_+\), there is a convex combination \(\ell\) of them for which both conclusions of (b) hold.
\end{enumerate}
\end{lemma}

\begin{proof}
For any support \(\ell\), set \(f=\phi-\ell\). Because \(\phi\) defines a lower supporting face of the lifted sites, we have \(\phi\le L_n\) on the sample hull and \(\phi(x_0)=L_n(x_0)\ge\ell(x_0)\), whence \(f(x_0)\ge0\). At any site \(x\), we have \(\phi(x)\le H(x)\) with equality at cell vertices, so \(f(x)\le g(x)\) with equality at vertices of the cell. In (a), affinity of \(f\) therefore gives \(M\ge f(x_0+\lambda(p-x_0))=(1-\lambda)f(x_0)+\lambda g(p)\); dropping the nonnegative first term yields \(g(p)\le M/\lambda\).

For (b) and (c), write \(\Psi=\max(\ell_-,\ell_+)\), taking \(\ell_-=\ell_+=\ell\) in (b). We know \(\phi(x_0)\ge\Psi(x_0)\) and \(\phi(x_0+re)\le\Psi(x_0+re)+M\) for every unit vector \(e\in\R^d\). Pick an index \(\sigma\in\{-,+\}\) attaining \(\Psi(x_0+re)=\ell_\sigma(x_0+re)\). Using \(\Psi(x_0)\ge\ell_\sigma(x_0)\) gives \(\Psi(x_0+re)-\Psi(x_0)\le r\,\nabla\ell_\sigma\cdot e\), so comparing the inequalities at \(x_0\) and \(x_0+re\) and dividing by \(r\) yields
\[
 \nabla\phi\cdot e\le \max\{\nabla\ell_-\cdot e,\nabla\ell_+\cdot e\}+M/r
 \qquad\text{for every unit vector } e.
\]
Now let \(\gamma\) be the orthogonal projection of \(\nabla\phi\) onto the line segment between \(\nabla\ell_-\) and \(\nabla\ell_+\). If \(\gamma\ne\nabla\phi\), choose the unit vector \(e=(\nabla\phi-\gamma)/\|\nabla\phi-\gamma\|\). By convexity, neither endpoint \(\nabla\ell_\pm\) has a larger inner product with \(e\) than \(\gamma\) does, so the inequality above forces \(\|\nabla\phi-\gamma\|\le M/r\). The same bound holds trivially when \(\gamma=\nabla\phi\). Writing \(\gamma\) as a convex combination of \(\nabla\ell_-\) and \(\nabla\ell_+\) defines the convex-combination support \(\ell\) with \(\nabla\ell=\gamma\), so \(\|\nabla f\|\le M/r\). Finally, for any cell vertex \(p\) and any site \(x\),
\[
 g(p)=f(p)\le f(x)+\frac{M}{r}\|p-x\|\le g(x)+\frac{M}{r}\|p-x\|.\qedhere
\]
\end{proof}

\subsection{From spanning contacts to a local count}\label{sec:regular-count}
To prove Theorem~\ref{thm:manifold-fixed}, fix a compact set \(Q\subset\mathcal R\) of regular queries. First we show that the supporting balls over \(Q\) form a compact family and that \(\mathcal R\) is open. Next, for each \(q\in Q\) and scale \(t>0\), we place \(2\delta\) signed witness patches around each contact in a minimal representation so that picking one site per patch encloses a uniform ball \(B(q,\gamma t)\), and we add one patch around each continued local minimum of power. Lemma~\ref{lem:powers}(b) then forces all vertices of any simplex reaching \(B(q,\gamma t/2)\) into those \(O(t)\)-balls. Lemma~\ref{lem:window-count} bounds the local expected cell count, and covering a fixed segment gives the first bound. We then show why almost every pair of interior endpoints determines a segment that stays in the regular set when its complement has zero \(\HH^{d-1}\) measure.

\begin{proof}[Proof of Theorem~\ref{thm:manifold-fixed}]
First check that the family of pairs \((q,B)\), where \(q\in Q\) and \(B=B(c,R)\) is a supporting ball at \(q\), is compact. Each such ball defines via~\eqref{eq:gap} an affine support \(\ell(x)=\ell(q)+2c\cdot(x-q)\) with \(\ell(q)=L_V(q)\) and \(\ell(x)\le L_V(x)\) on \(K\). Because \(Q\) is compact inside \(\inter K\), some fixed radius \(r_0>0\) satisfies \(B(q,r_0)\subset K\) for all \(q\in Q\). Testing \(\ell(x)\le L_V(x)\) at \(x=q+r_0 c/\|c\|\) bounds \(2r_0\|c\|\le\max_K L_V-\min_K L_V\), so \(c\) stays bounded, and contact with compact \(V\) bounds \(R\) as well. Given any convergent sequence \((q_k,c_k,R_k)\to(q,c,R)\), the open interior of the limiting ball still misses \(V\). Extracting a convergent subsequence of Carath\'eodory representations (expressing each \(q_k\) as a convex combination of at most \(d+1\) contacts of \(B_k\)) places \(q\) in the convex hull of contacts of the limiting ball, which therefore supports \(q\).

\paragraph{Why regular queries form an open set.}
Let \(q\in\mathcal R\). Because \(V\) is compact and \(q\notin V\), every sufficiently close point \(q'\) also misses \(V\). Suppose for contradiction that points \(q_k\to q\) failed regularity. If \(q_k\) had a supporting ball \(B_k\) with a degenerate contact \(p_k\in V\), compactness above would extract a convergent subsequence to a supporting ball \(B\) at \(q\) touching \(V\) at a limiting contact \(p\). The Hessian of the power restricted to \(V\) would then inherit a zero eigenvalue at \(p\), contradicting regularity of \(q\). Otherwise, each \(q_k\) admits a supporting ball \(B_k\) and a minimal representation \(q_k=\sum_{i=1}^j\lambda_{k,i}p_{k,i}\) whose contact tangents and chords are orthogonal to some unit vector \(v_k\in\R^d\). Passing to a subsequence with fixed size \(j\) and limits \(B_k\to B\), \(p_{k,i}\to p_i\), \(\lambda_{k,i}\to\lambda_i\), and \(v_k\to v\), every contact \(p_i\) with limiting weight \(\lambda_i>0\) stays a contact of \(B\) satisfying \((p_i-q)\cdot v=0\) and \(T_{p_i}V\perp v\). Merging equal limit points and dropping zero-weight terms writes \(q\) as a positive convex combination of contacts of \(B\); extracting a minimal subset gives a minimal representation at \(q\) orthogonal to \(v\), again contradicting \(q\in\mathcal R\). Hence \(\mathcal R\) is open.

\paragraph{Enclosing the query.}
Fix \(q\in Q\) and a supporting ball \(B=B(c,R)\) at \(q\), and write \(q=\sum_{i=1}^m\lambda_i p_i\) as a minimal representation by contacts of \(B\), with \(\lambda_i>0\) and \(\sum_i\lambda_i=1\). Near each contact \(p_i\), write \(V\) locally as a \(C^2\) graph over \(T_{p_i}V\) centred at \(p_i\), and choose an orthonormal basis \(e_1,\ldots,e_\delta\) of \(T_{p_i}V\). At small scale \(t>0\), place \(2\delta\) witness patches on \(V\) around \(p_i\) as the graph images of tangent balls of radius \(\varepsilon t\) centred at \(\pm t e_j\) (\(1\le j\le\delta\)). For a small fixed \(\varepsilon>0\), each patch has sampling mass at least \(at^\delta\) by~\eqref{eq:sampling-law}. Moreover, tangency at \(p_i\) keeps every patch point within distance \(O(t)\) of \(p_i\) with power \(g_B\le At^2\). We claim that for a uniform constant \(\gamma>0\) independent of \(q\in Q\), \(B\) and small \(t\), picking one site from each of these \(2\delta m\) witness patches forces their convex hull to contain \(B(q,\gamma t)\).

To verify this inclusion, it suffices by convex separation to show that for every unit direction \(v\in\R^d\), at least one chosen site \(x\) satisfies \(v\cdot(x-q)\ge\gamma t\). Because we place patches in both directions \(\pm t e_j\) at every contact \(p_i\) regardless of how small \(\lambda_i\) is, some signed basis vector at \(p_i\) has inner product at least \(t\|\operatorname{proj}_{T_{p_i}V}v\|/\sqrt\delta\) with \(v\). Moving within the tangent ball of radius \(\varepsilon t\) alters the projection by at most \(\varepsilon t\|\operatorname{proj}_{T_{p_i}V}v\|\), and normal bending of the graph costs at most \(Ct^2\). Fixing \(\varepsilon<1/(2\sqrt\delta)\) yields a constant \(b>0\) such that the largest displacement from \(q\) in direction \(v\) among witness sites near \(p_i\) is at least
\[
 v\cdot(p_i-q)+b t\,\|\operatorname{proj}_{T_{p_i}V}v\|-Ct^2.
\]
Suppose for contradiction that no uniform \(\gamma>0\) works at arbitrarily small scales. Then there exist queries \(q_k\in Q\), supporting balls \(B_k\), scales \(t_k\to0\), and unit vectors \(v_k\) making this lower bound at most \(o(t_k)\) for every \(i\). Multiplying by \(\lambda_{k,i}>0\), summing over \(i\), and dividing by \(t_k\) cancels the chord terms (since \(\sum_i\lambda_{k,i}(p_{k,i}-q_k)=0\)) and leaves
\[
 b\sum_i\lambda_{k,i}\|\operatorname{proj}_{T_{p_{k,i}}V}v_k\|\le Ct_k+o(1).
\]
Extracting a convergent subsequence of queries, balls, contacts, weights and unit vectors \(v_k\to v\) forces \(v\perp T_{p_i}V\) at every contact with positive limiting weight \(\lambda_i>0\). Returning to the original per-contact inequality, dropping the nonnegative tangential term and letting \(t_k\to0\) directly yields \(v\cdot(p_i-q)\le0\) for all those contacts; because their \(\lambda_i\)-weighted average vanishes, every term with \(\lambda_i>0\) vanishes individually. Grouping coinciding positive-weight limits and extracting a minimal subset produces a minimal representation at the limit query \(q\in Q\) orthogonal to \(v\), contradicting \(q\in\mathcal R\). The exact same argument applies inside a hyperplane when sites are projected orthogonally onto it and the contact directions span it, a fact we use in Section~\ref{sec:pencil}.

\paragraph{Confining the vertices.}
For any fixed supporting ball \(B_0\) at \(q_0\in Q\), every contact is ordinary, so contacts are isolated in compact \(V\) and hence finite in number. Around each contact of \(B_0\), the implicit function theorem continues the local minimum of \(g_B\) to a unique local minimum \(z_i=z_i(B)\) depending \(C^1\) on the ball parameters for all balls \(B\) near \(B_0\), obeying a uniform quadratic bound
\[
 a_i+c\|p-z_i\|^2\le g_B(p)\le a_i+C\|p-z_i\|^2,\qquad a_i=g_B(z_i).
\]
For every supporting ball \(B\) in this neighbourhood, \(g_B\ge0\) on \(V\) forces \(a_i\ge0\), and outside these finitely many charts \(g_B\) stays bounded above zero by a positive constant. Covering the compact family of supporting pairs \((q,B)\) over \(Q\) by finitely many such neighbourhoods gives uniform constants \(c,C,A,a,\gamma\) and a uniformly bounded number of charts. Around \emph{each} continued minimum \(z_i\), place one more witness patch of radius \(t\) (even when \(a_i>0\), as that minimum may become a contact at a nearby query).

Now fix \(q\in Q\) and a supporting ball \(B\) at \(q\), and suppose all witness patches around its minimal contacts and continued minima \(z_i\) contain sites. Let a Delaunay simplex meet \(B(q,\gamma t/2)\) at \(x_0\), so \(B(x_0,\gamma t/2)\subset B(q,\gamma t)\). Since the enclosing witness sites have power \(g_B\le At^2\), interpolating their heights on \(B(q,\gamma t)\) gives \(L_n\le\ell_B+At^2\) on \(B(x_0,\gamma t/2)\) (Figure~\ref{fig:occupied-arcs}(a) illustrates the enclosure in the plane). Lemma~\ref{lem:powers}(b) then yields \(g_B(p)\le g_B(x)+Ct\|p-x\|\) for every simplex vertex \(p\) and every site \(x\). Taking \(x\) as an enclosing witness site gives \(g_B(p)=O(t)\) by compactness of \(V\), falling below the positive outside-chart threshold for small \(t\). Hence \(p\) lies in one of the charts, say around \(z_i\). Taking \(x\) inside the patch of radius \(t\) at \(z_i\) (where \(g_B(x)\le a_i+Ct^2\)) and setting \(D=\|p-z_i\|\) yields
\[
 a_i+cD^2\le g_B(p)\le a_i+C(t^2+tD).
\]
Crucially, \(a_i\) cancels from both sides, forcing \(cD^2\le C(t^2+tD)\) and hence \(D\le C't\) uniformly even as \(a_i\to0\). All vertices of any simplex meeting \(B(q,\gamma t/2)\) thus fall inside the balls of radius \(C't\) around the finitely many points \(z_i\) (the two arcs in Figure~\ref{fig:occupied-arcs}(b)), with total sampling mass \(O(t^\delta)\).

\paragraph{Covering the segment.}
For fixed \(q\in Q\), putting \(t=v^{1/\delta}\) for \(1/n\le v\le v_0\) gives witness patches of mass \(\ge av\) and a collector union of mass \(\le Av\) trapping every closed simplex meeting \(D_n=B(q,\gamma n^{-1/\delta}/2)\). Lemma~\ref{lem:window-count} bounds the expected count of such simplices by a uniform constant depending only on \(V,Q\) and~\eqref{eq:sampling-law}. Any segment \(s\subset Q\) is covered by at most \(1+C_Q|s|n^{1/\delta}\) balls of radius \(\gamma n^{-1/\delta}/2\) along \(s\), and summing their expected counts proves the first claim of Theorem~\ref{thm:manifold-fixed}.

\paragraph{Segments that meet a set of zero Hausdorff measure.}\phantomsection\label{proof:segment-avoidance}
Let \(E\subset\inter K\) have zero \((d-1)\)-dimensional Hausdorff measure, and write \(D=\operatorname{diam}K\). For every \(\varepsilon>0\), cover \(E\) by open balls \(B_i\) of radii \(r_i\le1\) with \(\sum_i r_i^{d-1}<\varepsilon\). For a fixed displacement \(v\) of length at most \(D\), the starts \(a\) for which \([a,a+v]\) meets \(B_i\) form the tube \(B_i-[0,v]\). Its volume is at most \(C_d(r_i+D)r_i^{d-1}\), by slicing parallel to \(v\). The pairs \((a,v)\) whose segment meets \(B_i\) form an open set, so we can integrate this bound over \(\|v\|\le D\) and sum over \(i\). In the coordinates \((a,b)=(a,a+v)\), which preserve volume, the pairs whose segment meets \(E\) thus have outer measure at most \(C_{d,D}\varepsilon\). Letting \(\varepsilon\) decrease to zero proves the assertion for all such \(E\). In particular, when \(E=(\inter K)\setminus\mathcal R\) is null, convexity of \(\inter K\) gives \([a,b]\subset\mathcal R\) for almost every pair of interior endpoints. The first part of the theorem then applies with the compact set \(Q=[a,b]\).
\end{proof}

\paragraph{One supporting ball along a segment.}
Suppose one fixed ball \(B\) supports every point of a fixed segment \(s\subset Q\subset\mathcal R\). At scale \(t\), take the \(2\delta\) witness patches around the minimal contacts for each endpoint of \(s\) using that ball \(B\), plus one witness patch at each continued minimum \(z_i\) of \(g_B\). Because the convex hull of those occupied sites encloses both \(B(a,\gamma t)\) and \(B(b,\gamma t)\), by convexity it encloses the entire capsule \(s+B(0,\gamma t)\). Any simplex meeting \(D_n=s\) contains a point \(x_0\in s\) with \(B(x_0,\gamma t)\subset s+B(0,\gamma t)\), so Lemma~\ref{lem:powers}(b) confines all its vertices into the fixed \(O(t)\)-balls around \(z_i\). One call to Lemma~\ref{lem:window-count} with \(D_n=s\) then bounds \(\E N_n(s)\le C_Q\) uniformly for all \(n\ge n_Q\).

\section{Crossing a contact switch}\label{app:embedded-proof}

Two failures of regularity matter along a segment. At a degenerate contact the second derivative of the restricted sphere power vanishes in a tangent direction. At a minimum the third derivative in that direction must then vanish too. For a generic embedding, queries with such a contact have dimension at most $d-2$. A different failure occurs when the tangents and chords of $j$ contacts in a minimal representation fail to span $\R^d$. These queries have dimension at most $d-1-|d-j(\delta+1)|$ (Section~\ref{sec:generic-proof}). Almost every pair of interior endpoints thus gives a segment that avoids degenerate contacts and avoids deficient spans whenever $d\ne j(\delta+1)$. When $d=j(\delta+1)$, however, the second type can form a hypersurface that the segment crosses. For $j=1$ the query is the contact itself, a point of $V$. This is a hypersurface case only for $\delta=d-1$.

At almost every point of such an interface (for $\HH^{d-1}$), the query $q$ is a positive convex combination of base contacts $p_1,\ldots,p_j$. Every ball supporting $q$ touches each base contact, since the nonnegative powers have weighted mean zero. Their tangents and chords span a hyperplane $W$, and $H=q+W$ is tangent to the interface. The supporting centres lie on a line normal to $H$. For a unit normal $v$, a shift of $av/2$ changes the power at $p$ by $-a\,v\cdot(p-p_1)$. Points of $V$ on opposite sides of $H$ bound the allowed shifts from above and below. The two endpoint spheres gain extra contacts on opposite sides of $H$. Otherwise the ordinary minima would persist and the interval would extend. The extra contacts are unique and off $H$ outside a set of zero $\HH^{d-1}$ measure (Section~\ref{sec:resonant-geometry}).

Figure~\ref{fig:sampled-cones} shows how to cover a query $y$ near the interface. It lies between a nearby interface point $q$ and one of its extra contacts. Assume each witness patch contains a site. The base witnesses lie within $O(t^2)$ of $H$. Joining each to a sampled tip on the opposite side cuts $H$ within $O(t^2)$ of its projection. The cuts enclose a disk $D\subset H$ of radius proportional to $t$. The cones from $D$ to the two tips together cover a ball of radius proportional to $t$ about $y$, even across $H$. On this ball the sampled lower hull lies between the maximum of the two endpoint supports and that maximum plus $O(t^2)$ (Section~\ref{sec:pencil}).

\begin{figure}[!htbp]
\centering\includegraphics[width=.94\linewidth]{figures/sampled_cones.pdf}
\caption{Localizing a cell across a contact change. In (a), the diamond marks where $X_iX_-$ meets $H$, within $O(t^2)$ of the orthogonal projection $\pi X_i$. In (b), the cut points enclose a disk $D$ centred at $q$. In (c), the same disk is the base of both cones. The cone with tip $X_+$ covers the part of $B(y,bt)$ above $H$, and the cone with tip $X_-$ covers the shaded cap below $H$ (Section~\ref{sec:pencil}).}
\label{fig:sampled-cones}
\end{figure}

A height error of $O(t^2)$ over a ball of radius proportional to $t$ gives a slope error of $O(t)$. More precisely, in each unit direction the cell slope is at most the larger endpoint slope plus $O(t)$. If the cell gradient lies outside the segment joining the endpoint gradients, test in the direction from its nearest point on the segment. The excess is then the distance to that segment. At each cell vertex, a base witness bounds the power for the interpolated support by $O(t)$. Near an extra contact the opposite support has a positive gap, so its weight is $O(t)$. The regular-case quadratic estimate now confines the cell vertices on both sides of the interface. These neighbourhoods and $\mathcal R$ form $G$. A finite cover gives uniform constants on each compact $Q\subset G$. Since $(\inter K)\setminus G$ has zero $\HH^{d-1}$ measure, almost every pair of interior endpoints gives a segment contained in $G$.

Where can a segment \([a,b]\) leave the regular set \(\mathcal R\) for a generic embedding? Any set of Hausdorff dimension at most \(d-2\) has zero \((d-1)\)-dimensional Hausdorff measure and is missed by \([a,b]\) for almost every pair \((a,b)\in(\inter K)^2\) (page~\pageref{proof:segment-avoidance}). This excludes all queries supported by a sphere with a degenerate contact, whose image in query space has dimension at most \(d-2\). Call a minimal representation \emph{deficient} if its contact directions satisfy \(W\ne\R^d\). Why does the divisibility condition \(d=j(\delta+1)\) single out the only deficient configurations a generic segment can hit? Choosing \(j\ge2\) contacts on a \(\delta\)-manifold together with \(j-1\) convex weights provides \(j\delta+(j-1)=j(\delta+1)-1\) degrees of freedom, while requiring a common tangent hyperplane and sphere imposes a second bound \(2d-j(\delta+1)-1\) (Section~\ref{sec:generic-proof}). The smaller of the two equals \(d-1-|d-j(\delta+1)|\), which stays at most \(d-2\) unless \(d=j(\delta+1)\). A single contact (\(j=1\)) represents only itself, so its queries lie in \(V\cap\inter K\), of dimension at most \(\delta\), which again reaches \(d-1\) only when \(d=1\cdot(\delta+1)\). Whenever \(\delta+1\) does not divide \(d\) (for instance, a curve in \(\R^3\) or a surface in \(\R^4\) or \(\R^5\)), Theorem~\ref{thm:manifold-fixed} therefore already establishes Theorem~\ref{thm:manifold-generic} without any crossing analysis.

In the remaining equality case \(d=j(\delta+1)\), a generic segment can cross the resulting \((d-1)\)-dimensional hypersurface, which we call the \emph{interface}. At a typical point \(q\) of the interface, the \(j\) contacts representing \(q\), called the \emph{base contacts}, provide a hyperplane \(W\) of dimension \(d-1\). Equidistance from the \(j\) base contacts and tangency along their \(\delta\)-dimensional tangent spaces impose \(j-1+j\delta=d-1\) independent linear constraints on the sphere centre. All tangent sphere centres therefore fill a one-dimensional line perpendicular to \(W\), and emptiness cuts out a closed interval on this line. For \(j=1\) on a nonconvex surface in \(\R^3\), a segment inside \(\inter K\) simply crosses \(V\) at \(q\). There the centres sweep the normal line from the largest empty ball on one side of \(T_qV\), through the ball of radius zero at \(q\), to the largest empty ball on the opposite side. For \(j=2\) on a curve in \(\R^4\), Figure~\ref{fig:support-interval} depicts this closed interval of centres explicitly. In both cases, the two endpoint spheres each gain one extra contact, on opposite sides of the affine hyperplane \(q+W\). Sites sampled near those extra contacts supply the missing normal direction on their respective sides, allowing Lemma~\ref{lem:powers}(c) to carry the local bound across the interface (Sections~\ref{sec:surface-crossing}--\ref{sec:pencil}).

\subsection{What changes when one direction is missing?}\label{sec:examples-higher}
To see concretely how an interval of supporting centres opens up when one ambient direction is missing, we compare two explicit embeddings of the unit \(\delta\)-sphere \(S^\delta=\{(x,u)\in\R\times\R^\delta:x^2+\|u\|^2=1\}\). Both embeddings keep the same two marked contacts and differ only by an extra coordinate. For any integer \(\delta\ge1\), we draw \(n\) independent sites on each embedded image from a law satisfying~\eqref{eq:sampling-law}.

\paragraph{Two contacts that enclose an open set of queries.}
Consider first the map into \(\R^{2\delta+1}\) given by
\[
                        F(x,u)=(x,2u,xu).
\]
Because the first coordinate \(x\) and the middle block \(2u\) determine \((x,u)\), \(F\) is a smooth embedding. Its poles are \((x,u)=(\pm1,0)\), whose images are \((\pm1,0,0)\). The identity \(\|F(x,u)\|^2-1=(3+x^2)\|u\|^2\) shows that the unit ball is empty of \(F(S^\delta)\) and touches it only at those two pole images, with positive definite Hessian at both contacts. At \((\pm1,0,0)\), tangent vectors have the form \((0,2v,\pm v)\) for \(v\in\R^\delta\). Thus the two tangent spaces span the last \(2\delta\) coordinate directions, while the chord between the pole images supplies the first direction. Hence \(W=\R^{2\delta+1}\), making the origin \(0\) (the midpoint of the pole chord) a regular query.

Let us check that regularity persists on an open ball around \(0\). For points \(p_1,p_2\in F(S^\delta)\) near the two poles, demanding tangency at \(p_1\) and \(p_2\) imposes one equidistance equation \((p_1-p_2)\cdot c=\tfrac12(\|p_1\|^2-\|p_2\|^2)\) and \(2\delta\) orthogonality equations \((p_i-c)\cdot T_{p_i}F(S^\delta)=0\). At the poles, the coefficient vectors of these \(2\delta+1\) linear equations form a basis of \(\R^{2\delta+1}\). A unique centre \(c(p_1,p_2)\) therefore exists nearby and depends smoothly on \((p_1,p_2)\), while positive Hessians and the positive gap off the poles keep the ball empty. By the same basis property, the map \((p_1,p_2,\lambda)\mapsto(1-\lambda)p_1+\lambda p_2\) has an invertible derivative at the poles with \(\lambda=1/2\). Every query \(q\) in a small neighbourhood of the origin therefore admits such a two-point representation with positive weights. Any supporting sphere at \(q\) must touch both points and agree with this unique sphere. Consequently, Theorem~\ref{thm:manifold-fixed} bounds \(\E N_n(s)\) by \(O(1+|s|n^{1/\delta})\) for every fixed segment \(s\) inside a small closed ball around the origin, giving \(O(1+n|s|)\) for a curve in \(\R^3\) and \(O(1+\sqrt n\,|s|)\) for a surface in \(\R^5\).

\paragraph{Two contacts that leave one direction free.}
Now keep the same poles and tangents in \(\R^{2\delta+1}\), and append one coordinate using the first entry \(u_1\) of \(u\):
\[
                   G(x,u)=(x,2u,xu,u_1\|u\|^2)\in\R^{2\delta+2}.
\]
Because the new coordinate vanishes to third order at the poles, the pole chord and both tangent spaces span only the hyperplane \(\{x_{2\delta+2}=0\}\) in \(\R^{2\delta+2}\). Even so, the origin remains strictly inside \(\conv G(S^\delta)\). Any supporting hyperplane through the origin would have to contain the pole chord and both tangent spaces and hence equal \(\{x_{2\delta+2}=0\}\), whereas \(u_1\|u\|^2\) takes both signs on \(S^\delta\).

Since the origin is the midpoint of the two pole images, any sphere supporting the origin must touch both poles. Its centre therefore lies on the last coordinate axis, say at \(t e_{2\delta+2}\) with \(t\in\R\). Passing through \((\pm1,0,0,0)\) forces squared radius \(1+t^2\). Substituting \(\|F(x,u)\|^2=1+(3+x^2)\|u\|^2\) and \(\|u\|^2=1-x^2\) gives power
\[
 g_t(x,u)=\|G(x,u)-te_{2\delta+2}\|^2-(1+t^2)
         =\|u\|^2\big[3+x^2+u_1^2(1-x^2)-2tu_1\big].
\]
At \(t=2\), the bracket factors as \((1-u_1)(3-u_1)+x^2(1-u_1^2)\ge0\), which vanishes on \(S^\delta\setminus\{u=0\}\) only when \(u_1=1\) (forcing \(x=0\) and \(u=e_1\)). By reflection \(u_1\mapsto-u_1\), the bracket at \(t=-2\) vanishes only at \(u=-e_1\). For intermediate \(-2<t<2\), \(g_t\) is a strict convex combination of \(g_{-2}\) and \(g_2\), so it vanishes exclusively at the two poles. For \(|t|>2\), the power turns negative at the extra contact \(p_+=(0,2e_1,0,1)\) or \(p_-=-p_+\). The supporting centres at the origin thus fill the closed interval \([-2,2]\) along the last coordinate axis, as drawn for \(\delta=1\) in Figure~\ref{fig:support-interval}(a).

Figure~\ref{fig:support-interval}(b) shows how the supporting sphere jumps across a segment through the origin. On the half-segment \(s_+\) toward \(p_+\), every point lies in the triangle spanned by the two poles and \(p_+\), so the \(t=2\) sphere supports all of \(s_+\); symmetrically, the \(t=-2\) sphere supports \(s_-\). Notice that at each pole \(g_t=4\|u\|^2+O(\|u\|^3)\) uniformly over \(t\in[-2,2]\). Near \(p_+\), writing \(y=(x,u_2,\ldots,u_\delta)\) and \(u_1=\sqrt{1-\|y\|^2}\) gives \(g_2=\|y\|^2+O(\|y\|^4)\) (and symmetrically for \(g_{-2}\) near \(p_-\)). Both extra contacts are therefore ordinary, and \(\partial_t g_t=-2u_1\|u\|^2\) is nonzero at \(p_\pm\). Section~\ref{sec:resonant-geometry} produces a smooth hypersurface interface through the origin separating the two endpoint regimes. Proposition~\ref{prop:pencil-count} gives an open neighbourhood \(U\) of the origin in which every ball of radius \(bn^{-1/\delta}\) centred at a fixed query meets \(O(1)\) closed simplices in expectation. Cover a fixed segment \(s\subset U\) by \(O(1+|s|n^{1/\delta})\) such balls with centres on \(s\). Summing the local bounds gives \(\E N_n(s)=O(1+|s|n^{1/\delta})\), including for segments that cross the interface.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/support_interval.pdf}
\caption{Two coordinate sections of the supporting-sphere family for \(G\) in \(\mathbb R^4\) (\(\delta=1\)), where \(e_i\) denotes the \(i\)th coordinate vector. In (a), the centres fill the vertical bar \(te_4\) for \(-2\le t\le2\), and each drawn sphere passes through both poles \(\pm e_1\). In (b), the open circle marks the origin on the query segment: the dashed sphere centred at \(-2e_4\) supports the dashed half \(s_-\) toward \(p_-=(0,-2,0,-1)\), while the solid sphere centred at \(2e_4\) supports the solid half \(s_+\) toward \(p_+=-p_-\). Notice that the poles in (a) lie outside the \((x_2,x_4)\)-plane shown in (b).}
\label{fig:support-interval}
\end{figure}

\subsection{Which contacts can a segment encounter?}\label{sec:generic-proof}
For a generic smooth embedding \(V=F(X)\subset\R^d\), we now determine how large the non-regular set \((\inter K)\setminus\mathcal R\) can be. As shown on page~\pageref{proof:segment-avoidance}, any set of zero \((d-1)\)-dimensional Hausdorff measure \(\HH^{d-1}\) is missed by \([a,b]\) for almost every pair of interior endpoints. By contrast, a hypersurface of positive \(\HH^{d-1}\)-measure (though still of \(d\)-dimensional volume zero) can split an open ball and block an open family of segments. The table summarizes the five types of contact configuration analysed in Sections~\ref{sec:generic-proof}--\ref{sec:resonant-geometry}. Dimension means Hausdorff dimension. The third row records zero \((d-1)\)-dimensional Hausdorff measure. Every configuration except the rank-nondeficient hypersurface at \(d=j(\delta+1)\) lies in countably many smooth images of dimension at most \(d-2\) (or is \(\HH^{d-1}\)-null), leaving only the codimension-one interfaces of Sections~\ref{sec:surface-crossing}--\ref{sec:pencil}. In the second row a negative bound means that the configuration is absent.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Configuration at the query & Size of its image in query space\\
\midrule
A degenerate contact & dimension at most \(d-2\)\\
A deficient \(j\)-tuple, \(j\ge2\) & dimension at most \(d-1-|d-j(\delta+1)|\)\\
A rank drop of the secant map in the equality case & \(\HH^{d-1}\)-null\\
Two extra contacts at the same sphere & dimension at most \(d-2\) in the equality case\\
An extra contact in the base hyperplane & dimension at most \(d-2\) in the equality case\\
\bottomrule
\end{tabular}
\end{center}

Write \(V=F(X)\), where \(X\) is a compact smooth \(\delta\)-manifold without boundary, and vary \(F\) over the open set of smooth embeddings of full affine span in the \(C^\infty\) topology. Throughout our transversality arguments, marked sites \(x_1,\ldots,x_m\in X\) are distinct, and we work inside countably many coordinate charts on tuples of distinct sites. Here the \emph{\(3\)-jet} of a smooth function at a point collects its value and partial derivatives up to order three in local coordinates. A smooth map \(f\) is \emph{transverse} to a smooth constraint submanifold \(S\) if, at every point \(y\) with \(f(y)\in S\), the image of \(df_y\) and \(T_{f(y)}S\) span the ambient tangent space. For a smooth family transverse to \(S\), almost every parameter gives a transverse slice. Indeed, apply Sard's theorem to the projection of the inverse image of \(S\) onto the parameter space, as in the proof of~\cite[Chapter~II, Lemma~4.6, p.~53]{GG}. At any regular value of this projection the slice \(f\) is transverse to \(S\), and its inverse image \(f^{-1}(S)\) has codimension \(\operatorname{codim}(S)\) wherever it is nonempty. Below, the \emph{secant map} takes a contact tuple and convex weights to their weighted mean in \(\R^d\), \(j\) counts the contacts in a minimal representation of \(q\), and a tuple is deficient when its tangents and chords fail to span \(\R^d\).

\paragraph{A flat minimum costs two dimensions.}
Consider first a sphere of centre \(c\in\R^d\) and radius \(R>0\), with power \(u(x)=\|F(x)-c\|^2-R^2\) on \(X\). (A sphere of radius zero meets \(V\) only at its centre \(q\in V\), whose restricted power already has positive definite Hessian \(2\|v\|^2\), checked in Section~\ref{sec:surface-crossing}.) For \(R>0\), tangency at \(m\) distinct sites \(x_1,\ldots,x_m\) imposes \(m(\delta+1)\) equations: \(u(x_i)=0\) and \(du(x_i)=0\). The variables \(x_1,\ldots,x_m,c,R\) provide \(m\delta+d+1\) coordinates. For a generic embedding, the solution manifold of these tangencies thus has dimension \((m\delta+d+1)-m(\delta+1)=d+1-m\) (and is empty when \(d+1-m<0\)). In particular, a generic supporting sphere touches \(V\) in at most \(d+1\) points.

To establish both this count and the hyperplane counts below rigorously across all charts, we follow three standard steps: varying jets locally, perturbing densely on compact blocks, and intersecting countably many open dense conditions. Geometrically, each tangency or degeneracy imposes equations on the position and first three derivatives of \(V\) at the marked sites. Small smooth bumps supported near those sites act like independent local knobs that tune those derivatives freely, breaking accidental coincidences until every defining system achieves full row rank. Specifically, our constraints depend on the \(3\)-jet of \(u(x)\) and, when an auxiliary hyperplane \(\nu\cdot p-h=0\) appears, on the \(3\)-jet of \(\nu\cdot F(x)-h\), with sphere parameters \((c,R)\) and plane parameters \((\nu,h)\) treated as free variables.

\emph{Varying the jets.} A small perturbation \(Y\) of \(F\) changes \(u(x)\) to first order by \(2(F(x)-c)\cdot Y(x)\) and shifts \(\nu\cdot F(x)-h\) by \(\nu\cdot Y(x)\). For a positive-radius sphere, \(F(x)-c\ne0\) at every contact. Whenever both sphere and hyperplane constraints appear together below, the hyperplane passes through at least two distinct sphere contacts and so cannot be tangent to the sphere at any contact. Near each marked site, the two normal vectors \(F(x)-c\) and \(\nu\) are therefore linearly independent. The matrix with these row vectors thus admits a smooth right inverse near each site. Applying that right inverse to arbitrary Taylor polynomials of degree at most three and multiplying by smooth cutoff functions with disjoint supports produces compactly supported perturbations \(Y\). These \(Y\) realize any first-order variations of the \(3\)-jets independently across all marked sites.

\emph{Obtaining density.} Fix an embedding \(F\) and a compact block of distinct-site coordinate tuples and geometric parameters where the required linear-independence rank conditions hold. Because full row rank is open and the block is compact, finitely many perturbations \(Y_i\) span every first-order jet variation at every configuration in the block. For the finite-dimensional family \(F+\sum_i b_i Y_i\), the derivative of the jet evaluation map with respect to \((b_i)\) is therefore surjective near the block for small \(b_i\). By parametric transversality~\cite[Chapter~II, Lemma~4.6, p.~53]{GG}, arbitrarily small perturbations make the jet map transverse to the smooth constraint submanifold in jet space. (When testing a degenerate contact, we adjoin a unit tangent vector \(v\in S^{\delta-1}\) in \(\ker(\Hess u)\) as an extra variable rather than stratifying the Hessian by rank.)

\emph{Obtaining a residual set.} Exhaust the coordinate charts of distinct-site tuples and geometric parameters by countably many compact blocks, and exhaust each constraint submanifold in jet space by countably many compact subsets in its charts. Fix one compact block, one compact subset of the constraint submanifold, and an integer \(k\ge1\). At every point of the block mapping into that compact subset where the required normal row matrix (built from \(F-c\) and, when present, \(\nu\)) has smallest singular value at least \(1/k\), we impose transversality of the jet map to the constraint submanifold. This condition is open in the \(C^\infty\) topology: any sequence of embeddings violating transversality at points meeting those closed bounds would yield a convergent subsequence of points whose limit violates the condition for \(F\). It is also dense: apply the perturbation step above to the compact subset of the block where \(F\) satisfies the weaker singular-value bound \(1/(2k)\). By continuity of jets and derivatives, for small perturbations that subset contains every configuration meeting the stronger bound \(1/k\) for the perturbed embedding. Intersecting these open dense conditions over all countable blocks, constraint subsets and integers \(k\ge1\) gives the desired residual class.

Now count the dimension when one of the \(m\) contacts is a degenerate minimum. Adding a unit vector \(v\) in the kernel of the Hessian adds \(\delta-1\) variables. The equations \(D^2u(v,\cdot)=0\) impose \(\delta\) independent constraints on second derivatives, and \(D^3u(v,v,v)=0\) adds one more (along a coordinate curve in direction \(v\), a local minimum with vanishing second derivative cannot have nonzero third derivative). The net change is \((\delta-1)-(\delta+1)=-2\), even if the kernel is larger. Including at most \(m-1\) barycentric weights to form \(q\) puts these queries inside countably many smooth images of dimension at most \((d+1-m)-2+(m-1)=d-2\). Allowing weights to vanish ensures we exclude degenerate contacts even when they carry weight zero in representing \(q\).

\paragraph{A missing direction imposes a second tangency.}
Suppose next that a minimal representing tuple of \(j\ge2\) contacts is deficient, meaning \(W\ne\R^d\). Choose a unit normal \(\nu\perp W\). Then all \(j\) contacts sit in one affine hyperplane \(\nu\cdot p=h\) containing all \(j\) tangent spaces \(T_{p_i}V\). We bound the dimension of such queries in two complementary ways. First, allow any \(j\) sites on \(V\) with \(j-1\) free barycentric weights. The map sending the \(j\) sites and their weights to the query is smooth, hence locally Lipschitz. Its image has Hausdorff dimension at most the number \(j(\delta+1)-1\) of parameters. For the related secant count for real algebraic varieties, see~\cite[Section~1]{RanestadSturmfels2011}.

Second, project the sphere centre \(c\) orthogonally onto \(\nu^\perp\) to obtain a new centre \(c'\). For every site \(p\) in \(\nu\cdot p=h\), Pythagoras gives \(\|p-c'\|^2-\|p-c\|^2=2h(\nu\cdot c)-(\nu\cdot c)^2\), independent of \(p\). Hence all \(j\) contacts remain equidistant from \(c'\), and since their tangents lie orthogonal to \(\nu\), the sphere centred at \(c'\) stays tangent to \(V\) at all \(j\) points. Projecting \(c\) onto \(\nu^\perp\) removes one centre parameter: varying \(\nu\in S^{d-1}\) (\(d-1\) coordinates), \(c'\in\nu^\perp\) (\(d-1\) coordinates), \(h\in\R\), and the new radius gives \(2d\) geometric parameters. Both the sphere and the hyperplane are tangent to \(V\) at each of the \(j\) contacts, imposing \(2j(\delta+1)\) equations whose gradients \(F-c'\) and \(\nu\) are independent because the hyperplane cuts the sphere in \(j\ge2\) distinct points. Adding \(j\delta\) site coordinates and \(j-1\) weights, then subtracting these \(2j(\delta+1)\) equations, yields dimension at most
\[
 (j\delta+2d)+(j-1)-2j(\delta+1)=2d-j(\delta+1)-1 .
\]
Combining both bounds yields
\[
 \min\{j(\delta+1)-1,\ 2d-j(\delta+1)-1\}=d-1-|d-j(\delta+1)|.
\]
When \(j(\delta+1)\ge2d\), the dimension predicted for the transverse incidence manifold with weights is negative, so no such tuple exists. Intersecting the residual sets over the finitely many contact counts gives embeddings where all bounds hold together. For \(j=1\), the query lies in \(V\) of dimension \(\delta\); for \(j\ge2\), the combined bound applies. In both cases, dimension reaches \(d-1\) only when \(d=j(\delta+1)\), while every smaller-dimensional set is \(\HH^{d-1}\)-null and missed by almost every segment \([a,b]\). When \(\delta+1\) does not divide \(d\), Theorem~\ref{thm:manifold-fixed} thus already yields Theorem~\ref{thm:manifold-generic}; when \(d=j(\delta+1)\), we must also handle crossings of the remaining \((d-1)\)-dimensional interface.

\subsection{When the query lies on the sampled hypersurface}\label{sec:surface-crossing}
When \(\delta=d-1\), the manifold \(V\) is itself a hypersurface in \(\R^d\), so an interior segment inside \(\inter K\) can pierce \(V\) directly (the case \(j=1\) of \(d=j(\delta+1)\)). Before treating general interfaces, we establish two facts for hypersurfaces: away from \(V\), every interior query already has spanning contacts, and right on \(V\), every query matches the \(j=1\) base-contact picture of Section~\ref{sec:resonant-geometry}.

First take any interior query \(q\in\inter K\setminus V\). Any supporting representation of \(q\) must use at least two distinct contacts \(p,x\in V\) of the supporting ball \(B(c,R)\). Because \(\|x-c\|^2=\|p-c\|^2=R^2\), expanding \(\|(x-p)+(p-c)\|^2=\|p-c\|^2\) yields \(2(c-p)\cdot(x-p)=\|x-p\|^2>0\). Notice that \(c-p\) is normal to the hypersurface \(V\) at \(p\), and hence orthogonal to the \((d-1)\)-dimensional tangent space \(T_pV\). Thus the chord \(x-p\) has a nonzero normal component and combines with \(T_pV\) to span all of \(\R^d\). Let \(E_{\mathrm{deg}}\) be the set of queries in \(\inter K\) admitting a supporting ball with a degenerate contact (shown in Section~\ref{sec:generic-proof} to be \(\HH^{d-1}\)-null for a residual class of smooth embeddings). Every query in \((\inter K)\setminus(V\cup E_{\mathrm{deg}})\) is therefore regular, so Theorem~\ref{thm:manifold-fixed} applies to every compact subset of \((\inter K)\setminus(V\cup E_{\mathrm{deg}})\).

Now suppose \(q=p\in V\cap\inter K\). For any convex combination \(p=\sum_i\lambda_i p_i\) of points on \(V\), expanding \(\|p_i-p\|^2\) gives mean squared norm \(\sum_i\lambda_i\|p_i\|^2=\|p\|^2+\sum_i\lambda_i\|p_i-p\|^2\). That sum attains the lower hull height \(\|p\|^2\) only when every site \(p_i\) of positive weight equals \(p\). Every supporting ball at \(p\) therefore touches \(V\) at \(p\), forcing its centre to lie along the normal line \(p+t\nu\) (\(t\in\R\)), where \(\nu\) is a chosen unit normal to \(T_pV\). The ball of radius \(|t|\) centred at \(p+t\nu\) supports \(p\) precisely when its power satisfies
\begin{equation}
 g_t(x)=\|x-p\|^2-2t\,\nu\cdot(x-p)\ge0\qquad (x\in V).
 \label{eq:surface-normal-gap}
\end{equation}
At \(t=0\), the restricted Hessian of \(g_0(x)=\|x-p\|^2\) on \(V\) equals \(2\|v\|^2\) on every tangent vector \(v\in T_pV\), so the ball of radius zero always has an ordinary contact at \(p\). Furthermore, no other contact can lie in the tangent hyperplane \(p+T_pV\), since any \(x\ne p\) with \(\nu\cdot(x-p)=0\) satisfies \(g_t(x)=\|x-p\|^2>0\) for every \(t\). Point \(p\in V\cap\inter K\) therefore realizes the \(j=1\) case of the interval construction in Section~\ref{sec:resonant-geometry}. To keep only nondegenerate crossings, we discard points on \(V\) belonging to a sphere with a degenerate contact (already \(\HH^{d-1}\)-null) and points belonging to a sphere with two additional contacts (a \(3\)-contact incidence of dimension at most \(d+1-3=d-2\) before projecting to \(p\)). In particular, for planar curves (\(d=2,\delta=1\)), both discarded sets have zero \(1\)-dimensional Hausdorff measure.

\subsection{One interval of centres at either kind of crossing}\label{sec:resonant-geometry}
When \(d=j(\delta+1)\), a generic segment can cross the \((d-1)\)-dimensional interface of deficient queries where the contact directions span only a hyperplane \(W\). Why does the local cell count still stay bounded across this crossing? We first discard three residual \(\HH^{d-1}\)-null exceptions: a rank drop of the secant map, spheres with two extra contacts, and spheres with an extra contact in the base hyperplane. Once those are removed, the same geometric picture holds uniformly for every \(j\ge1\). At an interface point \(q\), admissible sphere centres fill a nondegenerate closed interval on the line normal to \(W\), and its two endpoint spheres each acquire one extra contact on opposite sides of \(q+W\), supplying a clean two-sided coordinate system around the interface.

Write \(q=\sum_{i=1}^j\alpha_i p_i\) for a minimal representation of \(q\in\inter K\) by contacts of a supporting sphere, with strictly positive weights \(\alpha_i>0\) summing to one. When \(j=1\), \(q\) is simply a manifold point on the hypersurface \(V\) treated in Section~\ref{sec:surface-crossing}; when \(j\ge2\), we first remove queries with any of the three configurations above.

\paragraph{Rank loss and additional contacts at an interface.}
Let \(x=(x_1,\ldots,x_j)\in X^j\) satisfy \(F(x_i)=p_i\), and let \(\alpha=(\alpha_1,\ldots,\alpha_j)\) satisfy \(\sum_{i=1}^j\alpha_i=1\). The secant map \(\Phi(x,\alpha)=\sum_{i=1}^j\alpha_i F(x_i)\) sends a domain of dimension \(j\delta+j-1=d-1\) into \(\R^d\), and the image of its differential at \((x,\alpha)\) equals the span \(W\) of the contact tangents and chords. Wherever that differential has rank below \(d-1\), its \((d-1)\)-dimensional Jacobian vanishes. Covering the domain by countably many coordinate charts and applying the area formula shows that the image of all rank-drop points is \(\HH^{d-1}\)-null. Removing these points ensures \(W\) is a \((d-1)\)-dimensional hyperplane (for \(j=1\), \(\dim W=\delta=d-1\) holds already because \(F\) is an immersion).

Next exclude two residual incidence sets involving extra contacts (beyond the degenerate minima already excluded in Section~\ref{sec:generic-proof}). First, any sphere touching \(V\) at the \(j\) base contacts and at two extra contacts belongs to an \((j+2)\)-tangency family of dimension at most \(d+1-(j+2)=d-j-1\). Adding the \(j-1\) base weights to locate \(q\) puts these queries into countably many smooth images of dimension at most \(d-2\). Second, exclude queries having an extra contact inside the affine hyperplane \(q+W\). For \(j=1\), no such contact exists by~\eqref{eq:surface-normal-gap}. For \(j\ge2\), count the sphere centre and radius plus the unit normal and offset of the hyperplane, giving \(2d+1\) geometric parameters alongside \((j+1)\delta\) site coordinates and \(j-1\) base weights. Both the sphere and the hyperplane are tangent to \(V\) at each of the \(j\) base sites (\(2(\delta+1)\) equations per site), while at the extra site the sphere is tangent to \(V\) and the hyperplane passes through the site (\(\delta+2\) equations). At every marked site, the two ambient gradients \(F-c\) and \(\nu\) are independent because the hyperplane cuts the sphere in at least two points, so jet perturbations again achieve transversality as in Section~\ref{sec:generic-proof}. The net dimension is therefore at most
\[
 (j+1)\delta+2d+1-2j(\delta+1)-(\delta+2)+j-1=d-2.
\]
Together with degenerate contacts, all exclusions discard only an \(\HH^{d-1}\)-null set, which almost every interior segment misses.

\paragraph{Why the centres form an interval.}
Now take any remaining interface query \(q\) after these exclusions, with \(j\) base contacts \(p_1,\ldots,p_j\) and positive weights \(\alpha_1,\ldots,\alpha_j\). Every affine support attaining \(L_V(q)\) must touch \(V\) at every \(p_i\), because all gaps are nonnegative and average to zero at \(q\). Equal squared distances from the \(j\) base contacts and tangency along \(T_{p_i}V\) impose \(j-1+j\delta=d-1\) independent linear equations on the sphere centre \(c\), whose row span equals \(W\). Letting \(\nu\) be a unit normal to \(W\), all solutions \(c\) therefore lie on one normal line. Pick a supporting centre \(c_0\) at \(q\) and parametrize this line by \(c(a)=c_0+\tfrac12 a\nu\) (\(a\in\R\)), where the factor \(1/2\) makes \(a\) the linear slope of the affine support in direction \(\nu\). The power of the sphere centred at \(c(a)\) passing through \(p_1,\ldots,p_j\) then reads
\[
 g_a(p)=\|p\|^2-\|p_1\|^2-2c_0\cdot(p-p_1)-a\,\nu\cdot(p-p_1).
\]
By the compactness proof in Section~\ref{sec:regular-count}, the centres of all supporting balls at an interior query \(q\) remain bounded. Requiring \(g_a(p)\ge0\) on all of \(V\) therefore cuts out a nonempty compact interval \([a_-,a_+]\) on the normal line.

At either endpoint \(a\in\{a_-,a_+\}\), the sphere must touch \(V\) at some contact outside the \(j\) base contacts. Otherwise, positive definite Hessians at the ordinary base contacts and a positive minimum on the compact remainder of \(V\) outside small neighbourhoods of the base contacts would keep \(g_{a'}\ge0\) slightly past the endpoint. By our second exclusion, each endpoint sphere has a unique extra contact. As \(a\) varies near that endpoint, the implicit function theorem continues the local minimum of \(g_a\) near the extra contact to a unique \(C^1\) point \(p_*(a)\) (smooth when \(V\) is \(C^\infty\)) with derivative
\[
 \frac{d}{da}g_a(p_*(a))=-\nu\cdot(p_*(a)-p_1)\ne0,
\]
because \(\nabla_p g_a(p_*(a))=0\) along \(V\) and our third exclusion keeps \(p_*(a)\notin q+W=p_1+W\). Moving \(a\) toward the side where \(g_a(p_*(a))>0\) produces valid supporting balls, proving \(a_-<a_+\). Moreover, \(-\nu\cdot(p_*(a)-p_1)\) must be positive at \(a_-\) and negative at \(a_+\), placing the two endpoint extra contacts \(p_+=p_*(a_+)\) and \(p_-=p_*(a_-)\) on strictly opposite sides of \(q+W\) (matching the two diamonds in Figure~\ref{fig:support-interval}(b)). Finally, no extra contact can occur at any interior parameter \(a\in(a_-,a_+)\). Because \(g_a(p)\) is affine in \(a\) and nonnegative on \([a_-,a_+]\), vanishing at an interior point would force it to vanish for all \(a\), placing \(p\) inside \(q+W\). Any interior supporting ball at \(q\) thus forces every convex representation of \(q\) attaining the lower height \(L_V(q)\) to use only the affinely independent base contacts with their unique weights \(\alpha_1,\ldots,\alpha_j\).

\paragraph{How the interval serves nearby queries.}
Because the \(d-1\) linear equations for the sphere centre at \((x,\alpha)\) have full rank \(d-1\), a reference centre \(c_0(x)\) and unit normal \(\nu(x)\) vary in a \(C^1\) manner (smoothly when \(V\) is \(C^\infty\)) for base tuples \(x'\) near \(x\). Any fixed interior parameter \(a\in(a_-,a_+)\) stays strictly supporting for nearby tuples \(x'\) by positive definiteness at the base contacts and compactness away from the base charts. At each endpoint \(a_\pm\), the nonzero derivative \(\frac{d}{da}g_a(p_*(a))\ne0\) lets the implicit function theorem continue both \(a_\pm(x')\) and \(p_\pm(x')\) as \(C^1\) functions of \(x'\) (smooth when \(V\) is \(C^\infty\)), keeping both endpoint spheres empty and preventing extension past \(a_\pm(x')\).

On a small coordinate chart around \((x,\alpha)\), the secant map \(\Phi\) is a \(C^1\) embedding (smooth when \(V\) is \(C^\infty\)) onto the \((d-1)\)-dimensional interface (simply \(V\) itself when \(j=1\)) with tangent hyperplane \(W\). Adjoining either extra contact \(p_+(x')\) or \(p_-(x')\) with weight \(\mu\in\R\) gives the two maps
\[
 (x',\alpha',\mu)\longmapsto (1-\mu)\Phi(x',\alpha')+\mu p_\pm(x').
\]
At \(\mu=0\), the \(\mu\)-derivative is \(p_\pm(x')-\Phi(x',\alpha')\), which points strictly off \(W\) in opposite directions for \(+\) and \(-\). Both maps are therefore locally invertible near \((x,\alpha,0)\), and for small \(\mu>0\) they parametrize the two open sides adjacent to the interface. Each point \(y=(1-\mu)q'+\mu p_\pm(x')\) with small \(\mu>0\) is supported by the endpoint sphere at \(a_\pm(x')\). In fact, that ball is the \emph{unique} supporting ball at \(y\), because positive base weights confine any supporting centre to the normal line at \(x'\) and vanishing gap at \(p_\pm(x')\) selects \(a_\pm(x')\). Since the \(j\) base contacts and \(p_\pm(x')\) are affinely independent, every convex representation of \(y\) by contacts of its supporting ball (equivalently, attaining \(L_V(y)\)) has the same unique weights. Shrinking the chart bounds the derivatives of both inverse maps and all contact data on each side while sharing the base tuple at \(\mu=0\); in particular, \(\mu\) is comparable to the Euclidean distance from \(y\) to the interface, giving the two-sided coordinates used in Section~\ref{sec:pencil}.

\subsection{Counting cells across a contact change}\label{sec:pencil}
As a query \(y\) approaches an interface of contact change from either side, the weight \(\mu\) on the extra contact \(p_+\) or \(p_-\) shrinks to zero. A ball around \(y\) of radius \(bn^{-1/\delta}\) can therefore straddle the interface and touch both sides at once. How do we confine cell vertices uniformly on both sides using a single ball radius? Proposition~\ref{prop:pencil-count} pairs the two extreme supporting spheres at the interface into a convex crease \(L_\vee=\max(\ell_{a_-},\ell_{a_+})\) (Figure~\ref{fig:gap-comparison}(b)). Placing witness patches around the base contacts and both extra contacts builds a disk in \(q+W\) and two cones with that common base (Figure~\ref{fig:sampled-cones}(b) and (c)). Those two cones trap \(L_n\) within \(O(t^2)\) of \(L_\vee\) on an entire ball around \(y\), letting Lemma~\ref{lem:powers}(c) pull every cell vertex back into the \(j+2\) contact charts.

\begin{proposition}\label{prop:pencil-count}
Fix integers \(\delta,j\ge1\) and set \(d=j(\delta+1)\). Let \(V\subset\R^d\) be a compact \(C^2\) embedded \(\delta\)-manifold without boundary and of full affine span, and put \(K=\conv V\). Draw \(n\) sites independently on \(V\) from a common law satisfying~\eqref{eq:sampling-law}.

Suppose \(q_0\in\inter K\) has a minimal representation by \(j\) contacts of a supporting ball, and every contact of every supporting ball at \(q_0\) is ordinary. Assume further that the chords and tangent spaces of the representing contacts span a hyperplane \(W\), that the centres supporting \(q_0\) form a nontrivial closed interval, and that each endpoint ball has exactly one extra contact, with these two contacts lying on opposite sides of \(q_0+W\).

Then there are an open neighbourhood \(U\subset\inter K\) of \(q_0\), constants \(b,C>0\) and \(n_0\in\mathbb N\), depending only on \(V,q_0\) and~\eqref{eq:sampling-law}, such that for every \(y\in U\) fixed before sampling and every \(n\ge n_0\), the expected number of closed \(d\)-dimensional Delaunay simplices meeting \(B(y,bn^{-1/\delta})\) is at most \(C\).
\end{proposition}

\begin{proof}
Observe first that these hypotheses match Section~\ref{sec:resonant-geometry}. Indeed, no interior parameter along the interval of centres at \(q_0\) can gain an extra contact. Because its power is affine and nonnegative on the interval, vanishing at an interior point would make it vanish at both endpoints and force the same unique extra contact on both sides of \(q_0+W\). Thus the local two-sided coordinate system of Section~\ref{sec:resonant-geometry} applies around \(q_0\) (with \(C^1\) regularity under our \(C^2\) assumption on \(V\)). On the interface, both extreme affine supports agree at all base contacts, forming the V-shaped crease drawn in Figure~\ref{fig:gap-comparison}(b).

Fix a query \(y\in U\) near \(q_0\), writing \(y=(1-\mu)q+\mu p_\star\) with \(q\) on the interface, \(p_\star\in\{p_+,p_-\}\) the extra contact on the side of \(y\) (taking either if \(\mu=0\)), and \(\mu\ge0\) small. On a compact chart around \(q_0\), the \(j\) base contacts \(p_1,\ldots,p_j\) at \(q\) have weights bounded uniformly away from zero. Translate the origin of displacements to \(q\) and pick a unit normal \(\nu\) to \(q+W\). Write \(z(x)=\nu\cdot(x-q)\) for signed height above \(q+W\), labelling \(p_+\) on the positive side and \(p_-\) on the negative side. Shrinking \(U\) ensures \(z(p_+)\ge b_0>0\) and \(z(p_-)\le-b_0<0\) uniformly. Let \(\ell_0\) correspond to the midpoint of the interval of centres at \(q\), so supporting planes through the base contacts read \(\ell_a=\ell_0+az\) for \(a\in[a_-,a_+]\), with \(\ell_{a_\pm}\) touching \(p_\pm\). Define the gap \(g_a(x)=\|x\|^2-\ell_a(x)\) and the two-plane crease \(L_\vee=\max(\ell_{a_-},\ell_{a_+})\), which equals \(\ell_{a_+}\) on \(\{z\ge0\}\) and \(\ell_{a_-}\) on \(\{z\le0\}\).

\paragraph{A sampled disk in the interface plane.}
At scale \(t>0\), place the \(2\delta\) signed witness patches of radius proportional to \(t\) around each base contact \(p_1,\ldots,p_j\) (as in Section~\ref{sec:regular-count}), plus one patch of radius \(t\) around \(p_+\) and around \(p_-\). By~\eqref{eq:sampling-law}, each patch has sampling mass at least \(ct^\delta\). Suppose every patch contains a site, and choose one representative \(X_i\) from each base patch and \(X_\pm\) from the extra patches. By tangency of both endpoint spheres at \(p_i\), every base representative satisfies \(z(X_i)=O(t^2)\) and \(g_{a_\pm}(X_i)=O(t^2)\). Applying the enclosing argument of Section~\ref{sec:regular-count} inside the \((d-1)\)-dimensional hyperplane \(W\) shows that the orthogonal projections \(\pi X_i\) onto \(q+W\) enclose a \((d-1)\)-dimensional disk of radius \(c_1 t\) centred at \(q\) in \(q+W\). Meanwhile, \(z(X_+)\ge b_0/2\) and \(z(X_-)\le-b_0/2\), with \(g_{a_+}(X_+)=O(t^2)\) and \(g_{a_-}(X_-)=O(t^2)\).

Next build points inside \(q+W\) where \(L_n\) stays bounded above by \(L_\vee+Ct^2\). Join each base representative \(X_i\) having \(z(X_i)\ne0\) by a segment to the extra representative \(X_-\) or \(X_+\) of opposite sign (drawn for \(z(X_i)>0\) in Figure~\ref{fig:sampled-cones}(a)), and mark where it crosses \(q+W\). Because \(|z(X_i)|=O(t^2)\) while \(|z(X_\mp)|\ge b_0/2\), the crossing point puts weight \(O(t^2)\) on \(X_\mp\). It therefore stays within \(O(t^2)\) of \(\pi X_i\), and its interpolated sample height exceeds both \(\ell_{a_+}\) and \(\ell_{a_-}\) by at most \(Ct^2\) (the bounded gap at \(X_\mp\) is multiplied by \(O(t^2)\)). When \(z(X_i)=0\), \(X_i\) already lies in \(q+W\) with gap \(O(t^2)\). Replacing \(\pi X_i\) by points within \(O(t^2)\) preserves enclosure for small \(t\), so convex combinations of these cuts produce a \((d-1)\)-dimensional disk \(D\subset q+W\) of radius \(c_1t/2\) centred at \(q\) where \(L_n\le L_\vee+Ct^2\).

\paragraph{Extending the disk to both sides.}
Form the two cones \(\conv(D\cup\{X_+\})\) and \(\conv(D\cup\{X_-\})\), which lie on opposite sides of the interface hyperplane \(q+W\). On \(\{z\ge0\}\) we have \(L_\vee=\ell_{a_+}\) and on \(\{z\le0\}\) we have \(L_\vee=\ell_{a_-}\), while \(L_n\) is convex and satisfies \(L_n(X_\pm)\le\ell_{a_\pm}(X_\pm)+Ct^2\) and \(L_n\le L_\vee+Ct^2\) on \(D\). Because \(L_\vee\) is affine on each half-space separately, convexity inside each cone yields
\begin{equation}
         L_\vee(x)\le L_n(x)\le L_\vee(x)+Ct^2
         \label{eq:sample-wedge}
\end{equation}
throughout the union \(\conv(D\cup\{X_+\})\cup\conv(D\cup\{X_-\})\).

To show that this union of two cones contains \(B(y,bt)\) for a uniform \(b>0\) once \(U\) (and hence \(\mu\)) is small, set \(\widetilde y=(1-\mu)q+\mu X_\star\), so \(\|\widetilde y-y\|=\mu\|X_\star-p_\star\|\le C\mu t\). Radial projection from the tip \(X_\star\) onto \(q+W\) sends \(\widetilde y\) directly to \(q\). Because \(|z(X_\star)|\ge b_0/2\) while \(|z(y)|=\mu|z(p_\star)|\) is small, this radial projection has uniformly bounded derivative near \(y\). Any point of \(B(y,bt)\) on the \(X_\star\)-side of \(q+W\) thus projects into \(q+W\) within distance \(C(b+\mu)t\) of \(q\), landing inside \(D\) for small enough \(\mu\) and \(b\) while keeping height strictly below \(|z(X_\star)|\). If \(B(y,bt)\) crosses \(q+W\) into the opposite shaded cap (Figure~\ref{fig:sampled-cones}(c)), then \(\mu|z(p_\star)|=|z(y)|\le bt\), forcing \(\|y-q\|\le Cbt\); projecting points of that cap from the opposite tip likewise lands in \(D\). Shrinking \(U\) first to bound \(\mu\) and then fixing \(b>0\) yields~\eqref{eq:sample-wedge} on all of \(B(y,bt)\), even across the interface.

\paragraph{Where the vertices can lie.}
Suppose a closed Delaunay simplex meets \(B(y,bt/2)\) at \(x_0\), so \(B(x_0,bt/2)\subset B(y,bt)\) where~\eqref{eq:sample-wedge} holds. Lemma~\ref{lem:powers}(c) yields a parameter \(a\in[a_-,a_+]\) such that every simplex vertex \(p\) and every sampled site \(x\) obey
\[
                g_a(p)\le g_a(x)+Ct\|p-x\|.
\]
Choosing \(x=X_i\) as any base representative (with gap \(O(t^2)\) for both endpoint supports and thus for \(\ell_a\)) gives \(g_a(p)=O(t)\) by boundedness of \(V\). By compactness of \([a_-,a_+]\) and of the query chart around \(q_0\), \(g_a\) has a uniform positive lower bound outside the \(j+2\) contact charts around \(p_1,\ldots,p_j,p_+,p_-\). For small \(t\), every vertex \(p\) therefore enters one of those charts.

If \(p\) falls in a base chart around \(p_i\), ordinary tangency gives \(g_a(p)\ge c\|p-p_i\|^2\) uniformly over \(a\in[a_-,a_+]\). Comparing against the base site within \(Ct\) of \(p_i\) yields \(c\|p-p_i\|^2\le C(t^2+t\|p-p_i\|)\) and hence \(\|p-p_i\|=O(t)\), just as in Section~\ref{sec:regular-count}. If instead \(p\) falls in the chart around \(p_+\), where \(z\ge b_0/2\), rewrite \(g_a=g_{a_+}+(a_+-a)z\). Since \(g_{a_+}\ge0\), having \(g_a(p)=O(t)\) and \(z(p)\ge b_0/2\) forces \(a_+-a=O(t)\). When comparing \(g_a(p)\) with \(g_a(X_+)\), switching to \(g_{a_+}\) alters the difference by \((a_+-a)|z(p)-z(X_+)|\le Ct\|p-X_+\|\). Ordinary tangency of \(g_{a_+}\) at \(p_+\) then gives \(c\|p-p_+\|^2\le C(t^2+t\|p-p_+\|)\) and \(\|p-p_+\|=O(t)\), and reversing the sign of \(z\) handles \(p_-\) identically. Every vertex of a simplex meeting \(B(y,bt/2)\) thus lies in a deterministic union of \(j+2\) collector balls of radius \(O(t)\) and mass \(O(t^\delta)\). Putting \(t=v^{1/\delta}\ge n^{-1/\delta}\) satisfies Lemma~\ref{lem:window-count} for \(B(y,bn^{-1/\delta}/2)\), and halving \(b\) completes the proof.
\end{proof}

\phantomsection\label{proof:generic-completion}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:manifold-generic}]
By Section~\ref{sec:regular-count}, the regular queries form an open set \(\mathcal R\subset\inter K\). For each query point \(q_0\) on a nondegenerate crossing interface of Section~\ref{sec:resonant-geometry}, Proposition~\ref{prop:pencil-count} yields an open neighbourhood \(U\subset\inter K\) where the local expected crossing bound holds uniformly at scale \(bn^{-1/\delta}\). Let \(G\) be the union of \(\mathcal R\) and these neighbourhoods \(U\). The proof of Proposition~\ref{prop:pencil-count} chooses \(U\) using only the contact geometry near \(q_0\), independently of the density bounds used to estimate the masses of the witness patches. Thus \(G\) is open and depends only on \(V\). By the dimension bounds and exclusions in Sections~\ref{sec:generic-proof}--\ref{sec:resonant-geometry}, the complement \(E=(\inter K)\setminus G\) has zero \((d-1)\)-dimensional Hausdorff measure. Applying the covering argument on page~\pageref{proof:segment-avoidance} directly to \(E\) shows that for Lebesgue-almost every pair \((a,b)\in(\inter K)^2\), the segment \([a,b]\) avoids \(E\) and therefore stays inside \(G\) (possibly crossing interfaces of contact switch there).

To obtain uniform constants on any compact subset \(Q\subset G\), cover \(Q\) by finitely many open neighbourhoods on which the local ball bound of Section~\ref{sec:regular-count} or Proposition~\ref{prop:pencil-count} holds. Choosing the smallest radius coefficient \(b\), the largest local expectation constant \(C\), and the largest threshold \(n_0\) from this finite cover gives uniform parameters across \(Q\). Any fixed segment \(s\subset Q\) is covered by at most \(O_Q(1+|s|n^{1/\delta})\) balls of radius \(bn^{-1/\delta}\) centred along \(s\), and summing their expected cell counts establishes the bound on \(Q\).\phantomsection\label{proof:generic-end} For any fixed segment \(s=[a,b]\) avoiding \(E\), taking \(Q=s\) gives the individual-segment bound as well.
\end{proof}

Notice that the final finite-cover argument also yields a deterministic criterion for any specific compact smooth embedding \(V\subset\R^d\) of full affine span. Suppose one checks directly that, outside a set of zero \((d-1)\)-dimensional Hausdorff measure, every interior query either is regular or satisfies the hypotheses of Proposition~\ref{prop:pencil-count}. Then the expected crossing bound holds uniformly on every compact subset of the resulting open set \(G\).

\section{Contact slices and a linear walk}\label{main:examples}

A circle of contacts on a prolate spheroid can give linear growth in $n$ along the long axis. On a space curve, even isolated contacts can give superlinear growth.

\subsection{A circle of contacts on a prolate spheroid}
Consider the prolate spheroid $x^2/R^2+(y^2+z^2)/a^2=1$ with $0<a<R$. Every surface point $p=(x,y,z)$ has lifted height $\|p\|^2=h(x)=a^2+(1-a^2/R^2)x^2$. Subtracting the tangent line to $h$ at an interior level $v$ leaves power $(1-a^2/R^2)(x-v)^2$, which vanishes along the entire latitude circle $x=v$. One empty sphere therefore supports every query inside the planar disk bounded by that circle (Figure~\ref{fig:spheroid-window}(a)).

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/spheroid_window.pdf}
\caption{Direction and the crossing count. In (a), the segments have equal length. The empty ball touches the spheroid along the circle bounding the disk that contains $s_0$. The segment $s_1$ crosses successive contact disks. In (b), the sites lie on a planar ellipse. Each diamond $q_j$ lies inside a highlighted Delaunay triangle whose three vertices have axial coordinates in $I_j$. Since $I_1,I_2,I_3$ are disjoint, the marks identify three distinct cells among those crossed by the segment (Section~\ref{sec:elliptic-product}).}
\label{fig:spheroid-window}
\end{figure}

More generally write $E_{R,a}=\{(x,y)\in\R\times\R^{d-1}:x^2/R^2+\|y\|^2/a^2\le1\}$. Its long axis is the $x$-axis.

\subsection{A counting bound for convex slices}\label{sec:elliptic-product}

A contact slice can even have disconnected components while still supporting the full cross-section. Take the ellipse \(\mathcal E=\{(x,y):x^2/4+y^2=1\}\) in \(\R^2\) and form the surface \(V=\mathcal E\times S^1\subset\R^4\), with the unit circle \(S^1\) in an orthogonal plane. For any site \(p=(x,y,z)\) with \((x,y)\in\mathcal E\) and \(z\in S^1\), the squared norm still depends only on \(x\). Its height and power above the tangent line at level \(v\) equal
\begin{equation}\label{eq:product-height}
 \|p\|^2=h(x)=2+\tfrac34x^2,\qquad
 h(x)-h(v)-h'(v)(x-v)=\tfrac34(x-v)^2 .
\end{equation}
For \(|v|<2\), the contacts split into two disjoint circles at \(y=\pm\sqrt{1-v^2/4}\). Yet their convex hull still forms the solid cylinder filling the cross-section at \(x=v\), drawn in Figure~\ref{fig:product-localization}(a) in Section~\ref{app:product-proof}.

In both examples, the lifted height \(h(x(p))\) depends exclusively on the first coordinate \(x(p)\). Allowing a general strictly convex axial height \(h\) lets us map ellipsoids of arbitrary aspect ratio \(a/R\) onto the unit sphere without losing track of Delaunay cells. Specifically, lift each sampled site \(p\) to \((p,h(x(p)))\) and project the lower faces of the lifted convex hull to \(\R^d\). Fix a measurable rule that refines the lower cells using their sampled vertices and agrees on shared faces, as in Section~\ref{sec:model}. Write \(N_n(s)\) for the number of resulting full-dimensional simplices whose interiors meet \(s\). When \(h(x(p))=\|p\|^2\), this matches the ordinary Delaunay count.

\begin{proposition}\label{prop:product-walk}
Fix integers \(d\ge2\) and \(1\le\delta\le d-1\). Let \(V\subset\R^d\) be a compact \(C^2\) embedded \(\delta\)-manifold without boundary and of full affine span, and let \(x_-,x_+\) be the minimum and maximum of its first coordinate \(x\). Assume that
\begin{enumerate}
\item \(h\in C^2([x_-,x_+])\) satisfies \(0<m\le h''\le M\) on the entire interval, and
\item at every level \(x_-<v<x_+\), every point of \(V\cap\{x=v\}\) has a tangent vector to \(V\) with nonzero first coordinate, and \(\conv(V\cap\{x=v\})=(\conv V)\cap\{x=v\}\).
\end{enumerate}
Fix a compact set \(Q\subset\inter\conv V\) and an open set \(I\subset(x_-,x_+)\) containing \(x(Q)\). Draw \(n\) independent sites on \(V\) from a law giving probability zero to sets of intrinsic volume zero. On the strip \(V\cap x^{-1}(I)\), assume that every measurable subset occupying a fraction \(r\) of total intrinsic volume receives probability between \(\lambda_- r\) and \(\lambda_+ r\) for fixed \(0<\lambda_-\le\lambda_+<\infty\). Assume that every affine hyperplane in the space \(\R^d\) of the sites has sampling probability zero. Use \(h(x(p))\) as the height for the lift. Then every segment \(s=[a,b]\subset Q\) fixed before sampling satisfies
\[
 c\bigl(1+n|x(b)-x(a)|\bigr)\ \le\ \E N_n(s)\
 \le\ C\bigl(1+n|x(b)-x(a)|\bigr),\qquad n\ge n_0 ,
\]
where \(c,C>0\) and \(n_0\in\mathbb N\) depend only on \(V,Q,I,m,M,\lambda_-,\lambda_+\). The upper bound also holds without the hyperplane assumption.
\end{proposition}

\begin{proof}
Fix any query \(q\in Q\) at axial level \(x(q)=v\). For every small scale \(0<t\le t_0\), Lemma~\ref{lem:slice-window} in Section~\ref{app:product-proof} constructs a rectangular window \(U_t(q)\) around \(q\) of axial radius \(\rho t\) and transverse radius \(\rho\), along with at most \(J\) witness patches on \(V\cap x^{-1}(I)\) of sampling mass at least \(c_1 t\). Whenever all witness patches are occupied, \(U_t(q)\) lies inside the sample hull. Moreover, every vertex of every projected lower cell meeting \(U_t(q)\) falls inside the belt \(V\cap\{|x-v|\le Dt\}\), which has sampling mass \(O(t)\). All constants \(c_1,\rho,D,t_0,J\) are uniform over \(q\in Q\), and Figure~\ref{fig:spheroid-window}(b) sketches this geometry in 2D.

To prove the upper bound, take \(n\ge\lceil 1/t_0\rceil\) and fix the window \(U_{1/n}(q)\). For every scale \(1/n\le\tau\le t_0\), the larger window \(U_\tau(q)\) contains \(U_{1/n}(q)\). Thus the witness patches (mass \(\ge c_1\tau\)) and the collector belt (mass \(O(\tau)\)) at scale \(\tau\) confine all cells meeting \(U_{1/n}(q)\), and Lemma~\ref{lem:window-count} bounds their expected count by a constant. Partitioning \(s=[a,b]\) into equal pieces of axial length at most \(\rho/n\) and transverse length at most \(\rho\) (using boundedness of \(Q\)) covers \(s\) by \(O_Q(1+n|x(b)-x(a)|)\) windows centred at their midpoints, proving the upper bound.

For the lower bound, set \(t=m_0/n\) with \(m_0>0\) large enough that the probability of missing any witness patch at a mark is below \(1/2\). All witness patches at a mark are then occupied with probability at least \(1/2\). Starting at \(a\), place marks along \(s\) at axial spacing \(3Dt\) (using only \(a\) if \(x(a)=x(b)\)), and call a mark \emph{successful} if all its witness patches contain sites. As verified in Section~\ref{app:product-proof}, the hyperplane assumption ensures almost surely that each successful mark lies in the interior of a single simplex, whose vertices all lie in that mark's belt of axial half-width \(Dt\). Because consecutive marks are separated by axial distance \(3Dt\), their belts are pairwise disjoint, preventing any simplex from containing two successful marks. Summing probabilities over the at least \(1+\lfloor|x(b)-x(a)|/(3Dt)\rfloor\) marks gives \(\E N_n(s)\ge\tfrac12\bigl(1+\lfloor|x(b)-x(a)|/(3Dt)\rfloor\bigr)\), completing the proof.
\end{proof}

Notice that the hyperplane condition holds automatically whenever \(V\) is connected, real-analytic and of full affine span. The equation of an affine hyperplane in \(\R^d\) restricts to an analytic function on \(V\) that is not identically zero. Its zero set on \(V\) has intrinsic volume zero~\cite{Mityagin2020} and therefore has sampling probability zero. Replacing \(S^1\) in \(\mathcal E\times S^1\) by higher-dimensional spherical embeddings extends this linear-walk construction to every intrinsic dimension \(2\le\delta\le d-1\).

The construction of the spherical factor is given in the proof of Corollary~\ref{cor:product-dimensions} on page~\pageref{proof:product-dimensions}.

\subsection{Why a contact slice confines a cell}\label{app:product-proof}
To establish Proposition~\ref{prop:product-walk} and Corollary~\ref{cor:product-dimensions}, we formalize the axial localization pictured in Figure~\ref{fig:spheroid-window}(b). Lemma~\ref{lem:slice-window} places witness patches on both sides of any interior axial level \(v\) so that, once occupied, every simplex reaching a thin axial window around \(q=(v,y_q)\) takes all its vertices from a narrow belt \(V\cap\{|x-v|\le Dt\}\). Counting sites in one belt gives the upper bound via Lemma~\ref{lem:window-count}, while spacing marks \(3Dt\) apart in axial coordinate separates their belts completely and yields the linear lower bound. We conclude by checking the interior-simplex property and constructing the higher-dimensional spherical factors for Corollary~\ref{cor:product-dimensions}.

\begin{lemma}\label{lem:slice-window}
Let \(d\ge2\) and \(1\le\delta\le d-1\) be integers, and adopt the \(\delta\)-manifold \(V\subset\R^d\), axial height \(h\), compact set \(Q\), open set \(I\), and sampling law of Proposition~\ref{prop:product-walk}, with its hypotheses (1) and (2). All patches and belts below stay inside \(V\cap x^{-1}(I)\). Then there exist positive constants \(\rho,D,t_0,c,C\) and an integer \(J\) with the following property. For every \(q=(v,y_q)\in Q\) and \(0<t\le t_0\), define the rectangular window
\[
                   U_t(q)=\{(x,y): |x-v|\le\rho t,\ \|y-y_q\|\le\rho\}.
\]
We can choose at most \(J\) deterministic patches on \(V\), each of sampling probability at least \(ct\), with the following property. Whenever every patch contains a site, \(U_t(q)\) lies in the interior of the sample hull, and every vertex of every closed full-dimensional projected lower cell meeting \(U_t(q)\) lies on the belt \(V\cap\{|x-v|\le Dt\}\). Moreover, this belt has sampling probability at most \(Ct\).
\end{lemma}

\begin{proof}
\emph{Enclosing the window.}
Write points in \(\R^d\) as \(p=(x,y)\) with \(y\in\R^{d-1}\), and fix \(q=(v,y_q)\in Q\). By hypothesis~(2) on the slice \(V_v=\{p\in V:x(p)=v\}\), \(y_q\) lies inside the convex hull of the \(y\)-coordinates of \(V_v\). We can therefore pick finitely many slice points \((v,y_j)\in V_v\) whose \(y\)-coordinates enclose a ball around \(y_q\) (for instance, expressing the vertices of a small simplex around \(y_q\) as convex combinations from \(V_v\)).

Because \(x\) has no critical points on \(V\cap x^{-1}(I)\) (its differential never vanishes along \(V\)), the submersion theorem lets us use \(x\) itself as the first local coordinate in charts on \(V\), with a bounded positive Jacobian converting coordinate volume to intrinsic volume on shrunk charts. Covering the compact preimage of a closed neighbourhood of \(x(Q)\) in \(I\) by finitely many charts bounds the intrinsic volume of each belt \(V\cap\{|x-v|\le t\}\) by \(O(t)\), giving sampling probability \(O(t)\) by the upper density bound. Similarly, inside a chart around \((v,y_j)\), taking a small transverse ball together with either axial interval \(|x-(v\pm t)|<\eta t\) creates a witness patch of intrinsic volume at least a fixed multiple of \(t\) and sampling probability at least \(c_\eta t\). Once the transverse ball and \(t\) are small enough, every patch point satisfies \(\|y-y_j\|<\eta\).

In the rescaled coordinates \(((x-v)/t,y)\), the ideal points \((\pm1,y_j)\) enclose the product \([-1,1]\times\conv\{y_j\}\). Choosing one site from each witness patch moves these points by at most \(2\eta\) in the rescaled coordinates, shifting the support function in any unit direction by at most \(2\eta\). Fixing \(\rho,\eta>0\) small enough ensures that the convex hull of the picked sites still contains the doubled window \(\{(x,y):|x-v|\le 2\rho t,\ \|y-y_q\|\le 2\rho\}\). Because the charts continue \((v,y_j)\) smoothly to nearby levels, covering compact \(Q\) by finitely many neighbourhoods makes \(J,c,\rho,t_0\) uniform.

\emph{Keeping the vertices on the belt.}
Consider the affine support \(\ell(p)=h(v)+h'(v)(x(p)-v)\) defined by the tangent line to \(h\) at \(v\). By convexity of \(h\) on \([x_-,x_+]\), \(\ell\) supports all lifted heights, and Taylor's formula bounds its gap \(g(p)=h(x(p))-\ell(p)\) between \(c_0(x(p)-v)^2\) and \(C_0(x(p)-v)^2\) with \(c_0=m/2\) and \(C_0=M/2\). On the doubled window, interpolating the occupied witness sites (each having gap at most \(C_1 t^2\)) bounds \(L_n\le\ell+C_1 t^2\).

Here the elongated window shape is crucial: a cell vertex \(p\) might sit far across the body at Euclidean distance of order one, where applying Lemma~\ref{lem:powers}(b) to an isotropic ball of radius \(\rho t\) inside \(U_t(q)\) would give only \(|x(p)-v|=O(\sqrt t)\). Instead, the wide transverse radius \(\rho\) lets us step toward \(p\) using Lemma~\ref{lem:powers}(a). Suppose a closed full-dimensional lower cell meets \(U_t(q)\) at \(q'\) and has a vertex \(p\) with \(|x(p)-v|=Lt\) and \(L\ge1\). Moving a fraction \(\alpha/L\) of the way from \(q'\) toward \(p\) changes the axial coordinate by at most \(\alpha(1+\rho)t\) and the transverse coordinates by at most \(\alpha\diam(\conv V)\). Fixing \(\alpha\in(0,1)\) small keeps this point inside the doubled window (axial half-width \(2\rho t\), transverse half-width \(2\rho\)). Applying Lemma~\ref{lem:powers}(a) with \(\lambda=\alpha/L\) gives
\[
       c_0L^2t^2\ \le\ g(p)\ \le\ \frac{L}{\alpha}C_1t^2 .
\]
Because the left side grows quadratically in \(L\) while the right side grows linearly, \(L\) cannot exceed \(C_1/(c_0\alpha)\). Putting \(D\ge\max\{1,\,C_1/(c_0\alpha)\}\) confines every vertex into \(V\cap\{|x-v|\le Dt\}\), and shrinking \(t_0\) keeps the belt inside the noncritical strip where its mass is \(O(t)\).
\end{proof}

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/product_slices.pdf}
 \caption{Two views of the elliptic product \(\mathcal E\times S^1\subset\mathbb R^4\). In (a), the cross-section \(x=v=1\) in coordinates \((y,z_1,z_2)\) has two contact circles at \(y=\pm Y(v)\) with \(Y(v)=\sqrt{1-v^2/4}\), whose convex hull fills the shaded solid cylinder inside the section of the supporting sphere. In (b), projecting onto \((x,z_1,z_2)\) preserves axial distances: two marks separated by \(3Dt\) have disjoint belts of width \(2Dt\) separated by an axial gap of \(Dt\), forcing distinct simplices at distinct successful marks.}
 \label{fig:product-localization}
\end{figure}

We still need to verify that a fixed successful mark \(q\) in Proposition~\ref{prop:product-walk} lies almost surely inside a single simplex. Expose the \(d\) sites of any candidate \(d\)-tuple successively. Before the \(k\)-th site (\(1\le k\le d\)) is drawn, the affine span of \(q\) and the \(k-1\) already exposed sites has dimension at most \(d-1\). Thus it sits inside an affine hyperplane, which the \(k\)-th site misses almost surely by our hyperplane-zero assumption. Hence \(q\) and any \(d\) sampled sites are affinely independent almost surely. Taking the union over all \(\binom{n}{d}\) subsets of \(d\) sites excludes \(q\) from every facet of every full-dimensional simplex in any sample-vertex refinement; whenever its witness patches are occupied, \(q\) lies in the sample hull and therefore inside a unique simplex interior.

\subsection{Directional counts on spheroids and products}

\begin{corollary}\label{cor:axial-spheroid}
Fix an integer \(d\ge2\) and \(0<\kappa<1\). For \(0<a<R\), draw \(n\) sites independently by normalized \((d-1)\)-dimensional surface measure on the boundary of \(E_{R,a}\subset\R^d\). Fix a segment \(s\subset\kappa E_{R,a}\) before sampling, where the dilation is about the centre, and let \(\Delta x\) be the difference of the axial coordinates of its endpoints. Then
\[
 c\bigl(1+n|\Delta x|/R\bigr)\ \le\ \E N_n(s)\
 \le\ C\bigl(1+n|\Delta x|/R\bigr),\qquad n\ge n_0 ,
\]
where \(c,C>0\) and \(n_0\in\mathbb N\) depend only on \(d,\kappa\) and hold uniformly for all \(0<a<R\).
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:axial-spheroid}]
The linear map \(T=\operatorname{diag}(R,a,\ldots,a)\) carries the unit sphere \(S^{d-1}\) onto \(\partial E_{R,a}\). For any point \(\xi=(u,z)\in S^{d-1}\), the transformed site \(T\xi\) has squared norm \(\|T\xi\|^2=a^2+(R^2-a^2)u^2\), so the vertical affine transformation
\[
 (p,H)\longmapsto \bigl(T^{-1}p,\,(H-a^2)/(R^2-a^2)\bigr)
\]
maps lifted sites \((T\xi,\|T\xi\|^2)\) directly to \((\xi,u^2)\). Vertical upward rays map to vertical upward rays, so lower faces map to lower faces. The map \(T^{-1}\) carries the chosen refinement to a measurable refinement for the height \(u^2\) that covers the sample hull and preserves the crossing count. Proposition~\ref{prop:product-walk} applies to this refinement. Figure~\ref{fig:axial-lift} illustrates why using the transported height \(u^2\) is essential: the ordinary paraboloid lift of \(S^{d-1}\) puts every site at height one and collapses the triangulation to a single cell.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/axial_lift.pdf}
 \caption{Transporting the lifted height from an ellipse to the unit circle. In (a), 17 sites on the ellipse with semiaxes \(2\) and \(1\) form a Delaunay triangulation; the triangle, square and open diamond mark the same three vertices across (a)--(c). In (b), the inverse scaling \(T^{-1}\) maps the ellipse to the unit circle while preserving the shaded triangle. In (c), plotting the transported height \(u^2\) shows the nondegenerate lower hull of the same cells (enlarged \(2.6\times\) in the inset), whereas the ordinary circle lift \(\|\xi\|^2=1\) collapses all sites onto height one.}
 \label{fig:axial-lift}
\end{figure}

We next compute how \(T^{-1}\) distorts surface measure, writing \(\eta=a/R\in(0,1)\) for the aspect ratio. Take an orthonormal tangent basis at \(\xi\in S^{d-1}\) together with the outward unit normal \(\xi\), and apply \(T\). The image parallelepiped has volume \(\det T=Ra^{d-1}\), and its height above the transformed tangent hyperplane equals \((T\xi)\cdot(T^{-1}\xi/\|T^{-1}\xi\|)=1/\|T^{-1}\xi\|\). Thus \(T\) stretches surface area by \(\det(T)\|T^{-1}\xi\|=R a^{d-2} j_\eta(u)\), where \(j_\eta(u)=\sqrt{1-u^2+\eta^2u^2}\). Writing \(\sigma\) for normalized surface measure on \(S^{d-1}\) and cancelling \(Ra^{d-2}\) upon normalization, a single site falls in a measurable subset \(A\subset S^{d-1}\) under \(T^{-1}\) with probability
\[
 \frac{\int_A j_\eta(u)\,d\sigma}{\int j_\eta\,d\sigma},\qquad
 j_\eta(u)=\sqrt{1-u^2+\eta^2u^2}.
\]
The denominator stays bounded between the positive constant \(\int\sqrt{1-u^2}\,d\sigma\) and \(1\). Putting \(\kappa'=(1+\kappa)/2\), on the strip \(|u|<\kappa'\) the integrand \(j_\eta(u)\) lies between \(\sqrt{1-(\kappa')^2}\) and \(1\), uniformly in \(\eta\in(0,1)\).

Now apply Proposition~\ref{prop:product-walk} to the unit sphere with height \(h(u)=u^2\), taking \(Q=\kappa B^d\) (the closed ball of radius \(\kappa\)) and \(I=(-\kappa',\kappa')\). Only the poles \(u=\pm1\) are critical for \(u\). At every interior level \(v\in(-1,1)\), \(\conv(S^{d-1}\cap\{u=v\})\) fills the entire cross-section of the unit ball (even for the two-point slice when \(d=2\)). Moreover, every affine hyperplane has \(\sigma\)-measure zero, \(h''=2\), and the density bounds on \(I\) depend only on \(d\) and \(\kappa\). Because \(T^{-1}s\) has axial displacement \(|\Delta x|/R\), the proposition gives the claimed uniform bounds. (Notice that at \(a=R\), all sites lie on one sphere and the height rescaling is undefined.)
\end{proof}

\begin{corollary}\label{cor:product-dimensions}
For every pair of integers \(d\ge3\) and \(2\le\delta\le d-1\), there is a compact connected real-analytic embedded \(\delta\)-manifold \(V\subset\R^d\) without boundary and of full affine span, with first coordinate \(x\) and squared norm \(\|p\|^2=h(x(p))\). On the range of \(x\), the function \(h\) is \(C^2\) with \(0<m\le h''\le M<\infty\). At every level \(v\) strictly between the extrema of \(x\), the differential of \(x|_V\) is nonzero at each point of the slice and \(\conv(V\cap\{x=v\})=(\conv V)\cap\{x=v\}\). Draw \(n\) sites independently by normalized intrinsic volume on \(V\). For each segment \(s=[a,b]\subset\inter\conv V\) fixed before sampling, \(\E N_n(s)\) stays bounded as \(n\) grows if \(x(a)=x(b)\), and is of order \(n\) if \(x(a)\ne x(b)\). The latter case holds for Lebesgue-almost every ordered pair of interior endpoints.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:product-dimensions}]\phantomsection\label{proof:product-dimensions}
When \(\delta=d-1\), the prolate spheroid \(\partial E_{R,a}\) of Section~\ref{sec:elliptic-product} satisfies Proposition~\ref{prop:product-walk}. Every interior axial slice is a \((d-2)\)-sphere of positive radius whose convex hull fills the cross-section, and all interior levels are noncritical. When \(2\le\delta\le d-2\), put \(m=d-2\ge\delta\) and form \(V=\mathcal E\times M\subset\R^2\times\R^m=\R^d\), where \(\mathcal E=\{x^2/4+y^2=1\}\) and \(M\subset S^{m-1}\subset\R^m\) is a compact connected real-analytic \((\delta-1)\)-manifold of full affine span in \(\R^m\). By~\eqref{eq:product-height}, the squared norm on \(V\) depends only on \(x\) with \(h''(x)=3/2>0\). Since \(\conv(\mathcal E\times M)=(\conv\mathcal E)\times(\conv M)\) and \(M\) has full affine span on \(S^{m-1}\), the convex hull of each slice \(\{\pm\sqrt{1-v^2/4}\}\times M\) fills \((\conv V)\cap\{x=v\}\) at every \(|v|<2\), while the axial coordinate on \(\mathcal E\) has critical points only at \(x=\pm2\) (Figure~\ref{fig:product-localization}).

It remains to build such a spherical factor \(M\subset S^{m-1}\) when \(m\ge\delta\). If \(m=\delta\), simply take \(M=S^{\delta-1}\). If \(m>\delta\), send each \(u=(u_1,\ldots,u_\delta)\in S^{\delta-1}\) to the unit vector in \(\R^m\) proportional to
\[
       (u_1,\ldots,u_\delta,\,u_1^3,\,u_1^5,\,\ldots,\,u_1^{2(m-\delta)+1}).
\]
Normalizing the first \(\delta\) coordinates recovers \(u\) uniquely, so this map is a real-analytic embedding with antipodally symmetric image \(M\subset S^{m-1}\). Suppose a linear functional vanished on \(M\), and hence on the displayed polynomial vector. Averaging its values as we flip the signs of \(u_2,\ldots,u_\delta\) cancels all terms containing \(u_2,\ldots,u_\delta\), leaving an odd polynomial in \(u_1\) that vanishes on \([-1,1]\) and so vanishes identically. Repeating for each coordinate forces every coefficient to zero. Thus \(V=\mathcal E\times M\) is connected, real-analytic, without boundary and of full affine span in \(\R^d\). Each affine hyperplane in \(\R^d\) meets \(V\) in a set of intrinsic volume zero by analyticity~\cite{Mityagin2020}. Hence the sampling law gives each hyperplane probability zero, and Proposition~\ref{prop:product-walk} gives the dichotomy between \(x(a)=x(b)\) and \(x(a)\ne x(b)\) (holding for almost every pair \((a,b)\in(\inter\conv V)^2\)).
\end{proof}

The multiplicity of the shortest semiaxis matters. If there is just one shortest axis, the supporting sphere touches the ellipsoid at only two points.

\begin{proposition}\label{prop:shortest}
For any integer \(d\ge2\), let \(K_*\subset\R^d\) be a solid ellipsoid with positive semiaxes \(a_1,\ldots,a_d\) satisfying \(a_d<a_i\) for \(i<d\). Draw \(n\) sites independently by normalized \((d-1)\)-dimensional surface measure on \(\partial K_*\). Every interior point of \(K_*\) is a regular query. For each compact \(Q\subset\inter K_*\) there are \(C_Q>0\) and an integer \(n_Q\) such that every segment \(s\subset Q\) fixed before sampling satisfies
\[
 \E N_n(s)\le C_Q(1+|s|n^{1/(d-1)}),\qquad n\ge n_Q .
\]
For segments parallel to the shortest axis, \(\E N_n(s)\le C_Q\) for \(n\ge n_Q\). These constants may depend on the fixed semiaxes.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:shortest}]
Write an interior point as \(q=(w,z)\in\R^{d-1}\times\R\). The vertical line parallel to the shortest axis through \(q\) meets \(\partial K_*\) at \(p_\pm=(w,\pm b(w))\), where \(b(w)=a_d\sqrt{1-\sum_{i<d}w_i^2/a_i^2}>|z|\). On \(\partial K_*\), the relation \(z'^2=a_d^2(1-\sum_{i<d}w_i'^2/a_i^2)\) makes the lifted height depend on \(w'\) alone:
\[
 \|(w',z')\|^2=H(w')=a_d^2+\sum_{i<d}c_i w_i'^2,\qquad c_i=1-a_d^2/a_i^2>0.
\]
Because \(H\) is strictly convex in \(w'\), Jensen's inequality shows that any convex combination of lifted boundary points projecting to \(q=(w,z)\) has height at least \(H(w)\), with equality attained by interpolating between \(p_-\) and \(p_+\) with the barycentric weights \((1-z/b(w))/2\) and \((1+z/b(w))/2\) of \(q\). Hence \(L_{\partial K_*}(w,z)=H(w)\) throughout \(\inter K_*\). Since \(H\) is differentiable, \(L_{\partial K_*}\) has a unique supporting hyperplane at \(q\). Its gap at \((w',z')\in\partial K_*\) is
\[
 H(w')-H(w)-\nabla H(w)\cdot(w'-w)=\sum_{i<d}c_i(w'_i-w_i)^2,
\]
vanishing exclusively at the two contacts \(p_+\) and \(p_-\).

At both contacts, the last coordinate \(\pm b(w)\) is nonzero, so \(w'\) gives local coordinates on \(\partial K_*\) with positive definite Hessian \(2\operatorname{diag}(c_1,\ldots,c_{d-1})\). Because the boundary normal at \(p_\pm\) has nonzero vertical component, the chord \(p_+-p_-\) is transverse to \(T_{p_\pm}\partial K_*\), and the tangent spaces and chord span \(\R^d\). Moreover, \(q\) lies strictly between \(p_-\) and \(p_+\), giving strictly positive weights in its unique minimal representation. Every \(q\in\inter K_*\) is therefore regular, and Theorem~\ref{thm:manifold-fixed} yields the first bound. Along any vertical segment, the same two contacts and supporting ball serve every query point, so the common-ball estimate of Section~\ref{sec:regular-count} lowers the bound to \(C_Q\).
\end{proof}

\section{Isolated contacts of fourth order on a space curve}\label{sec:quartic-curve}
To exceed the linear intrinsic bound for curves, we group tetrahedra around a shared edge. One site from each of two rear arcs forms the edge; consecutive sites on a front arc complete the tetrahedra.

Let $H_u$ rotate about the $z$-axis by $u$ and translate vertically by $u$. Start with $B=(1,0,0)$, $R_\pm=(-1,\pm\sqrt 2,\pm\sqrt 2)$ (matching signs), and $C=(-1,0,0)$. The radius-$2$ sphere centred at $H_\tau C$ passes through $H_\tau B$ and $H_\tau R_\pm$. By the isometry $H_{-\tau}$, its power at phase $u$ depends only on $w=u-\tau$. At the front, rotation cancels the quadratic vertical term:
\[
 \|H_w B-C\|^2-4=w^2-2(1-\cos w)=w^4/12+O(w^6).
\]
At the rear, $\|H_w R_\pm-C\|^2-4=2w^2+O(|w|^3)$. All three powers are positive for small nonzero $w$. For spheres bitangent to a single helix, see~\cite[Lemma~2.1]{Erickson2003Nice} and~\cite[Lemma~4.2]{BochisSantos2006}.

These three helices specify local data, not a closed curve. Fix $0<\varepsilon<1/3$ and $M\ge4$ with $\varepsilon(M-1)>2$. We use a simple regular $2\pi$-periodic trigonometric polynomial loop with image $\Gamma$. For each $X\in\{B,R_+,R_-\}$, a local parametrization $\gamma_X$ of $\Gamma$ satisfies
\[
 \gamma_X^{(j)}(0)=\left.\frac{d^j}{du^j}H_u X\right|_{u=0}\quad (0\le j\le M).
\]
Every point of $\Gamma$ except $B,R_+,R_-$ lies strictly outside the closed reference ball of radius $2$ centred at $C$. To obtain $\Gamma$, first join the three short helical arcs smoothly outside this ball, then approximate the resulting periodic loop by trigonometric polynomials, correcting the derivatives at the three contacts. The existence proof is in Section~\ref{app:quartic-jets}.

\begin{theorem}\label{thm:quartic-curve}
For each \(0<\varepsilon<1/3\), there exist a real-analytic embedded circle \(\Gamma\subset\R^3\), two open balls \(U_-,U_+\) with disjoint closures in \(\inter\conv\Gamma\), positive constants \(c,c_1\), and an integer \(n_0\). Draw a sequence of independent sites uniformly by arclength on \(\Gamma\). For each \(n\ge n_0\), on an event of probability at least \(1-\exp(-c_1 n^{1/3})\), the first \(n\) sites have at least \(c n^{4/3-\varepsilon}\) Delaunay tetrahedra whose interiors meet \emph{every} segment joining \(U_-\) to \(U_+\). Almost surely this conclusion holds for all sufficiently large \(n\). In particular, each such fixed segment \(s\) satisfies
\[
      \liminf_{n\to\infty}\frac{\E N_n(s)}{n^{4/3-\varepsilon}}\ge c .
\]
The loop has a trigonometric polynomial parametrization. Almost surely no four sample sites are coplanar and no five are cospherical.
\end{theorem}

\paragraph{Idea of the proof.}
Put $h=1/n$. Fitting the sphere through two rear sites at phase separation $\Theta(h)$ and one front site changes the front power slope by $O(h^2)$. This balances the cubic slope at offsets of order $h^{2/3}$. Varying the sphere phase reverses the slope across a front interval of that width, letting the sphere pass through a second front site. Consecutive front sites and an isolated rear pair ensure emptiness. The endpoint balls lie on opposite sides of the contact triangle, so each joining segment meets the counted interiors.

Matching the three helical jets through order $M$ makes the power errors through the second derivative $o(h^2)$ on a phase window of width $T=n^{-\varepsilon}$ when $\varepsilon(M-1)>2$. There are $\Omega(T/h)$ isolated rear pairs yielding $\Omega(n^{1/3})$ tetrahedra each, with summably small failure probabilities (Sections~\ref{app:quartic-slopes} and~\ref{app:quartic-count}).

Figure~\ref{fig:order-four} gives the geometry used in the analytic approximation. At the two rear contacts the quadratic powers almost coincide in the plot. The front power has vanishing quadratic term. Its first derivative balances a rear-pair correction of order \(n^{-2}\) at a phase offset of order \(n^{-2/3}\). This leaves order \(n^{1/3}\) front sites available per successful rear edge. The derivative and emptiness estimates are proved in Section~\ref{app:quartic}.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/order_four_contact.pdf}
 \caption{Geometry and power scaling of a fourth-order contact. In (a), the query line \(\ell\) meets the interior of the contact triangle \(BR_+R_-\) at \(q_0\), while the circle in the plane \(z=y\) has the same tangent line and curvature vector as the front helix at \(B\) and also passes through \(R_+\) and \(R_-\). In (b), plotting sphere power against phase offset \(w=u-\tau>0\) on logarithmic axes contrasts the nearly coincident quadratic curves at \(R_\pm\) with the much flatter quartic curve \(w^4/12\) at \(B\). Differentiating the front power \(w^2-2(1-\cos w)\) with respect to \(w\) gives \(2(w-\sin w)\), asymptotic to \(w^3/3\), which reaches the rear-perturbation scale \(n^{-2}\) when \(w\) is of order \(n^{-2/3}\).}
 \label{fig:order-four}
\end{figure}

\subsection{Constructing the curve and its crossed tetrahedra}\label{app:quartic}
We first construct the analytic curve and its endpoint balls. We then prove that the circumball of four candidate sites excludes every other site when the rear guards are isolated and the front sites are consecutive, before counting the resulting tetrahedra.

\subsubsection{Closing three helical arcs}\label{app:quartic-jets}
We start from an exact one-parameter family of spheres and three helical arcs sharing one fourth-order contact and two quadratic contacts. Let \(H_u\) denote the screw isometry rotating the first two coordinates by angle \(u\) and translating the third by \(u\). Define the base points \(B=(1,0,0)\), \(R_\pm=(-1,\pm\sqrt2,\pm\sqrt2)\) with matching signs, and centre \(C=(-1,0,0)\). Let \(P_\tau(p)=\|p-H_\tau C\|^2-4\) be the power of the sphere of radius \(2\) centred at \(H_\tau C\). Applying \(H_{-\tau}\) returns the sphere centre to \(C\) and sends \(H_u X\) to \(H_{u-\tau}X\), so \(P_\tau(H_u X)\) depends only on \(w=u-\tau\). Expanding directly gives
\begin{align}
 P_\tau(H_uB)&=w^2-2(1-\cos w)=w^4/12+O(w^6),\label{eq:quartic-power}\\
 P_\tau(H_uR_\pm)&=w^2+2(1-\cos w)\pm2\sqrt2(w-\sin w)
                    =2w^2+O(|w|^3).\notag
\end{align}
Along the front helix \(u\mapsto H_u B\), spheres bitangent at symmetric phases \(\pm r\) have centre \((-r/\sin r,0,0)\) (studied by Erickson~\cite[Lemma~2.1]{Erickson2003Nice} and Bochi\c{s} and Santos~\cite[Lemma~4.2, pp.~116--117]{BochisSantos2006}), converging to our limiting sphere centred at \(C\) as \(r\to0\).

From these three short helical arcs around \(u=0\), we construct both a \(C^\infty\) closed curve keeping the helices exact and a real-analytic closed curve matching all derivatives at the three contacts through order \(M\ge4\). By~\eqref{eq:quartic-power}, for small \(\eta>0\), all six endpoints of the arcs \(|u|\le2\eta\) at \(\tau=0\) lie strictly outside the closed ball of centre \(C\) and radius \(2\). Because its exterior in \(\R^3\) is path connected, we may join those six endpoints in cyclic order by smooth arcs outside the ball, perturb them slightly so that the connecting arcs are disjoint and meet the helical arcs only at the joins, and smooth the joins. Parametrizing this simple \(C^\infty\) loop periodically lets each retained arc keep its screw phase \(u\).

To build the real-analytic loop \(\Gamma\), fix an integer \(M\ge4\) with \(\varepsilon(M-1)>2\). Truncated Fourier series of the periodic parametrization converge uniformly together with their derivatives up to order \(M+1\), though truncation slightly alters derivatives at the three contacts. To restore exact derivatives of orders \(0,\ldots,M\) at all three contact phases simultaneously, consider the linear map sending a trigonometric polynomial loop to those derivative jets at the three phases. Smooth bump loops supported near each contact realize arbitrary derivative data there, and their Fourier sums approximate them in \(C^M\). Thus the image of this linear map is a dense linear subspace of the finite-dimensional space of derivative data and hence equals the full space. Adding one trigonometric polynomial preimage per basis component supplies corrections tending to zero in \(C^{M+1}\) while matching all derivatives through order \(M\) at the three contacts.

Write \(\gamma_X(u)\) for the resulting analytic parametrization in local phase \(u\) based at \(X\in\{B,R_+,R_-\}\). Since \(\gamma_X(u)\) and \(H_u X\) agree through order \(M\) at \(u=0\), Taylor's formula bounds the \(j\)-th derivative of \(\gamma_X(u)-H_u X\) for \(j\in\{0,1,2\}\) by \(C|u|^{M+1-j}\), with \(C\) uniform along the converging Fourier approximations. Pick the three retained arcs small enough that at \(\tau=0\) the leading powers in~\eqref{eq:quartic-power} dominate the Taylor errors, and take a high enough Fourier degree. Then \(\Gamma\) stays an embedded trigonometric polynomial circle, \(P_0>0\) everywhere off the three contact points, and arclength speed stays bounded above and away from zero on each local arc.

Figure~\ref{fig:screw-motion} shows the reference motion and two views of a numerical trigonometric approximation.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/screw_two_views.pdf}
\caption{Top: four phases of the screw motion. Bottom: two views of the analytic loop $\Gamma$, which approximates a smooth joining of three short helical arcs.}
\label{fig:screw-motion}
\end{figure}

To check almost sure general position on \(\Gamma\), notice that the first three derivatives at \(B\) are \((0,1,1)\), \((-1,0,0)\), and \((0,-1,0)\), spanning \(\R^3\). If a sphere contained \(\Gamma\), the first three derivatives of its power along \(\Gamma\) would vanish at \(B\), forcing centre \(C\) and radius \(2\); yet for that sphere the fourth derivative at \(B\) equals \(2\ne0\). Every plane and sphere therefore meets \(\Gamma\) in a finite set of arclength zero by analyticity. Exposing sites successively and taking a countable union shows that almost surely no four sites are coplanar and no five are cospherical.

Finally, we place the two interior balls \(U_-,U_+\). In Figure~\ref{fig:order-four}(a), the triangle \(BR_+R_-\) lies in the plane \(\Pi=\{z=y\}\), which both rear arcs cross transversely because \((z-y)'=2\ne0\) at \(R_+\) and \(R_-\). Any supporting hyperplane to \(\conv\Gamma\) through a relative interior point of \(BR_+R_-\) would have to contain \(B,R_+,R_-\) and equal \(\Pi\), which is impossible since \(\Gamma\) crosses \(\Pi\). Thus the barycentre of \(BR_+R_-\) lies in \(\inter\conv\Gamma\). Pick two small open balls \(U_-,U_+\subset\inter\conv\Gamma\) on opposite sides of \(\Pi\) along the vertical line through that barycentre, close enough to the triangle that every segment joining \(U_-\) to \(U_+\) pierces the relative interior of \(BR_+R_-\) away from its edges. That crossing persists under small perturbations of the vertices. Any nondegenerate tetrahedron with one vertex close enough to \(R_+\), one close to \(R_-\), and two close to \(B\) therefore has both faces on its rear edge pierced through their relative interiors by every segment joining \(U_-\) to \(U_+\), putting an open segment inside the tetrahedron.

\subsubsection{The sphere through four sites}\label{app:quartic-slopes}
Two phase scales govern the construction: the rear-pair separation \(h=1/n\), and the shrinking matching window \(T=n^{-\varepsilon}\) where \(\Gamma\) tracks the helices closely. Take a rear pair near phase \(t\) separated by \(eh\) (\(1\le e\le 2\)), together with any two front sites in a window of width of order \(h^{2/3}\). Proposition~\ref{prop:four-sites} builds a sphere through those four sites whose open ball misses \(\Gamma\) except between the two front sites and within \(O(h)\) of the two rear sites.

\begin{proposition}\label{prop:four-sites}
Fix \(0<\varepsilon<1/3\) and the curve \(\Gamma\subset\R^3\) built in Subsection~\ref{app:quartic-jets} with \(\varepsilon(M-1)>2\). There exist \(C>0\) and an integer \(n_0\) such that the following holds for each \(n\ge n_0\). Put \(h=1/n\) and \(T=n^{-\varepsilon}\). For any \(0\le t\le T/2\), \(1\le e\le2\), and \(f<g\) in \(t+[1,2]h^{2/3}\), there is a sphere through
\[
   \gamma_{R_+}(t),\qquad \gamma_{R_-}(t+eh),\qquad \gamma_B(f),\qquad \gamma_B(g)
\]
whose open ball meets \(\Gamma\) only in the union of three sets: the front arc \(\gamma_B(u)\) for \(f<u<g\), and the rear neighbourhoods \(\gamma_{R_+}(u)\) with \(|u-t|\le Ch\) and \(\gamma_{R_-}(u)\) with \(|u-(t+eh)|\le Ch\). The same \(C\) and \(n_0\) work uniformly, however small \(g-f\).
\end{proposition}

\begin{proof}
Whenever \(|u|\le 2T\) and \(0\le\tau\le T\), derivative matching gives \(\|\gamma_X^{(j)}(u)-H_u^{(j)}X\|=O(T^{M+1-j})\) for \(j\in\{0,1,2\}\). Because \(|u|\le 2T\) and \(\varepsilon(M-1)>2\) makes \(T^{M-1}=o(h^2)\), the errors in \(P_\tau(\gamma_X(u))\) and its first derivative are \(O(T^{M+1})\) and \(O(T^M)\), and in its second derivative \(O(T^{M-1})=o(h^2)\). On the rest of the retained arcs where \(2T<|u|\), we have \(|u|\le 2|u-\tau|\), so the Taylor errors are absorbed by the leading powers in~\eqref{eq:quartic-power}. Combining both regimes gives the uniform bounds for \(0\le\tau\le T\):
\begin{equation}\label{eq:quartic-robust}
 P_\tau(\gamma_{R_\pm}(u))\ge c|u-\tau|^2-o(h^2),\qquad
 (P_\tau\circ\gamma_B)''(u)\ge c|u-\tau|^2-o(h^2).
\end{equation}
Outside the three retained arcs, compactness and \(P_0>0\) keep \(P_\tau\) bounded below by a fixed positive constant for all \(0\le\tau\le T\) and large \(n\).

We build the sphere through the four sites by tuning \(\tau\) and adding an affine correction to \(P_\tau\). Write \(\pi(x,y,z)=(x,y)\) for horizontal projection. For \(\kappa\in[0,4]\), set \(\tau=t+\kappa h\) and let \(A_\kappa(x,y)\) be the unique affine function of \((x,y)\) interpolating the values of \(P_\tau\) at \(\gamma_{R_+}(t)\), \(\gamma_{R_-}(t+eh)\), and \(\gamma_B(f)\). As \(n\to\infty\), their horizontal triangle tends to the nondegenerate triangle with vertices \((-1,\sqrt2)\), \((-1,-\sqrt2)\), and \((1,0)\). At the rear sites, \(P_\tau(\gamma_{R_+}(t))=2\kappa^2 h^2+o(h^2)\) and \(P_\tau(\gamma_{R_-}(t+eh))=2(e-\kappa)^2 h^2+o(h^2)\), while at the front site \(f-\tau=O(h^{2/3})\) and the jet-matching error above give \(P_\tau(\gamma_B(f))=O(h^{8/3})+O(T^{M+1})=o(h^2)\). Thus all coefficients of \(A_\kappa\) are \(O(h^2)\). Because both rear projections approach \((-1,\pm\sqrt2)\) with equal \(x\)-coordinates, the \(y\)-slope satisfies
\[
       h^{-2}\partial_y A_{\kappa}
       =\frac{2\kappa^2-2(e-\kappa)^2}{2\sqrt2}+o(1)
       =\frac{2e\kappa-e^2}{\sqrt2}+o(1).
\]

Subtracting \(A_\kappa\circ\pi\) from \(P_\tau\) adds only an affine function to \(\|p\|^2\), producing the power of a new sphere through \(\gamma_{R_+}(t)\), \(\gamma_{R_-}(t+eh)\), and \(\gamma_B(f)\). Let \(F_\kappa(u)=(P_\tau-A_\kappa\circ\pi)(\gamma_B(u))\) be its restriction to the front arc. Because \(\gamma_B'(t)\) has horizontal projection near \((0,1)\), differentiating at \(u=t+\xi h^{2/3}\) with \(1\le\xi\le2\) compares the front slope \(w^3/3\) against \(\partial_y A_\kappa\):
\[
             h^{-2} F_{\kappa}'(u)=\frac{\xi^3}{3}-\frac{2e\kappa-e^2}{\sqrt2}+o(1),
\]
uniformly over \(1\le\xi\le2\) and \(0\le\kappa\le4\). At \(\kappa=0\), this derivative is strictly positive on \(t+[1,2]h^{2/3}\) because \(\xi^3/3+e^2/\sqrt2\ge 1/3+1/\sqrt2>0\). At \(\kappa=4\), it is strictly negative throughout because \(\xi^3/3\le 8/3<7/\sqrt2\le(8e-e^2)/\sqrt2\) for all \(1\le e\le2\). Since \(F_\kappa(f)=0\) for every \(\kappa\) and \(g>f\), integrating gives \(F_0(g)>0>F_4(g)\), so by continuity some \(\kappa\in(0,4)\) achieves \(F_\kappa(g)=0\) as well. Notably, this sign argument works for arbitrarily close front sites \(f<g\).

\paragraph{Where can the ball meet the curve?}
Write \(F=F_\kappa\) for the sphere just found. Since \(A_\kappa\circ\pi\) has magnitude \(O(h^2)\) on compact \(\Gamma\) and \(0\le\tau-t\le 4h\),~\eqref{eq:quartic-robust} forces positive power everywhere off the three retained arcs and on the rear arcs outside distance \(Ch\) of \(\gamma_{R_+}(t)\) and \(\gamma_{R_-}(t+eh)\). On the front arc, subtracting the affine function \(A_\kappa\circ\pi\) adds only a bounded error \(O(h^2\|\gamma_B''(u)\|)=O(h^2)\) to the second derivative, so~\eqref{eq:quartic-robust} gives \(F''(u)\ge c(u-\tau)^2-Ch^2\). Throughout \([f,g]\), we have \(u-\tau\ge h^{2/3}-4h\ge h^{2/3}/2\) for large \(n\). Thus \(F\) is strictly convex on \([f,g]\) with \(F(f)=F(g)=0\), making \(F(u)<0\) on \((f,g)\) and \(F'(f)<0<F'(g)\).

To rule out any second negative interval on the front arc, expand \(F(u)\) around the closer endpoint \(v\in\{f,g\}\) by Taylor's integral remainder formula. Setting \(\lambda=(u-v)/(v-\tau)\) so that \(v-\tau+r(u-v)=(v-\tau)(1+\lambda r)\) for \(r\in[0,1]\), we get for every phase \(u\) on the front arc
\[
 F(u)-F'(v)(u-v)
 =\int_0^1 (1-r)(u-v)^2 F''(v+r(u-v))\,dr
 \ge (u-v)^2\big(c(v-\tau)^2/6-Ch^2/2\big),
\]
using the elementary bound \(\int_0^1 (1-r)(1+\lambda r)^2\,dr=((\lambda+2)^2+2)/12\ge1/6\) for all real \(\lambda\). Because \(|v-\tau|\ge h^{2/3}/2\), the bracket is positive for large \(n\). Applying this with \(v=f\) and \(F'(f)<0\) gives \(F(u)>0\) for \(u<f\), and applying it with \(v=g\) and \(F'(g)>0\) gives \(F(u)>0\) for \(u>g\). All front points inside the open ball therefore lie in \((f,g)\).
\end{proof}

\subsubsection{How many such tetrahedra occur?}\label{app:quartic-count}
To convert Proposition~\ref{prop:four-sites} into Theorem~\ref{thm:quartic-curve}, we lay down a grid of disjoint rear test guards along \([0,T/3]\) and count front sites inside each matching window \(I_j\). Because the \(n\) sites are drawn independently and moving one site alters at most two disjoint guard outcomes, bounded differences concentrates the usable rear edges, while a binomial lower tail ensures order \(n^{1/3}\) front sites in every window simultaneously.

Choose evenly spaced grid phases \(t_j\in[0,T/3]\) at separation \(Lh\) for a large constant \(L\) fixed below. Around each \(t_j\), define a \emph{rear test} at index \(j\) that succeeds if two isolation events occur simultaneously. First, the arc through \(R_+\) receives one site in \(t_j+[0,1/4]h\) and none elsewhere in the guard \(t_j+[-D,D]h\); second, the arc through \(R_-\) receives one site in \(t_j+[3/2,7/4]h\) and none elsewhere in \(t_j+[-D,D]h\). Here we fix \(D\) large enough to cover the \(Ch\)-neighbourhoods of Proposition~\ref{prop:four-sites}, and put \(L>2D\) so distinct guards are pairwise disjoint. Whenever test \(j\) succeeds, its rear phases are \(t\in t_j+[0,1/4]h\) and \(t+eh\) with \(1\le e\le 2\). Pair each \(t_j\) with the deterministic front window \(I_j=t_j+[5/4,7/4]h^{2/3}\) (Figure~\ref{fig:four-sites}(a)). Because each target interval has mass at least \(ch\) and the union of both guards has mass at most \(Ch\), test \(j\) succeeds with probability at least \(n(n-1)(ch)^2(1-Ch)^{n-2}\), bounded below by a positive constant independent of \(n\) and \(j\).

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/four_sites.pdf}
 \caption{Counting crossed tetrahedra along a shared rear edge. In (a), guard intervals of width \(2Dh\) isolate one site on each rear arc, while four front sites inside \(I_j\) provide three consecutive front pairs (including \(f,g\)). In (b), those three pairs form three Delaunay tetrahedra sharing the same rear edge; along any segment \(s\) joining \(U_-\) to \(U_+\), four open circles mark triangular face crossings and double rings mark entry into and exit from the middle tetrahedron using \(f,g\) (front spacing enlarged).}
 \label{fig:four-sites}
\end{figure}

There are order \(T/h=n^{1-\varepsilon}\) disjoint rear tests. Moving one sample site alters at most two guard tests, so McDiarmid's bounded differences inequality~\cite{McDiarmid1989} ensures at least \(cn^{1-\varepsilon}\) successful tests except with probability at most \(\exp(-c'n^{1-2\varepsilon})\). Meanwhile, for large \(n\), any rear phase \(t\in t_j+[0,1/4]h\) satisfies \(I_j\subset t+[1,2]h^{2/3}\). Each individual window \(I_j\) has sampling mass comparable to \(h^{2/3}=n^{-2/3}\), holding a binomial count of order \(n^{1/3}\) front sites in expectation. Applying a Chernoff lower-tail bound to each \(I_j\) and taking a union bound over all \(O(n)\) indices \(j\) (which requires no independence across overlapping windows) yields at least \(cn^{1/3}\) front sites inside \emph{every} \(I_j\), except with probability \(O(n)\exp(-c'n^{1/3})\).

Now pair successful rear edges with consecutive front sites as in Figure~\ref{fig:four-sites}(b). Ordering the \(m_j\ge1\) front sites inside \(I_j\) by phase gives \(m_j-1\) consecutive pairs, and Proposition~\ref{prop:four-sites} pairs each with the isolated rear edge of test \(j\) to form a tetrahedron with empty open circumball. By Section~\ref{app:quartic-jets}, sample general position holds almost surely, making each tetrahedron a full-dimensional Delaunay cell pierced by every segment from \(U_-\) to \(U_+\). Crucially, even if tests share front sites, their rear vertices sit in disjoint guards, keeping all counted tetrahedra distinct. Let \(G_n\) be the event where both concentration bounds and general position hold. On \(G_n\), simultaneously for \emph{every} segment \(s\) joining \(U_-\) to \(U_+\),
\begin{equation}\label{eq:quartic-charge}
             N_n(s)\ge \sum_{j\ \mathrm{successful}}(m_j-1)
                     \ge c\, n^{1-\varepsilon} n^{1/3}.
\end{equation}
Because \(0<\varepsilon<1/3\) implies \(1-2\varepsilon>1/3\), combining both failure bounds gives \(\Prob(G_n^c)\le\exp(-c_1 n^{1/3})\) for some \(c_1>0\) and large \(n\). By Borel--Cantelli,~\eqref{eq:quartic-charge} holds eventually almost surely simultaneously for all joining segments (even chosen after sampling), and taking expectations gives \(\E N_n(s)\ge cn^{4/3-\varepsilon}\Prob(G_n)\) for Theorem~\ref{thm:quartic-curve}.

\subsection{A quartic contact along a fixed interval}\label{sec:exact-family}\label{app:exact-family}
In Section~\ref{app:quartic}, the single analytic curve matched the helical contact orders at one point and lost a factor \(n^\varepsilon\) in the count of rear edges. Whenever an exact one-parameter family of empty spheres keeps one fourth-order contact and two quadratic contacts over a \emph{fixed} interval \([0,T_0]\), we adapt the empty-circumball construction of Section~\ref{app:quartic-slopes} and the disjoint-guard count of Section~\ref{app:quartic-count}. This supplies order \(n\) rear edges and reaches the full exponent \(4/3\), whether the curve has one component (Corollary~\ref{cor:smooth-curve}) or two (Corollary~\ref{cor:analytic-link}).

Let \(\Gamma\subset\R^3\) be a compact smooth embedded curve without boundary, possibly with multiple connected components. Choose three pairwise disjoint arcs on \(\Gamma\) with smooth injective parametrizations \(b,r_+,r_-\colon J\to\Gamma\) of nonzero velocity, defined on \(J=[-\eta,T_0+\eta]\) for fixed constants \(T_0,\eta>0\). Here \(u\in J\) is the phase along each arc, with \(b\) tracing the front arc and \(r_+,r_-\) tracing the two rear arcs. Suppose there is a smooth one-parameter family of spheres indexed by \(t\in[0,T_0]\), with centre \(c(t)\), radius \(\rho(t)\) and power \(P_t(x)=\|x-c(t)\|^2-\rho(t)^2\). Assume that along the three arcs,
\begin{equation}\label{eq:exact-family}
 P_t(b(u))=a_B(u,t)(u-t)^4,\qquad
 P_t(r_\pm(u))=a_\pm(u,t)(u-t)^2 ,
\end{equation}
where \(a_B,a_+,a_-\) are continuous and strictly positive on \(J\times[0,T_0]\), while \(P_t>0\) everywhere else on \(\Gamma\setminus\{b(t),r_+(t),r_-(t)\}\).

Before constructing the empty circumballs and counting tetrahedra in Proposition~\ref{prop:exact-family}, we check that these contact orders force the three contacts onto the osculating plane of \(b\). Lemma~\ref{lem:circle} proves that the three contacts lie on the osculating circle of \(b\) at \(b(t)\), that the relative interior of their triangle lies in \(\inter\conv\Gamma\), and that the rear chord coefficients have opposite signs, which allows us to tilt the sphere across the front window.

\begin{lemma}\label{lem:circle}
Let the three arcs of \(\Gamma\subset\R^3\) and the family of spheres satisfy~\eqref{eq:exact-family} with the positivity conditions above. For every \(t\in[0,T_0]\), the contacts \(b(t),r_+(t),r_-(t)\) lie on the osculating circle of \(b\) at \(b(t)\), and the relative interior of their triangle lies in \(\inter\conv\Gamma\). Moreover, after interchanging the two rear labels once if necessary, the coefficients in the unique decomposition
\[
 b'(t)=\alpha_+(t)(r_+(t)-b(t))+\alpha_-(t)(r_-(t)-b(t))
\]
are continuous and satisfy \(\alpha_+(t)>0>\alpha_-(t)\) throughout \([0,T_0]\).
\end{lemma}

\begin{proof}
At any fixed \(t\in[0,T_0]\), consider the spatial affine function \(\Lambda_t(x)=\partial_t P_t(x)\), which holds \(x\) fixed while differentiating \(P_t\) in \(t\), and has linear part \(-2c'(t)\). Whenever \(x(t)\) moves along a contact of \(P_t\), differentiating \(P_t(x(t))=0\) gives \(\Lambda_t(x(t))+\nabla_x P_t(x(t))\cdot x'(t)=0\). Since \(x'(t)\) is tangent to the sphere, the second term vanishes, leaving \(\Lambda_t(x(t))=0\) at all three contacts. Put \(F(u,t)=P_t(b(u))\). Along the diagonal \(u=t\), the \(u\)-derivatives of orders \(0\) through \(3\) vanish identically while \(F_{uuuu}(t,t)=24a_B(t,t)>0\). Differentiating along \(u=t\) therefore yields
\[
 \frac{d^j}{du^j}\Lambda_t(b(u))\big|_{u=t}=0\quad(0\le j\le2),
 \qquad
 \frac{d^3}{du^3}\Lambda_t(b(u))\big|_{u=t}=-24a_B(t,t)\ne0.
\]
Hence \(c'(t)\ne0\), making \(\Pi_t=\{\Lambda_t=0\}\) a well-defined plane containing \(b(t),r_+(t),r_-(t)\). Moreover, the vanishing first two derivatives place both \(b'(t)\) and \(b''(t)\) parallel to \(\Pi_t\), while the nonzero third derivative implies that the front arc \(b\) crosses \(\Pi_t\) with third-order contact at \(u=t\). Next, \(F_u(t,t)=0\) and \(F_{uu}(t,t)=0\) give \((b(t)-c(t))\cdot b'(t)=0\) and \((b(t)-c(t))\cdot b''(t)=-\|b'(t)\|^2\). Since \(b'(t)\ne0\), the vectors \(b'(t)\) and \(b''(t)\) are linearly independent and span \(\Pi_t\), identifying \(\Pi_t\) as the osculating plane of \(b\) at \(b(t)\). Projecting \(c(t)\) orthogonally onto \(\Pi_t\) preserves both dot products, showing that the projected centre is the centre of curvature and hence that the sphere meets \(\Pi_t\) along the osculating circle of \(b\) at \(b(t)\).

Because the three contacts \(b(t),r_+(t),r_-(t)\) are distinct points on this circle, the rear chords \(r_+(t)-b(t)\) and \(r_-(t)-b(t)\) form a basis for the directions parallel to \(\Pi_t\). Inside \(\Pi_t\), let \(N(t)\) be the unit inward normal to the osculating circle at \(b(t)\), which is orthogonal to \(b'(t)\). Both chords point strictly into the half-plane containing the interior of the circle and therefore have strictly positive inner product with \(N(t)\). Taking the inner product of \(b'(t)=\alpha_+(t)(r_+(t)-b(t))+\alpha_-(t)(r_-(t)-b(t))\) with \(N(t)\) shows that the two positive terms would have to add to zero unless \(\alpha_+(t)\) and \(\alpha_-(t)\) are nonzero (since \(b'(t)\ne0\)) and carry opposite signs. Continuity over \([0,T_0]\) preserves this sign separation after at most one relabelling of \(r_+\) and \(r_-\). Finally, any supporting plane to \(\conv\Gamma\) through a relative interior point of the contact triangle would contain all three vertices and thus coincide with \(\Pi_t\), which is ruled out because \(b\) crosses \(\Pi_t\) with third-order contact at \(b(t)\).
\end{proof}

\begin{proposition}\label{prop:exact-family}
Let \(\Gamma\subset\R^3\) be a compact smooth embedded curve without boundary whose three arcs and supporting spheres satisfy~\eqref{eq:exact-family} and the positivity conditions above. Then there exist open balls \(U_-,U_+\) with disjoint closures in \(\inter\conv\Gamma\) having the following property. Draw a sequence of independent sites on \(\Gamma\) from a law assigning zero probability to sets of arclength zero. On the three marked arcs, assume that every measurable subset occupying a fraction \(r\) of the total length of \(\Gamma\) receives probability between \(mr\) and \(Mr\) for fixed constants \(0<m\le M<\infty\). Then there exist \(c,c_1>0\) and an integer \(n_0\) such that for every \(n\ge n_0\), with probability at least \(1-\exp(-c_1 n^{1/3})\), at least \(cn^{4/3}\) tetrahedra belong to every Delaunay triangulation of the first \(n\) sites and have interiors meeting every segment joining \(U_-\) to \(U_+\). Almost surely this holds for all sufficiently large \(n\), and every fixed joining segment \(s\) satisfies \(\liminf_{n\to\infty}n^{-4/3}\E N_n(s)\ge c\).
\end{proposition}

\begin{proof}
Pick the centres of two small open balls \(U_-,U_+\subset\inter\conv\Gamma\) on opposite sides of the triangle \(b(0)r_+(0)r_-(0)\) along the normal through its barycentre. By Lemma~\ref{lem:circle} and compactness, shrinking both balls ensures that every segment joining \(U_-\) to \(U_+\) pierces \(b(0)r_+(0)r_-(0)\) with a uniform margin from its edges. Picking \(0<T\le T_0\) sufficiently small preserves this crossing for every triangle formed on the three arcs at phases in \([0,T]\). Any nondegenerate tetrahedron built from two front sites and one site on each rear arc at phases in \([0,T]\) therefore has both faces on its rear edge pierced through their relative interiors by every segment joining \(U_-\) to \(U_+\), placing an open subsegment inside the tetrahedron.

\paragraph{Finding the circumsphere.}
Put \(h=1/n\), choose rear sites \(r_+(t)\) and \(r_-(t+eh)\) with \(0\le t\le T/2\) and \(1\le e\le2\), and choose front sites \(b(f)\) and \(b(g)\) with \(f<g\) in \(t+[\xi_1,\xi_2]h^{2/3}\), where \(0<\xi_1<\xi_2\) will be fixed independently of \(n\). For any \(k\in[0,e]\), put \(\tau=t+kh\). Define \(A_k\) on \(\R^3\) by interpolating the values of \(P_\tau\) at \(r_+(t)\), \(r_-(t+eh)\), and \(b(f)\) on their affine plane and extending constantly along its normal. At these three sites, \(P_\tau\) equals \(a_+(t,\tau)k^2h^2\), \(a_-(t+eh,\tau)(e-k)^2h^2\), and \(O(h^{8/3})\), and their triangle converges uniformly to the nondegenerate contact triangle at phase \(t\). Hence both \(A_k\) and \(\nabla A_k\) are \(O(h^2)\) on compact \(\Gamma\), making \(Q_k=P_\tau-A_k\) the power of a sphere through \(r_+(t)\), \(r_-(t+eh)\), and \(b(f)\).

To vary \(Q_k\) across the front window, extend the three barycentric coordinates of the interpolation triangle constantly along its normal. Their gradients converge uniformly to those of the contact triangle at phase \(t\), so the directional derivatives along \(b'(t)\) of the two rear barycentric coordinates approach the coefficients \(\alpha_+(t)\) and \(\alpha_-(t)\) from Lemma~\ref{lem:circle}. Put \(u=t+\xi h^{2/3}\) and \(D_\pm(t)=a_\pm(t,t)\alpha_\pm(t)\), where Lemma~\ref{lem:circle} ensures \(D_+(t)>0>D_-(t)\) on \([0,T]\). Differentiating \(F(u,\tau)=P_\tau(b(u))\) yields \(F_u(u,\tau)=4a_B(\tau,\tau)(u-\tau)^3+O((u-\tau)^4)\). Subtracting \(\nabla A_k\cdot b'(u)\) leaves
\[
 h^{-2}(Q_k\circ b)'(u)
 =4a_B(t,t)\xi^3-D_+(t)k^2-D_-(t)(e-k)^2+o(1)
\]
uniformly over \(t\in[0,T/2]\), \(e\in[1,2]\), \(k\in[0,e]\), and \(\xi\in[\xi_1,\xi_2]\). Fix \(\xi_2>0\) small enough that \(4\max_t a_B(t,t)\xi_2^3<\min_t D_+(t)/2\) and set \(\xi_1=\xi_2/2\). Since \(D_-(t)<0<D_+(t)\) and \(e\ge1\), at \(k=0\) the term \(-D_-(t)e^2>0\) makes the derivative positive throughout the front window. At \(k=e\), our choice of \(\xi_2\) keeps \(4a_B(t,t)\xi^3-D_+(t)e^2<-\tfrac12 D_+(t)<0\) across the window. Because every \(Q_k\) vanishes at \(b(f)\) and \(g>f\), integrating gives \(Q_0(b(g))>0>Q_e(b(g))\) regardless of how small \(g-f\) is, yielding \(k\in(0,e)\) with \(Q=Q_k\) vanishing at all four sites. Moreover, the four sites are affinely independent: the affine difference \(Q_e-Q_0\) vanishes on the plane of the first three sites, whereas \(Q_e(b(g))<0<Q_0(b(g))\) keeps \(b(g)\) off that plane.

\paragraph{Locating the ball.}
On both rear arcs, uniform positivity of \(a_\pm\) and the \(O(h^2)\) size of \(A_k\) give \(Q(r_\pm(u))\ge a_0(u-\tau)^2-Ch^2\) for a uniform \(a_0>0\), forcing \(Q>0\) outside \(|u-t|\le D_0 h\) for a fixed \(D_0\). On the compact closure of the complement of the three arcs, \(P_\tau\) stays bounded away from zero (vanishing only inside the open interior of \(J\)), so the \(O(h^2)\) shift keeps \(Q>0\) there as well. On the front arc, put \(H(u)=Q(b(u))\). In a fixed neighbourhood of \(\tau\), uniform Taylor expansion gives \(H''(u)\ge a(u-\tau)^2-Ch^2\) with \(a>0\), while compactness keeps \(H>0\) elsewhere on \(b\). On \([f,g]\), we have \(u-\tau\ge\xi_1 h^{2/3}/2\) for large \(n\), so \(H\) is strictly convex between its roots \(f\) and \(g\), giving \(H'(f)<0<H'(g)\). For any \(u\) in the Taylor neighbourhood outside \([f,g]\), expanding around the closer endpoint \(v\in\{f,g\}\) with \(\lambda=(u-v)/(v-\tau)\) again yields
\[
 H(u)\ge H'(v)(u-v)+(u-v)^2\bigl(a(v-\tau)^2/6-Ch^2/2\bigr)>0
\]
for large \(n\), since \(H'(v)(u-v)>0\) and \(|v-\tau|\ge\xi_1 h^{2/3}/2\). The closed ball of \(Q\) thus meets \(\Gamma\) solely inside \([f,g]\) on the front arc and within \(|u-t|\le D_0 h\) on each rear arc.

\paragraph{Counting the tetrahedra.}
Lay down the disjoint guard grid of Section~\ref{app:quartic-count} on \([0,T/3]\). At phases \(t_j\) spaced by \(Lh\), require one site on \(r_+\) in \(t_j+[0,1/4]h\), one site on \(r_-\) in \(t_j+[3/2,7/4]h\), and no other rear sites in either guard \(t_j+[-D,D]h\), choosing \(D>D_0+2\) and \(L>2D\). Because nonzero-velocity arcs convert phase length to arclength up to uniform factors, each target interval has mass at least \(a'h\) and the two guards together have mass at most \(A'h\). Every test therefore succeeds with probability at least \(n(n-1)(a'h)^2(1-A'h)^{n-2}\ge c_0>0\). Across the order \(n\) pairwise disjoint guards, McDiarmid's bounded differences inequality yields at least \(c'n\) successful rear tests outside probability \(\exp(-c''n)\). Fixing \(\xi_1<\xi_1'<\xi_2'<\xi_2\), every interval \(t_j+[\xi_1',\xi_2']h^{2/3}\) lies inside \(t+[\xi_1,\xi_2]h^{2/3}\) for large \(n\) and has mass of order \(h^{2/3}\). A binomial lower tail and union bound thus give at least \(c'n^{1/3}\) front sites in every window except with probability \(O(n)\exp(-c''n^{1/3})\). Pairing each successful rear edge with every consecutive pair of front sites in its window produces distinct tetrahedra whose closed circumballs contain no other sampled site. At least \(cn^{4/3}\) tetrahedra therefore belong to \emph{every} Delaunay triangulation and meet every segment from \(U_-\) to \(U_+\). Since \(\exp(-c''n)+O(n)\exp(-c''n^{1/3})\le\exp(-c_1 n^{1/3})\) is summable in \(n\), Borel--Cantelli gives the eventual almost-sure bound for all joining segments at once, and taking expectations yields the fixed-segment liminf.
\end{proof}

\subsection{A connected smooth curve}

To obtain a smooth closed curve $\Gamma_\infty$, retain the exact arcs $u\mapsto H_u X$ for $|u|\le 2\eta$ and $X\in\{B,R_+,R_-\}$, with $\eta>0$ small. Join the six endpoints in cyclic order by disjoint smooth arcs outside the closed reference ball to form one embedded circle, preserving the retained arcs (Figure~\ref{fig:curve-counterexamples}(a)).

\begin{corollary}\label{cor:smooth-curve}
There exist a \(C^\infty\) embedded circle \(\Gamma_\infty\subset\R^3\), two open balls \(U_-,U_+\) with disjoint closures contained in \(\inter\conv\Gamma_\infty\), positive constants \(c,c_1\), and an integer \(n_0\) with the following property. Sample a sequence of independent sites uniformly by arclength on \(\Gamma_\infty\). For each \(n\ge n_0\), with probability at least \(1-\exp(-c_1n^{1/3})\), at least \(cn^{4/3}\) tetrahedra belong to every Delaunay triangulation of the first \(n\) sites and each of their interiors meets every segment joining \(U_-\) to \(U_+\). Almost surely this holds for all sufficiently large \(n\). In particular, each fixed joining segment \(s\) satisfies \(\liminf_{n\to\infty}n^{-4/3}\E N_n(s)\ge c\).
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:smooth-curve}]\phantomsection\label{app:smooth-curve}
Take the compact \(C^\infty\) embedded loop \(\Gamma_\infty\) from Section~\ref{app:quartic-jets} prior to Fourier approximation, which contains the exact helical arcs \(b(u)=H_u B\) and \(r_\pm(u)=H_u R_\pm\) over an open phase interval around \(0\). Each helix is injective (its third coordinate grows at unit speed) with positive constant speed. Fix \(\eta>0\) small enough that the three arcs are exact and pairwise disjoint for \(|u|\le 2\eta\), and that by~\eqref{eq:quartic-power} the smooth quotients \(P_t(b(u))/(u-t)^4\) and \(P_t(r_\pm(u))/(u-t)^2\) (which depend only on \(u-t\) and extend through zero with values \(1/12,2,2\)) stay strictly positive on \(|u-t|\le 3\eta\).

At \(t=0\), the compact complement of the open arcs \(|u|<2\eta\) lies outside the reference sphere (\(P_0>0\)). By continuity, \(P_t>0\) persists on that complement for all \(t\in[0,T_0]\) once \(0<T_0<\eta\) is chosen small. Restricting the parametrizations to \(J=[-\eta,T_0+\eta]\), any helical point with \(|u|\le 2\eta\) outside \(J\) satisfies \(\eta\le|u-t|\le 3\eta\) for \(t\in[0,T_0]\), keeping \(P_t>0\) there as well. Thus \(\Gamma_\infty\) satisfies~\eqref{eq:exact-family} and all positivity hypotheses of Section~\ref{sec:exact-family} with constant arclength density, and Proposition~\ref{prop:exact-family} gives \(U_-,U_+\) and the \(n^{4/3}\) bounds.
\end{proof}

\subsection{Two analytic components on one family of supporting spheres}\label{app:analytic-link}
We now construct the two disjoint real-analytic circles of Corollary~\ref{cor:analytic-link} explicitly. Recall that stereographic projection \(\sigma\colon S^3\setminus\{(0,0,1,0)\}\to\R^3\) from the pole \((0,0,1,0)\in S^3\subset\R^4\) onto the equatorial hyperplane \(x_3=0\) maps every \(2\)-sphere section of \(S^3\) missing the pole onto a sphere in \(\R^3\) (and maps the open spherical cap containing the pole, minus the pole itself, to the sphere's exterior). Put two closed curves on \(S^3\) modeled on the trigonometric moment curve \(u\mapsto(\cos u,\sin u,\cos 2u,\sin 2u)\)~\cite[Sec.~5, Eq.~(5.1)]{SanyalSottileSturmfels2011}, and sweep a moving hyperplane across \(\R^4\). We make the hyperplane height a trigonometric polynomial with one fourth-order zero on the first curve and two quadratic zeros on the second, realizing Proposition~\ref{prop:exact-family} upon projection.

For the two-component example, identify $\R^4$ with $\mathbb C^2$ and put $a=\sqrt{14/15}$ and $b=1/\sqrt{15}$. The circles on $S^3$ are the images of the following parametrizations, with $u$ modulo $2\pi$:
\[
 X(u)=(ae^{iu},be^{2iu}),\qquad Y(u)=\bigl(\tfrac{a(1+3i)}4e^{iu},\tfrac{b(-4+3i)}2e^{2iu}\bigr).
\]
Stereographic projection $\sigma(x)=(x_1,x_2,x_4)/(1-x_3)$ yields $\beta=\operatorname{im}(\sigma\circ X)$ and $\varrho=\operatorname{im}(\sigma\circ Y)$. Their union $\Gamma_{\rm link}=\beta\cup\varrho$ has two components because the first complex coordinates of $X$ and $Y$ have different moduli (Figure~\ref{fig:curve-counterexamples}(b)).

\begin{corollary}\label{cor:analytic-link}
There exist two disjoint real-analytic embedded circles in \(\R^3\) whose union \(\Gamma_{\rm link}\) has the following property. There are open balls \(U_-,U_+\) with disjoint closures in \(\inter\conv\Gamma_{\rm link}\), positive constants \(c,c_1\), and an integer \(n_0\). Draw a sequence of independent sites from normalized arclength on \(\Gamma_{\rm link}\). The probability of sampling either component is its fraction of the total length. For each \(n\ge n_0\), with probability at least \(1-\exp(-c_1n^{1/3})\), the first \(n\) sites have at least \(cn^{4/3}\) Delaunay tetrahedra whose interiors meet every segment joining \(U_-\) to \(U_+\). This holds eventually almost surely. In particular, every fixed joining segment \(s\) satisfies \(\liminf_{n\to\infty} n^{-4/3}\E N_n(s)\ge c\).
\end{corollary}

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/curve_counterexamples.pdf}
\caption{Samples of size $4096$: (a) $\Gamma_\infty$; (b) $\Gamma_{\rm link}=\beta\cup\varrho$. Shading marks a support sphere. Insets clip the same 13 and 30 tetrahedra near $s$ (top) and their shared rear edge $e$ (bottom). Locator boxes and $s$ are not to scale.}
\label{fig:curve-counterexamples}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:analytic-link}]
Identify \(\R^4\) with \(\mathbb C^2\) via \(z_1=x_1+ix_2\) and \(z_2=x_3+ix_4\), so \(S^3\) is given by \(|z_1|^2+|z_2|^2=1\). Put \(a=\sqrt{14/15}\) and \(b=1/\sqrt{15}\), and define two parametrized curves on \(S^3\) for \(u\in\R/(2\pi\mathbb Z)\) by
\[
 X(u)=(a e^{iu},b e^{2iu}),\qquad
 Y(u)=\bigl(\tfrac{a}{4}(1+3i)e^{iu},
             \tfrac{b}{2}(-4+3i)e^{2iu}\bigr).
\]
One checks directly that \(a^2+b^2=1\) and \(\tfrac{10}{16}a^2+\tfrac{25}{4}b^2=1\), so both curves lie on \(S^3\). On each curve, \(z_1\) traces a circle once at constant nonzero speed, making both parametrizations injective and regular. Because those two circles in \(\mathbb C\) have distinct radii \(a\) and \(\tfrac{\sqrt{10}}{4}a\), the curves \(X\) and \(Y\) are disjoint, and neither reaches the projection pole \((0,0,1,0)\) where \(z_1=0\). Stereographic projection \(\sigma(x)=(x_1,x_2,x_4)/(1-x_3)\) therefore produces two disjoint real-analytic embedded circles \(\beta=\sigma\circ X\) and \(\varrho=\sigma\circ Y\) in \(\R^3\).

Next, for \(\tau\in[0,1]\), consider the moving affine functional on \(\R^4\) given by
\[
 f_\tau(x)=3-\tfrac4a(x_1\cos\tau+x_2\sin\tau)
             +\tfrac1b(x_3\cos2\tau+x_4\sin2\tau).
\]
Set \(w=u-\tau\) and \(u_1=\pi+\arctan(3/4)\), so that \(\cos u_1=-4/5\) and \(\sin u_1=-3/5\). Substituting \(X(u)\) and \(Y(u)\) into \(f_\tau\) yields the exact trigonometric factorizations
\begin{align}
 f_\tau(X(u)) &=3-4\cos w+\cos2w=2(1-\cos w)^2,\label{eq:link-front}\\
 f_\tau(Y(u)) &=(1-\cos w)(5+4\cos w+3\sin w)
                =5(1-\cos w)(1-\cos(w-u_1)).\label{eq:link-rear}
\end{align}
Because \(1-\cos w=\tfrac12 w^2+O(w^4)\), equation~\eqref{eq:link-front} has one fourth-order zero at \(u=\tau\) modulo \(2\pi\), while~\eqref{eq:link-rear} has two quadratic zeros at \(u=\tau\) and \(u=\tau+u_1\) modulo \(2\pi\). Both functions stay strictly positive everywhere else.

To translate these nonnegative hyperplane heights on \(S^3\) into powers of empty balls in \(\R^3\), put \(y=\sigma(x)\in\R^3\) and invert \(\sigma\):
\[
 x=\frac{(2y_1,2y_2,\|y\|^2-1,2y_3)}{1+\|y\|^2}.
\]
Clearing denominators shows that \((1+\|y\|^2)f_\tau(x)\) is a quadratic polynomial in \(y\in\R^3\) with leading term \(m_\tau\|y\|^2\), where \(m_\tau=3+\sqrt{15}\cos2\tau\). Since \(2\tau\in[0,2]\) keeps \(\cos 2\tau\ge\cos 2>-0.42\), we have \(m_\tau>1.37>0\) throughout \(\tau\in[0,1]\). Dividing \((1+\|y\|^2)f_\tau(x)\) by \(m_\tau\) and completing the square yields the power \(P_\tau(y)=\|y-c(\tau)\|^2-\rho(\tau)^2\) of a sphere \(S_\tau\subset\R^3\). Its radius is strictly positive because its zero set already contains three distinct contacts. Because \(f_\tau\ge0\) on both curves, \(\beta\) and \(\varrho\) miss the open ball of \(S_\tau\), and the sphere power \(P_\tau(y)\) equals~\eqref{eq:link-front} or~\eqref{eq:link-rear} times the smooth positive factor \((1+\|y\|^2)/m_\tau\). Figure~\ref{fig:analytic-link}(a) draws the two linked circles and \(S_0\), while Figure~\ref{fig:analytic-link}(b) displays the quartic and quadratic contact orders.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/analytic_link.pdf}
\caption{One sphere and three contacts on two disjoint real-analytic circles. In (a), the sphere \(S_0\) touches \(\beta\) at the diamond \(B\) and touches \(\varrho\) at the two dots \(R_+,R_-\); the gray circle through all three contacts osculates \(\beta\) at \(B\). In (b), on logarithmic axes, the curves plot the normalized power \(f_0\) from~\eqref{eq:link-front} and~\eqref{eq:link-rear} (which divides the sphere power by \((1+\|y\|^2)/m_0\)). At phase distance \(w>0\) from each contact, \(f_0\) grows asymptotically as \(w^4/2\) at \(B\) and \(9w^2/2\) at either rear contact, with both rear curves coinciding because the two factors in~\eqref{eq:link-rear} swap roles between phases \(w\) and \(u_1-w\).}
\label{fig:analytic-link}
\end{figure}

Now restrict the three arcs to the fixed interval \(J=[-1/10,11/10]\) via \(b(u)=\beta(u)\), \(r_+(u)=\varrho(u)\), and \(r_-(u)=\varrho(u+u_1)\). Because \(u_1=\pi+\arctan(3/4)\approx 3.785\), the intervals \(J\) (of length \(1.2\)) and \(J+u_1\) are disjoint modulo \(2\pi\). Along \(r_+(u)=\varrho(u)\), the phase offset in~\eqref{eq:link-rear} is \(w=u-\tau\), so the first factor \(1-\cos(u-\tau)\) vanishes at \(u=\tau\) while the second factor is \(1-\cos(u-\tau-u_1)\). Along \(r_-(u)=\varrho(u+u_1)\), the offset is \(w=u-\tau+u_1\), so the two factors swap roles: the second factor \(1-\cos(u-\tau)\) vanishes at \(u=\tau\) while the first is \(1-\cos(u-\tau+u_1)\). For every \(u\in J\) and \(\tau\in[0,1]\), we have \(|u-\tau|\le 11/10<2\pi-u_1<u_1\), which keeps \(u-\tau-u_1\in(-2\pi,0)\) and \(u-\tau+u_1\in(0,2\pi)\); thus on each rear arc, the factor associated with the other rear contact stays strictly positive on \(J\times[0,1]\) and equals \(1-\cos u_1=9/5\) at \(u=\tau\). Because \((1-\cos z)/z^2\) extends smoothly through \(z=0\) with value \(1/2\), the reduced power \(f_\tau\) has leading quadratic term \(5(9/5)(u-\tau)^2/2=\tfrac92(u-\tau)^2\) on both rear arcs, and dividing \(P_\tau\) by \((u-\tau)^4\) on \(b\) and by \((u-\tau)^2\) on \(r_\pm\) gives continuous strictly positive coefficients \(a_B,a_+,a_-\) on \(J\times[0,1]\). Off the three arcs (and at their endpoints), compactness keeps \(P_\tau\) uniformly positive. Because both circles have nonzero speed bounded above and away from zero, normalized arclength on \(\beta\cup\varrho\) satisfies all density bounds of Proposition~\ref{prop:exact-family}, supplying \(U_-,U_+\) and the \(n^{4/3}\) lower bounds.

Finally, verify almost sure general position on \(\beta\cup\varrho\). Pullbacks of any plane or sphere in \(\R^3\) under \(\sigma\) give affine hyperplane equations in \(\R^4\). Since \(1,\cos u,\sin u,\cos 2u,\sin 2u\) are linearly independent and both complex amplitudes of \(X\) and \(Y\) are nonzero, those hyperplanes restrict along \(X(u)\) and \(Y(u)\) to nonzero trigonometric polynomials of degree at most two. Every plane, sphere, or line in \(\R^3\) therefore meets \(\beta\cup\varrho\) in finitely many points, so conditioning on previously sampled sites excludes collinear triples, coplanar quadruples, and cospherical quintuples almost surely.
\end{proof}

\section{Finite-sample experiments}\label{main:experiments}

Our theorems are asymptotic, so two natural questions remain for finite samples. First, when we fix a segment and increase the sample size, does the mean cell count separate by intrinsic dimension $\delta$, and does it already grow superlinearly with a fourth-order contact? Second, if we shorten a walk inside the same triangulation, how much of it do we save?

We average over 32 independent point sets for each geometry and size. When feasible, we build the Delaunay triangulation with CGAL~6.0.1 and walk between adjacent simplices. Where the full triangulation would be too costly, we find a candidate path along the segment and certify its cells and empty balls against the stored sites.

Figure~\ref{fig:exp-dimension} counts full-dimensional Delaunay cells whose interiors meet the segment. Figure~\ref{fig:exp-length} counts the internal facets crossed between consecutive cells. Thus a nonempty transverse walk through $C$ cells crosses $F=C-1$ internal facets. A certified empty intersection has both counts zero. Failure to certify a trace gives no observation. All length queries and all 8,800 fixed queries in ambient dimensions up to ten were covered end to end inside the sample hull. For each of the 1,536 additional samples in $d=20,30,40$, the supplement gives the original exact-arithmetic trace for the central segment and the scientific fields from the verifier's receipt. We checked the seeds, coordinate hashes and cell counts against these records and verified that the rational intervals cover $[0,1]$ without gaps or overlaps. The samplers target uniform volume in a solid body, or normalized intrinsic volume on a manifold (arclength on a curve). Coordinates and sampling decisions use floating point. The geometric certificates apply to the sites actually stored in binary64.

\paragraph{Constructing and checking the walk.}\label{subsec:lp-walk}\label{sec:experiments}
The package for arbitrary dimension is described by Devillers, Hornus and Jamin~\cite{CGALdD601}. In higher dimensions a segment may cross only a small part of the triangulation. To find candidate cells directly, the walk can start with a basis proposed by HiGHS~\cite{HuangfuHall2018}: at a query point $x$, minimize $\sum_i\lambda_i\|p_i\|^2$ subject to $\sum_i\lambda_i p_i=x$, $\sum_i\lambda_i=1$ and $\lambda_i\ge0$. The nonzero coefficients give candidate simplex vertices. Along the query the coefficients vary affinely, and a coefficient reaching zero gives a candidate exit facet.

In a proposed sequence the checker clips the line to each simplex using rational barycentric coordinates, verifies that adjacent intervals meet on common facets and checks coverage of the requested interval. For the empty-ball test, a certified interval filter settles unambiguous signs against the stored sites; ambiguous signs require exact arithmetic. The length comparison used direct CGAL walks for the disk and ellipsoid at all six sizes, and for the other configurations at $2^{10}$. For the five-dimensional surface and both torus directions at larger sizes the checker used existing candidate paths. The data and software supplement identifies the method for every sample and provides worked exact replays.

\subsection{How does the count grow with the number of sites?}\label{main:exp-size}

In $\R^5$, we fix one central segment and vary only where the sites lie: quadratic embeddings of $S^2$ ($\delta=2$) and $S^3$ ($\delta=3$), whose two supporting contacts move along the walk (Section~\ref{subsec:measured-contacts}), and the solid unit ball ($\delta=5$). As $n$ grows $1{,}024$-fold from $2^{10}$ to $2^{20}$, the mean count rises by factors of $30.4$, $9.7$ and $3.8$, beside $32$, $10.1$ and $4$ for $n^{1/\delta}$ (Figure~\ref{fig:exp-dimension}(b)). The log-log slope between those endpoint means measures that increase as an effective exponent: $0.493$, $0.328$ and $0.194$, close to $1/2$, $1/3$ and $1/5$ at fixed $d=5$.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/dimension_dependence.pdf}
\caption{Growth of the mean cell count over 32 clouds per size. In (a), the grid lists log-log slopes from $2^{10}$ to $2^{20}$ sites for $2\le\delta\le d\le10$ (solid balls shaded); below, the analytic link ($\delta=1$) shows slope $1.298$ beside $4/3\approx1.333$. In (b), all three $\R^5$ geometries share one segment. In (c), dashed lines mark $1/\delta$ and bars show pointwise 95\% bootstrap intervals over $2^{10}$--$2^{16}$.}
\label{fig:exp-dimension}
\end{figure}

The slopes generally decrease as $\delta$ increases across $2\le\delta\le d\le10$ (Figure~\ref{fig:exp-dimension}(a)) and on unions of deformed spheres in $d=10,20,30,40$ over $2^{10}$--$2^{16}$ sites, with slopes $0.483$--$0.497$ ($\delta=2$) and $0.177$--$0.196$ ($\delta=5$; Figure~\ref{fig:exp-dimension}(c)). The exponent $1/\delta$ comes from an asymptotic upper bound under the relevant hypotheses. Finite-range slopes can lie on either side of $1/\delta$, and the embedding changes with $d$ (Section~\ref{subsec:exp-design}).

The sole one-dimensional case ($\delta=1$), the link $\Gamma_{\rm link}$ of two disjoint closed real-analytic curves in $\R^3$ (Figure~\ref{fig:curve-counterexamples}(b)), shows why contact geometry matters: its fourth-order contact lets many crossed tetrahedra share one rear edge. Under arclength sampling, the mean on a fixed segment through the contact triangle rises $221$-fold ($306$ at $2^{10}$ to $67{,}508$ at $2^{16}$), with observed slope $1.298$ beside the lower-bound exponent $4/3\approx1.333$ (Figure~\ref{fig:exp-dimension}(a)). This finite measurement uses that segment, while Corollary~\ref{cor:analytic-link} proves an asymptotic $n^{4/3}$ lower bound with high probability, simultaneously for all segments between two interior balls.

\FloatBarrier

\subsubsection{Sampling designs for the dimension comparison}\label{subsec:exp-design}
Each geometric configuration has one fixed pair of endpoints. Each combination of configuration and size has 32 independent samples. In $2\le\delta\le d\le10$ all 45 dimension pairs cover $n=2^k$ for $k=10,12,14,16,18,20$. The diagonal consists of solid balls. The other entries use ellipsoids, quadratic embeddings or examples with several contacts, as identified by the family in the observation table. The regular two-contact calculation below applies to the specified embeddings and segment. The comparison also includes geometric controls for which we make no regularity assertion.

The one-dimensional example samples the two components of $\Gamma_{\rm link}$ (Figure~\ref{fig:curve-counterexamples}(b)) in proportion to their arclengths. Its segment passes through the triangle formed by the three contacts of the phase-zero supporting sphere. To construct the query, we took the triangle's centroid and unit normal, rounded their coordinates to multiples of $2^{-25}$ and used the rounded midpoint plus or minus one eighth of the rounded normal as endpoints. The five sample sizes have $k=10,12,14,15,16$. We display all five means and compute the slope between $k=10$ and $16$. Together with the 45 dimension pairs for $\delta\ge2$, these samples give 8,800 cell counts in 275 groups for $d\le10$.

The comparison in $d=10,20,30,40$ uses $\delta=2,3,4,5$ and $k=10,12,14,16$ throughout. In the higher-dimensional construction the components are small deformed spheres near the vertices of a regular simplex, with $\max(5,\lceil d/\delta\rceil)$ components. In these constructions the axial supporting ball touches each component at one ordinary contact. Chords between the contacts span the directions of the simplex, and the contact tangents supply the remaining directions. The $d=10$ construction deforms five components using powers of an axial parameter; for $d=20,30,40$ the deformations use Chebyshev polynomials. All these queries have endpoints $\pm e_1/8$. The 512 measurements for $d=10$ already occur in the smaller-dimensional table. Adding 1,536 new samples gives 10,336 distinct measurements overall. Different embeddings can have different constants and thresholds.

For mean cell counts $\overline C_k$ at $n=2^k$, the secant from $i$ to $j$ is $\log_2(\overline C_j/\overline C_i)/(j-i)$. For each higher-dimensional comparison we resampled the 32 clouds independently within each endpoint size (50,000 replicates, seed 37420261203), taking the 2.5th and 97.5th percentiles. From $k=10$ to $16$, 12 of the 16 pointwise intervals include $1/\delta$ and four lie below it. The contrast changes with the range: at $(d,\delta)=(10,4)$ the final step $k=14$ to $16$ gives $0.299$ $[0.258,0.341]$, while the full range gives $0.250$ $[0.235,0.265]$. An asymptotic upper bound on the mean does not bound the slope over these two finite sample sizes. The directory \nolinkurl{experiments/sample_size/} gives the individual observations, endpoints, coverage by family and the calculations for the figure.

\subsubsection{Regular two-contact profiles}\label{subsec:measured-contacts}
The following computation identifies the ordinary contacts for a transverse segment in low-dimensional quadratic embeddings and also covers a quartic variant.

\paragraph{Moving ordinary contacts in \(\R^4\) and \(\R^5\).}
Take the \(\delta\)-dimensional parameter manifold \(x^2+\|u\|^2+\kappa \|u\|^4/2=1\) in \(\R\times\R^\delta\), where \(\kappa=0\) gives the quadratic profile (\(\delta\in\{2,3\}\)) and \(\kappa=1\) gives the quartic profile (\(\delta=2\)). For each ambient dimension \(d\in\{4,5\}\), put \(m=d-\delta-1\in\{0,1,2\}\) and fix the unit vector \(w=(2,1,0,\ldots,0)/\sqrt5\in\R^\delta\). Define the orthonormal-row linear projection \(P\colon\R^\delta\to\R^m\) by omitting the block for \(m=0\), taking \(P=w^\top\) for \(m=1\), and taking \(P=I_2\) for \(m=\delta=2\). We embed the manifold into \(\R^d\) via
\[
 H(x,u)=(x,2u,xPu),
\]
and sample sites over the whole image by rejection targeting normalized \(\delta\)-dimensional volume, evaluating the analytical volume Jacobian of \(H\) numerically in floating point. Along the query segment parameterized by \(|t|\le\sqrt5/16\), write \(v=tw\) and \(a=\sqrt{1-\|v\|^2-\kappa \|v\|^4/2}\). \phantomsection\label{loc:experimental-query-and-contacts}The query point and its two candidate contacts on the embedded manifold are then
\[
 q(t)=(0,2v,0),\qquad p_+(t)=H(a,v),\qquad p_-(t)=H(-a,v).
\]
Notice that \(p_+(t)\) and \(p_-(t)\) share the same middle block \(2v\), while their first and last blocks cancel at their midpoint \(q(t)\). At \(t=0\), these contacts are the images of \((\pm1,0)\), called the poles; at every nonzero \(t\) along the segment, \(u=v\ne0\) stays away from the poles.

To prove that \(p_\pm(t)\) are the unique contacts of a supporting ball at \(q(t)\), put \(\sigma=\|v\|^2\le5/256\) and \(\rho=\|u\|^2\le1\). When all coordinates of \(xu\) are kept (\(P=I_\delta\)), using \(x^2=1-\rho-\kappa\rho^2/2\) simplifies the squared norm of \(H(x,u)\) to a polynomial \(f(\rho)=\|H(x,u)\|^2=1+4\rho-(1+\kappa/2)\rho^2-\kappa\rho^3/2\). \phantomsection\label{loc:experimental-support-sphere}For the query \(q(t)\), take the sphere through \(p_+(t)\) and \(p_-(t)\) with centre \(c(t)=(0,f'(\sigma)v/2,0)\). Since \(H(x,u)\cdot c(t)=f'(\sigma)(u\cdot v)\), its power at any point \(H(x,u)\) of the full embedding equals
\begin{multline*}
 \|H(x,u)\|^2-\|H(a,v)\|^2-2\bigl(H(x,u)-H(a,v)\bigr)\cdot c(t)\\
 =f'(\sigma)\|u-v\|^2-\bigl[1+\kappa(1+\rho+2\sigma)/2\bigr](\rho-\sigma)^2 .
\end{multline*}
When \(P\) projects onto a proper subspace whose row space contains \(w\) (including \(m=1\)), dropping the orthogonal complement lowers the squared norm at \(H(x,u)\) by \(x^2\|(I-P^\top P)u\|^2\). Because \(w\) lies in the row space of \(P\), we have \((I-P^\top P)v=0\) and thus \(x^2\|(I-P^\top P)u\|^2=x^2\|(I-P^\top P)(u-v)\|^2\le\|u-v\|^2\). Moreover, \(|\rho-\sigma|=\bigl|\|u\|^2-\|v\|^2\bigr|\le(\|u\|+\|v\|)\|u-v\|\le(1+\sqrt\sigma)\|u-v\|\). Over \(\sigma\le5/256\) and \(\rho\le1\), we have \(f'(\sigma)=4-(2+\kappa)\sigma-\tfrac32\kappa\sigma^2>3.94\), the bracket satisfies \(1+\kappa(1+\rho+2\sigma)/2\le 2.02\), and \((1+\sqrt\sigma)^2<1.30\). Even after removing the dropped coordinates, the power therefore exceeds \((3.94-1-2.02\cdot 1.30)\|u-v\|^2>0.3\|u-v\|^2\) for all \(u\ne v\). When \(m=0\) (with \(\kappa=0\)), \(\|H(x,u)\|^2=1+3\rho\), so the sphere centred at \((0,3v/2)\) has exact power \(3\|u-v\|^2\). In every case, this quadratic lower bound isolates \(p_+(t)\) and \(p_-(t)\) as the sole contacts of the ball and proves positive definite Hessians in the local chart coordinate \(u\) on each sheet \(x=\pm\sqrt{1-\|u\|^2-\kappa\|u\|^4/2}\).

It remains to verify that the contact directions span \(\R^d\) and that no other supporting ball exists at \(q(t)\). Differentiating \(H(\pm\sqrt{1-\|u\|^2-\kappa\|u\|^4/2},u)\) along any velocity \(h\in\R^\delta\) at \(u=v\) and averaging the two sheets gives \((0,2h,0)\). Taking half their difference modulo the chord \(p_+(t)-p_-(t)=(2a,0,2aPv)\) cancels the first coordinate and leaves \((0,0,aPh)\). Since \(P\) has full rank \(m\) and \(a>0\), these tangent vectors and the chord span all \(1+\delta+m=d\) ambient directions, ruling out any supporting hyperplane to \(\conv V\) through \(q(t)\) as well. Finally, any other supporting ball at \(q(t)\) has nonnegative gaps at \(p_+(t)\) and \(p_-(t)\) averaging to zero at their midpoint \(q(t)\), so it must touch both contacts. By the spanning property, tangency and equidistance at those two points pin down the centre uniquely. Every point along the specified segment is therefore regular, and Theorem~\ref{thm:manifold-fixed} applies directly.

\subsection{Does halving the segment length halve the crossings?}\label{main:exp-length}

Next we measure how much of a walk is saved by keeping only its central stretch. On each of the 32 clouds we trim both ends equally, keeping the midpoint, direction and triangulation fixed. We count internal facets crossed so the starting cell adds no constant offset of one, and divide the mean on the shorter stretch by the full mean across those 32 clouds.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/length_dependence.pdf}
\caption{Internal facet crossings retained on centred fractions at $n=2^{20}$, as percentages of the full mean (right) over the same 32 clouds, beside the shaded proportional reference.}
\label{fig:exp-length}
\end{figure}

At $n=2^{20}$, the full walks differ sharply in cost, averaging $696$ facets in the filled disk versus $370$ on the ellipsoid and $433$ on the quadratic surface in $\R^5$ (Figure~\ref{fig:exp-length}). Yet the central half retains $50.0\%$, $50.7\%$ and $50.5\%$ of those means, saving nearly half the crossings. Shorter stretches also stay close to proportionality. At $1/32$ of the full length, they retain $3.07\%$, $3.09\%$ and $3.20\%$ of the crossings, compared with $3.125\%$ for proportional growth. Across six sizes ($2^{10}$--$2^{20}$), the central half lies within $48.5$--$51.9\%$.
\FloatBarrier

\subsubsection{Nested queries and the torus geometry}\label{subsec:measured-length}
We used the segment $O+tV$, $-H\le t\le H$. For the disk, ellipsoid with semiaxes $(1,2,2)$ and two-dimensional quadratic surface we took $O=0$, $H=1/8$, with $V=(2,1)$, $(0,2,1)$ and $(0,2,1,0,0)$ respectively. Their reference segments all have length $\sqrt5/4$. For both torus directions we used the same point sets, $O=(0.071,0,0.053)$, $H=0.3$ and either $V=(1,0,0)$ or $V=(0,0,1)$. Each full segment has length $0.6$.

On each sample we measured six centered fractions of the reference length ($1/32$ through $1$ in powers of two), six centered lengths $x/\sqrt n$ ($x=1/4,1/2,1,2,4,8$), and eight successive equal subsegments of the full query. These three designs answer different questions. The first compares the same length fractions as $n$ varies, the second follows a shrinking physical length, and the third locates crossings along the line. The 19,200 queries form 960 configuration-sample combinations on 768 distinct point clouds. All requested lengths equal their lengths inside the sample hull. Each fraction in Figure~\ref{fig:exp-length} divides the sum of its facet counts by the sum of the full counts on the same 32 clouds. This keeps observations with zero crossings in the comparison. Pointwise intervals in the supplement resample 32 whole clouds with replacement, keeping all subsegments of each cloud together (50,000 replicates, seed 37420261202).

For a torus of major radius $R=2$ and tube radius $a=1/2$, the inner circle at height $z$ has radius $r=R-\sqrt{a^2-z^2}$. In a radial cross-section, the line from $(R,0)$ through $(r,z)$ reaches the vertical axis at height $Rz/\sqrt{a^2-z^2}$. A sphere centered there reaches the torus first along that entire circle. The horizontal segment at $z=0.053$ stays inside the disk spanned by this one circle. At $n=2^{20}$, 15 of its 32 full queries stayed in a single cell. The vertical segment meets disks at different heights and hence has different contact circles along its length. The mean facet counts on the full segment and its central half were $168{,}223.53$ and $77{,}884.56$. Across the six sizes the central half accounted for 46.1--47.1\% of the full mean. A point on the contact circle at a fixed azimuth has meridian coordinates $(r(z),z)$ and thus travels a distance $a\,dz/\sqrt{a^2-z^2}$ for an increment $dz>0$ in height. The full vertical query covers $-0.247\le z\le0.353$ and its central half covers $-0.097\le z\le0.203$, to the precision shown. Integrating the speed gives $a\arcsin(z/a)$ at the endpoints, hence the central half accounts for 47.16\% of the meridian distance. This fraction describes the motion of the continuous contact circle. The measured 46.30\% is a separate quantity obtained by counting facets of the sampled triangulations. Each equal-height eighth would contain 12.5\% of crossings at a constant rate. At $n=2^{20}$ the highest eighth contained 15.67\% and the lowest contained 12.81\%. The individual counts and all three length designs are in \nolinkurl{experiments/segment_length/}.

\section{What does the Lean formalization verify?}\label{app:lean}

Lean proofs accompany all seventeen numbered results. In Theorem~\ref{thm:manifold-generic}, the constant and threshold work for every segment in each fixed compact $Q\subset G$. For almost every pair of interior endpoints one can take $Q$ to be the segment itself, so both may depend on those endpoints. The formalization also proves the geometric fact behind this step: almost every segment misses a fixed set of zero $(d-1)$-dimensional Hausdorff measure.

The curve examples require a different order of choices. For each sufficiently large $n$, Corollary~\ref{cor:analytic-link} gives probability at least $1-\exp(-c_1 n^{1/3})$ that the sample has at least $cn^{4/3}$ tetrahedra whose interiors meet \emph{every} segment joining the two balls. Lean proves this simultaneous assertion. Section~\ref{main:exp-size} measures the count on one fixed segment.

\noindent\textbf{Geometric conventions.}\phantomsection\label{app:lean-scope}
Theorem~\ref{thm:manifold-generic} uses normalized Hausdorff measure as the reference law. The area formula identifies it with normalized intrinsic volume. The sampling density may vary between the bounds in~\eqref{eq:sampling-law}. Lean proves the theorem for a residual class of smooth embeddings. The classical Baire property of the embedding space makes this class dense~\cite[Ch.~2]{Hirsch1976}. A further choice matters when sites are cospherical: the formal count uses one triangulation. For example, four sites on a circle allow either diagonal, and counting triangles from both would include overlapping cells. The library constructs a measurable choice that agrees on shared faces and covers the sample hull whenever it has nonempty interior.

\noindent\textbf{Reading a proof.}\phantomsection\label{app:lean-index}
The table links each result to its statement and gives its declaration in \texttt{Crossings.Manuscript}. To find its proof, open \nolinkurl{delaunay-crossings-lean/START.html} in the companion repository or its extracted archive.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Mathematical subject & Lean declaration\\
\midrule
\hyperref[thm:manifold-generic]{{Theorem~\ref*{thm:manifold-generic}}} & Generic manifold bound & \texttt{generic\_manifold\_crossing\_bound}\\
\hyperref[prop:volume]{{Proposition~\ref*{prop:volume}}} & Solid convex body & \texttt{volume\_crossing\_bound}\\
\hyperref[thm:manifold-fixed]{{Theorem~\ref*{thm:manifold-fixed}}} & Regular segments & \texttt{fixed\_embedding\_crossing\_bound}\\
\hyperref[lem:window-count]{{Lemma~\ref*{lem:window-count}}} & Local cell count & \texttt{local\_window\_count}\\
\hyperref[lem:powers]{{Lemma~\ref*{lem:powers}}} & Supporting planes & \texttt{support\_power\_comparison}\\
\hyperref[prop:pencil-count]{{Proposition~\ref*{prop:pencil-count}}} & Change of contacts & \texttt{crossing\_interface\_bound}\\
\hyperref[prop:product-walk]{{Proposition~\ref*{prop:product-walk}}} & Growth across slices & \texttt{axial\_product\_crossings}\\
\hyperref[lem:slice-window]{{Lemma~\ref*{lem:slice-window}}} & Local slice count & \texttt{slice\_window\_bound}\\
\hyperref[cor:axial-spheroid]{{Corollary~\ref*{cor:axial-spheroid}}} & Direction on a spheroid & \texttt{axial\_spheroid\_crossings}\\
\hyperref[cor:product-dimensions]{{Corollary~\ref*{cor:product-dimensions}}} & Linear growth on manifolds & \texttt{analytic\_manifolds\_linear\_growth}\\
\hyperref[prop:shortest]{{Proposition~\ref*{prop:shortest}}} & Shortest ellipsoid axis & \texttt{triaxial\_ellipsoid\_bound}\\
\hyperref[thm:quartic-curve]{{Theorem~\ref*{thm:quartic-curve}}} & Connected analytic curve & \texttt{analytic\_curve\_quartic\_lower\_bound}\\
\hyperref[prop:four-sites]{{Proposition~\ref*{prop:four-sites}}} & Empty four-site sphere & \texttt{analytic\_four\_site\_criterion}\\
\hyperref[lem:circle]{{Lemma~\ref*{lem:circle}}} & Triangle of contacts & \texttt{contact\_triangle\_and\_endpoints}\\
\hyperref[prop:exact-family]{{Proposition~\ref*{prop:exact-family}}} & Persistent quartic contact & \texttt{persistent\_quartic\_contact\_family}\\
\hyperref[cor:smooth-curve]{{Corollary~\ref*{cor:smooth-curve}}} & Smooth closed curve & \texttt{smooth\_curve\_quartic\_lower\_bound}\\
\hyperref[cor:analytic-link]{{Corollary~\ref*{cor:analytic-link}}} & Analytic link & \texttt{analytic\_link\_quartic\_lower\_bound}\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Checking the proofs.}\phantomsection\label{app:lean-build}
In the Lean folder, \texttt{lake exe cache get} downloads compiled Mathlib files. The command \texttt{lake build Crossings} checks the proofs with Lean~4.34.1. For the external mathematical inputs, see \nolinkurl{delaunay-crossings-lean/SCOPE.md}.

\paragraph{Data and code availability.} The companion repository for the data, experimental code and Lean proofs is \url{https://github.com/tashimir/delaunay-segment-crossings}. The directories \nolinkurl{experiments/sample_size} and \nolinkurl{experiments/segment_length} contain the two statistical comparisons. To check a geometric trace against the sampled coordinates, start with \nolinkurl{experiments/certification/README.md}.

\section{Conclusion}

A segment inside the convex hull of a manifold may run far from every sampled site. Even there, for a generic embedding, the intrinsic spacing $n^{-1/\delta}$ bounds the cost of a walk: almost every interior segment crosses $O(1+|s|n^{1/\delta})$ cells in expectation, even as the contacts change. On the prolate spheroid a segment crosses successive disks bounded by contact circles, giving linear growth in $n$. On a curve even isolated contacts can produce superlinear growth.

A point-location algorithm may have to handle many routes. For a fixed generic embedding and fixed density bounds, it remains open whether one constant and one threshold suffice for almost every interior endpoint pair. Extending the bound to more embeddings calls for weaker conditions on the contacts. Even for regular contacts a single supporting ball can keep the expected count bounded along a long segment, suggesting that the distance travelled by the contacts could sharpen the length term. Which conditions on the contacts and the direction of $s$ guarantee the matching lower bound $\E N_n(s)=\Omega(1+|s|n^{1/\delta})$ uniformly for such segments in a fixed compact subset of $G$?

For curves, the remaining gap concerns connectivity and analyticity together. A smooth closed curve and a link of two analytic circles attain the $n^{4/3}$ lower bound. For each fixed $0<\varepsilon<1/3$, Theorem~\ref{thm:quartic-curve} gives the exponent $4/3-\varepsilon$ on a single real-analytic embedded circle. Attaining $4/3$ on one such curve for every segment joining two fixed interior balls remains open.

\end{document}